\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[a4paper,margin=2.6cm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{booktabs,array}
\usepackage{enumitem}
\usepackage{graphicx}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\hypersetup{pdftitle={Smooth data, many futures: non-uniqueness after shock formation for the Einstein-Euler equations},pdfauthor={Sebastian Drazsky}}

\numberwithin{equation}{section}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{mainthm}{Theorem}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\RR}{\mathbb{R}}
\newcommand{\NN}{\mathbb{N}}
\newcommand{\eps}{\varepsilon}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\dist}{\operatorname{dist}}

\newcommand{\id}{\operatorname{id}}
\newcommand{\ang}{\operatorname{ang}}
\newcommand{\ginv}{g^{-1}}
\newcommand{\sg}{\sqrt{|g|}}
\newcommand{\Dc}{\mathcal{D}}
\newcommand{\Oc}{\mathcal{O}}
\newcommand{\Uc}{\mathcal{U}}
\newcommand{\Cc}{\mathcal{C}}
\newcommand{\Jc}{\mathcal{J}}
\newcommand{\Pc}{\mathcal{P}}
\newcommand{\sv}{\mathsf{s}}
\newcommand{\sst}{s_*}
\newcommand{\Te}{\Theta}
\newcommand{\responsibility}[1]{#1}
\newcommand{\step}[1]{\par\addvspace{4pt plus 1.5pt}\noindent\emph{#1}\ }

\setlist[enumerate,1]{label=\textup{(\roman*)},leftmargin=2.2em,itemsep=2pt,topsep=3pt}
\setlist[itemize]{leftmargin=1.6em,itemsep=2pt,topsep=3pt}
\allowdisplaybreaks[1]
\begin{document}
\setbox0\hbox{\normalfont\tiny$a_{a_a}$\scriptsize$a_{a_a}$\footnotesize$a_{a_a}$\small$a_{a_a}$}

\title[Smooth data, many futures]{Smooth data, many futures:\\ non-uniqueness after shock formation\\ for the Einstein--Euler equations}
\author{Sebastian Drazsky}
\address{Independent researcher}
\urladdr{https://sebastiandrazsky.com}
\date{1 January 2027}

\begin{abstract}
We prove that Einstein's equations with a perfect fluid do not determine the future of smooth initial data after a shock has formed, even if entropy is required not to decrease. For a radiation fluid, $p=\eps/3$, we construct $C^\infty$, complete, asymptotically flat, spherically symmetric initial data with the following property. The solution is smooth until a shock forms on one sphere. Afterwards, for a short time, the data have a continuum of globally hyperbolic developments, no two of them isometric relative to the initial surface. Each of them has a $C^{1,1}$ metric and locally bounded fluid variables, satisfies Einstein's equations with the same equation of state, and with them the conservation of energy and momentum, and satisfies the second law of thermodynamics. They agree, metric included, outside arbitrarily small sets behind the shock. One of them is the ordinary shock solution. The others have lost the spherical symmetry of the data; whether the future is unique within this symmetry is open. The data form an open set among the spherically symmetric data that are fixed outside a shell. The mechanism is local and needs no symmetry. For radiation, and for ideal gases of adiabatic index $\frac43<\Gamma<\frac53$ with $c_s^2<\frac53-\Gamma$ behind the shock, uniqueness fails at every timelike shock surface with smooth states on both sides and strictly increasing entropy. The proof combines a theorem on the formation and development of shocks with gravity, proved here, with a convex integration for Einstein's equations from a separate paper. To our knowledge this is the first proof that entropy solutions of Einstein's equations for a fluid with pressure are not determined by smooth initial data.
\end{abstract}

\maketitle
\setcounter{tocdepth}{1}
\tableofcontents

\section{Introduction}\label{sec:intro}

\subsection{The question}
A perfect fluid can form shocks, also from smooth data. After that there is no smooth solution any more. One continues with weak solutions and demands that entropy does not decrease. In one space dimension this restores uniqueness in suitable classes \cite{Dafermos2016}, though in general not among all bounded solutions, according to recent preprints (Section~\ref{sec:literature}). For the Euler equations in several space dimensions it does not. De Lellis and Sz\'ekelyhidi found bounded data with infinitely many admissible solutions \cite{DeLellisSzekelyhidi2010}; for Riemann data in two dimensions this is now known, for a large class of gases, whenever the classical solution contains a shock \cite{KlingenbergMarkfelder2018,KKMM2020}; and Chiodaroli, Kreml, M\'acha and Schwarzacher found $C^\infty$ data with this property \cite{ChiodaroliKremlMachaSchwarzacher2021}.

In general relativity the fluid is the source of Einstein's equations
\begin{equation}\label{eq:EE}
G^{ab}[g]=8\pi\big[(\eps+p)\,u^au^b+p\,g^{ab}\big].
\end{equation}
The conservation laws $\nabla_aT^{ab}=0$ follow from \eqref{eq:EE}, and the metric is part of the solution. For smooth solutions with positive density the initial value problem is well posed, and there is a unique maximal development \cite{FouresBruhat1958,ChoquetBruhatGeroch1969}. Shocks are to be expected in the collapse of stars and in the merger of neutron stars, and general relativistic hydrodynamics is computed with weak solutions of \eqref{eq:EE} \cite{Font2008}. Is the future determined by smooth data, \eqref{eq:EE}, the equation of state and the second law? Already for the Euler equations without gravity, relativistic or not, Disconzi calls existence and uniqueness of entropy solutions in more than one space dimension a major open problem \cite[Section 3.4.2]{Disconzi2024}. We show that with gravity the answer is no.

\subsection{Results}\label{sec:results}
We consider solutions with a metric of class $C^{1,1}$ and with locally bounded fluid variables that satisfy the entropy inequality; the exact definitions are in Section~\ref{sec:setting}. This is the class of ordinary shock waves. Our main case is the \emph{radiation fluid}, $p=\eps/3$. Its entropy density is $n=c\,p^{3/4}$ with a constant $c>0$, and the entropy inequality $\nabla_a(nu^a)\ge0$ is the second law of thermodynamics. A \emph{background} is a $C^\infty$ spherically symmetric solution with positive density, for a short time, that has a foliation by complete polar slices with $2m<r$; the precise definition is in Section~\ref{sec:open}. Here $r$ is the area radius and $m$ the mass. There are backgrounds for radiation that are asymptotically flat (Proposition~\ref{prop:examples}(iii)). Initial data consist of the metric $\bar g$, the second fundamental form $k$, the density and the velocity on a $3$-manifold $S_0$, here $\RR^3$, and they satisfy the constraint equations. In Theorems~\ref{thm:A} and~\ref{thm:C} a \emph{development} is a future of the data: a solution on a manifold $M$ with the boundary $S_0$, on which every causal curve, followed to the past, ends on $S_0$ (Definition~\ref{def:development} and Remark~\ref{rem:boundary}). We then call $S_0$ a Cauchy surface of $M$. Here and in the whole paper causal curves, the causal future $J^+$ and the words \emph{globally hyperbolic} refer to the light cones of the metric and not to the sound cones of the fluid.

\begin{mainthm}[smooth data, many futures]\label{thm:A}
Let $p=\eps/3$. Let a background be given, with the area radius $r$ as a coordinate on its initial slice $S_0=\RR^3$, a sphere $r=r_*$ in $S_0$, and $0<\delta_0<r_*$. Consider all $C^\infty$ spherically symmetric initial data on $S_0$ with positive density that are equal to those of the background for $|r-r_*|\ge\delta_0$. In every $C^0$ neighbourhood of the background data there is a non-empty set of such data, open in the topology of $C^4\times C^3\times C^3\times C^3$ for $(\bar g,k,\eps,u)$, all of which have the following properties.
\begin{enumerate}
\item \emph{One shock.} The data have a spherically symmetric development $M$ that is $C^\infty$ until a shock $\Sigma$ forms on a sphere $X$ in the future of $S_0$. More precisely, $M$ is $C^\infty$ outside the causal future of $X$. The shock starts on $X$ with strength $0$. Afterwards it is $C^\infty$, the metric and the fluid are $C^\infty$ on both sides up to $\Sigma$ near each of its points, and entropy is produced strictly. The time after the formation of the shock that $M$ covers may be short.
\item \emph{Many futures.} Let $q$ be any point of $\Sigma$ after its start and $\Uc$ any neighbourhood of $q$. The data have a continuum of developments for the same law $p=\eps/3$ that are equal to $M$ outside $\Uc$, metric included, and arbitrarily close to $M$ in $C^1$. No two of them are isometric relative to $S_0$.
\item \emph{All data on a shell.} Let $I=\{|r-r_*|\le\delta_0\}$. Among \emph{all} $C^\infty$ spherically symmetric data on $I$ with positive density there is a set with the following property that is open in the same topology and has elements in every $C^0$ neighbourhood of the background data. On a smaller open shell $S'\subset I$, which may depend on the data, the data have developments as in \textup{(i)} and \textup{(ii)}, with $S'$ in place of $S_0$.
\end{enumerate}
\end{mainthm}

If $\Uc$ is small, the new developments have lost the spherical symmetry of the data, which $M$ keeps: some rotations of $S_0$ do not extend to isometries (Proposition~\ref{prop:symmetry}). Whether the future is unique among the spherically symmetric solutions is open. All these developments satisfy Einstein's equations with the same equation of state, the conservation laws and the second law, and $S_0$ is a Cauchy surface for each of them. They all contain the same smooth globally hyperbolic development $M\setminus J^+(X)$ (Proposition~\ref{prop:common}). What differs is a sequence of small sets behind the shock. In each of these sets one is free to let a finite part of the pressure turn into irregular motion for some time. Figure~\ref{fig:futures} illustrates this with a numerical example. The theorem is a statement for a short time: we have no lower bound for the time that $M$ covers after the shock has formed. In the beginning the effect is small. If the shock forms at $t=t_*$, the pressure in the bursts of our construction can be lower by at most a fraction of the order $(t-t_*)^{3/2}$ for $t\to t_*$ (Remark~\ref{rem:size}).

\begin{figure}[p]
\centering
\includegraphics[width=0.81\textwidth]{figures/two_futures_paper.pdf}
\caption{Two futures of the same smooth data. The discs show a slice through the centre of a static star of radiation fluid with a smooth outgoing pulse, at the start $t=0$ and, for two futures, at $t=2.0$ ($G=c=1$); the shock forms at $t=0.12$. The colour is the speed of the fluid relative to observers at rest in the star. The star continues outside the discs. \emph{Computed:} the start and Future~1 are a numerical solution of the Einstein--Euler equations in spherical symmetry. \emph{Constructed:} Future~2 is equal to Future~1 outside three bursts, and in the bursts it has the same energy and momentum on average. The place, the size and the beginning of the bursts were chosen, and so was their pressure, which is lower than in Future~1 by $15.5$ percent. The fine motion in the picture consists of the first three steps of the construction, with waves in the plane of the slice; the exact solution has infinitely many scales, and its motion is stronger. Its velocity is continuous in a burst but not smooth, while density and pressure are smooth there. That these data belong to the open set in Theorem~\ref{thm:A}, and that the conditions for such bursts (Theorem~\ref{thm:bursts}, Remark~\ref{rem:freedom}(1)) hold up to $t=2.0$, was checked numerically and is not proved.}
\label{fig:futures}
\end{figure}

By (iii) smooth data on a shell do not even determine the solution in the domain of dependence of a suitable smaller shell, whatever the data outside are, and this happens for an open set of all spherically symmetric data. No complete background is needed for (iii). It holds near every sphere $r=r_*>0$ in every $C^\infty$ spherically symmetric solution for radiation with positive density and $2m<r$, with the polar slice through the sphere in place of $S_0$ (Section~\ref{sec:proofAC}).

The second part of Theorem~\ref{thm:A} is a special case of a result on arbitrary shocks. It needs no symmetry, no special data and no global hypothesis.

\begin{mainthm}[every shock]\label{thm:B}
Let $(M,g,\eps,u)$ be any solution for the radiation fluid, and let $q$ be a point of a smooth timelike hypersurface $\Sigma$ near which metric and fluid are smooth on both sides up to $\Sigma$, and through which the fluid passes with strictly increasing entropy. In every neighbourhood of $q$ there are disjoint non-empty open sets $O_1,O_2,\dots$ behind $\Sigma$, and for every $A\subset\NN$ there is a solution $g_A$ on $M$ for the same law with these properties. It is equal to the given one outside $\bigcup_{j\in A}O_j$ and arbitrarily close to it in $C^1$. In $O_j$, $j\in A$, the metric is $C^2$, the velocity is continuous, and the pressure is $y^4p$ in place of $p$, where $y$ is any constant in an interval $(y_{\min},1)$ that depends only on the strength of the shock. If $A\ne A'$, no isometry of class $C^2$ between $g_A$ and $g_{A'}$ is the identity on a non-empty open set outside the closure of $\bigcup_jO_j$.

The same holds, with other formulas for the new pressure, for the ideal gas $p=(\Gamma-1)(\eps-n)$ with conserved particle number, $\frac43<\Gamma<\frac53$, at every shock behind which $c_s^2<\frac53-\Gamma$. For $\Gamma=\frac75$ this is $p<\frac47n$.
\end{mainthm}

So the gas behind the shock may be cold or moderately hot. The complete statement is Theorem~\ref{thm:bursts}. It applies to more general gases and gives the entropy produced at each place. By Corollary~\ref{cor:oneshock} initial data of any kind do not determine their future as soon as they have one solution with one such shock point.

Part (i) of Theorem~\ref{thm:A} is a statement about ordinary shocks, and we state it for other equations of state, too. A law $p(\eps)$ is genuinely nonlinear at the density $\eps$ if
\begin{equation}\label{eq:G}
(\eps+p)\,p''+2p'(1-p')>0 .
\end{equation}
This holds for radiation, and for every law with $p''\ge0$ and $0<p'<1$.

\begin{mainthm}[formation and development of a shock]\label{thm:C}
Let $p(\eps)$ be a smooth law with $0<p'<1$, and let a background for this law and a sphere $r=r_*$ in it be given at which \eqref{eq:G} holds. Then in every $C^0$ neighbourhood of the background data there is a non-empty set of data, open in the same sense as in Theorem~\textup{\ref{thm:A}}, that have a development $M$ as in Theorem~\textup{\ref{thm:A}(i)}. If $t$ is the time of a polar slicing and $t_*$ its value on the sphere $X$, then the strength of the shock, for instance the jump of the density, is $c_1\sqrt{t-t_*}\,(1+o(1))$ with $c_1>0$. The metric is of class $C^{1,1}$, also at $X$. Near $X$ the solution is unique among the spherically symmetric solutions with a single shock that starts at $X$, that are continuous behind the shock up to $X$ in the normalised characteristic labels of Theorem~\textup{\ref{thm:cusp}(iv)}, and in which the strength of the shock is not $o(\sqrt{t-t_*})$.
\end{mainthm}

For laws $p=c_s^2\eps+\mathrm{const}$ with a constant $c_s^2\ne1$, such as radiation, the $C^{1,1}$ regularity of the metric is not new as such: by a recent result, not refereed, every spherically symmetric weak solution with a Lipschitz metric and bounded curvature has it in suitable coordinates away from the centre \cite{Chen2026PC44}; for the interaction of two shocks of different families see \cite{Reintjes2017}. More general backgrounds are allowed in Section~\ref{sec:open}, among them a static star with a surface and vacuum outside. Then $M$ is as smooth as the background outside the shell, and $C^\infty$ in the shell until the shock forms.

Theorem~\ref{thm:A} says that the future of the data is not unique. Where does this begin? For the data of Theorem~\ref{thm:A} \emph{every} maximal development in the wide sense of Definition~\ref{def:wide}, also a rough one that is not constructed here, contains $M\setminus J^+(X)$, and no region that contains its own past and meets $J^+(X)$ is common to all of them. This is proved in the companion paper \cite[Corollary~2.9]{Companion}. That paper also treats ordinary gases, and data without symmetry that are as close as one likes to any given smooth data with positive density, in $W^{2,\mathsf q}$ for $\bar g$ and in $W^{1,\mathsf q}$ for the other quantities, $\mathsf q<\infty$. We state these results without proofs in Section~\ref{sec:further}. Nothing in Sections~\ref{sec:setting} to~\ref{sec:open} depends on them.

\subsection{The idea}\label{sec:idea}
The proof of Theorem~\ref{thm:B} is short, given \cite{Paper1}, and the reason why it works fits on one page.

Consider the radiation fluid behind a shock. Its energy tensor is $T=4p\,uu+p\,\ginv$. We keep the metric in a small region, and with it $T$. Can this $T$ be the average of a fluid of a lower pressure $p'=y^4p$ that moves irregularly around the mean velocity $u$? The entropy density of such a fluid is $n'=y^3n$. If its entropy current $n'u'$ has the average $J=(1-\theta)\,nu$, then the energy tensor of the unresolved motion is
\begin{equation}\label{eq:introA}
A=T-p'\ginv-\frac{4p'}{n'^2}JJ=p\,(1-y^4)\,(\ginv+uu)+p\,\Big(3+y^4-\frac{4(1-\theta)^2}{y^2}\Big)uu .
\end{equation}
The theorem of \cite{Paper1} says that averages can be replaced by exact solutions. If $A$ is positive definite, $J$ is conserved and longer than $n'$, and the trace of $T$ is the right one, then arbitrarily close in $C^1$ to the smooth metric there is a $C^2$ metric that solves Einstein's equations at every point for a fluid with \emph{exactly} the pressure $p'$. This is a theorem of the type of Nash \cite{Nash1954} and Kuiper \cite{Kuiper1955a}. The metric is the potential of its energy tensor, and it receives small oscillations of high frequency, whose second derivatives change the energy tensor by a finite amount. The method of convex integration has come into fluid dynamics through De Lellis and Sz\'ekelyhidi \cite{DeLellisSzekelyhidi2009}.

For radiation the trace of $T$ is zero for every pressure. So the only conditions are
\begin{equation}\label{eq:introwindow}
y^3<1-\theta<\tfrac12\,y\,(3+y^4)^{1/2}.
\end{equation}
For every $y<1$ there are such $\theta$, because $y^6<\frac14y^2(3+y^4)$ means $y^4<1$. But the right side of \eqref{eq:introwindow} is less than $1$. So $\theta>0$: when pressure turns into motion, entropy is lost, and in a smooth flow the second law forbids it. Behind a shock it is allowed, because the shock pays. The entropy flux increases there from $j_a$ to $j_b=\Lambda j_a$ with $\Lambda>1$, and if
\begin{equation}\label{eq:intropay}
(1-\theta)\,\Lambda>1,
\end{equation}
it still increases when the irregular motion begins immediately behind the shock. For $y$ close to $1$ we can take $\theta$ close to $0$, so \eqref{eq:introwindow} and \eqref{eq:intropay} are compatible for \emph{every} shock, however weak. Later the motion may stop at any moment. There the pressure returns to its old value, and the missing entropy $\theta j_b$ is produced. On the sides the region is bounded by streamlines, and nothing passes through them. We call such an episode a \emph{burst}; see Figure~\ref{fig:bursts}.

Before and after a burst, and beside it, nothing has changed, not even the metric. So bursts can be put independently into infinitely many disjoint cells, and this gives a continuum of solutions. They are really different: an isometry that is the identity on the initial surface is the identity outside the cells, maps each cell to itself and preserves the pressure, which is lower during a burst.

Theorem~\ref{thm:A} follows from Theorem~\ref{thm:B} if there are smooth data whose solution continues beyond the first singularity as an ordinary shock. This is Theorem~\ref{thm:C}. Its proof is of a different kind. A short compression pulse is added to the background, so short that it breaks before curvature or gravity matter. The first singularity is a generic cusp, and this condition is open. Behind the cusp we solve the free boundary problem for the shock in characteristic coordinates, as Christodoulou and Lisibach did in Minkowski space \cite{ChristodoulouLisibach2016}, now coupled to the metric.

\subsection{What is new, and why it matters}
To our knowledge (searches up to 31 December 2026) Theorem~\ref{thm:A} is the first result which shows that smooth data do not determine an entropy solution of Einstein's equations for a fluid with pressure, and Theorem~\ref{thm:B} is, for Einstein's equations, the first one on non-uniqueness behind a given shock. In \cite[Theorem~E]{Paper1} there are families of solutions with a common past for every law $p(\eps)$, but that past is itself an irregular solution, with a velocity that is only known to be continuous. For the Euler equations without gravity such results exist for plane shocks between constant states \cite{KlingenbergMarkfelder2018,AlBabaEtAl2020,KKMM2020}. For these equations, too, we know of no \emph{open} set of smooth data with several entropy solutions, and of no theorem that applies to every curved shock.

The maximal development of smooth data is unique, and Theorem~\ref{thm:A} does not contradict this. What it shows is that the usual way to go beyond the first singularity of a fluid does not lead to a unique future. For a scalar field the passage to a weaker class of solutions does, within spherical symmetry: Christodoulou's solutions of bounded variation are determined by their data \cite{Christodoulou1993}. Whether something like this is true for fluids within spherical symmetry is open; our solutions leave the symmetry. Recent results in one space dimension, cited in Section~\ref{sec:literature}, are a sign that uniqueness may fail there in the class of all bounded solutions. For fluids, solutions of low regularity have been a long-standing open problem \cite[Section 1.7]{Kommemi2013}. Theorem~\ref{thm:A} says that solutions with a $C^{1,1}$ metric, conservation laws and the entropy inequality are not determined by their data, not even if the data are smooth and the shock is as weak as one likes. Something has to be added, for example a restriction to symmetric or to piecewise smooth solutions, or further physics such as viscosity. Whether one of these is enough is open. With viscosity, too, the class of solutions has to be specified, for example by an energy inequality. Without one, according to a recent preprint, the barotropic Navier--Stokes equations of a non-relativistic gas in three space dimensions have infinitely many weak solutions that start from the same state of rest \cite{HuangZhou2026}.

\subsection{Relation to the literature}\label{sec:literature}
\emph{Euler equations without gravity.} The first non-unique admissible solutions of the isentropic Euler equations are in \cite{DeLellisSzekelyhidi2010}, for bounded irregular data. Chiodaroli, De Lellis and Kreml \cite{ChiodaroliDeLellisKreml2015} treated Riemann data and obtained Lipschitz data by means of a compression wave. In two dimensions every Riemann problem whose standard solution contains a shock has infinitely many admissible solutions, for isentropic gases \cite{KlingenbergMarkfelder2018} and for ideal gases of adiabatic index less than $3$ with an energy equation \cite{AlBabaEtAl2020,KKMM2020}. The result closest to ours is that of Chiodaroli, Kreml, M\'acha and Schwarzacher \cite{ChiodaroliKremlMachaSchwarzacher2021}: for $p=\rho^2$ in $\RR^2$ and every $T>0$ there are $C^\infty$ data and a $\delta_0>0$ with infinitely many bounded admissible solutions on $(0,T+\delta_0)$ that all coincide with the smooth solution on $(0,T)$. Their data are plane waves that focus into a perturbed Riemann state, and openness is not considered. Dense sets of data with many solutions are known \cite{ChenVasseurYu2021,ChiodaroliFeireisl2024,BoutrosMarkfelder2026}; they consist of irregular data. In one space dimension, too, one entropy inequality does not in general give uniqueness among all bounded solutions. For the $p$-system, the Lagrangian form of isentropic gas dynamics, there are in nondegenerate cases Riemann data with infinitely many solutions that conserve the energy, and infinitely many that dissipate it \cite{LorentPeng2026}. For one law there is an open set of Riemann data that have, besides the classical solution, a bounded solution with the energy inequality \cite{Cao2026PC5683}. Both results are recent and not refereed. For an earlier result, by a method that does not allow a strictly convex entropy, see \cite{Krupa2026}. In all these results the equations are not relativistic. The present proof does not apply to the relativistic Euler equations in Minkowski space, because it uses the freedom to change the metric. For the Euler--Korteweg--Poisson system, whose force has the sign of the repulsion between equal charges, there are non-unique dissipative solutions for irregular data \cite{DonatelliFeireislMarcati2015}. We claim no priority for fluids with Newtonian gravity.

\emph{Dust in general relativity.} Nolan \cite{Nolan2003} constructed weak solutions for spherically symmetric dust beyond a shell crossing. The equation for the mass can be written as a conservation law in several ways, which lead to different positions of the discontinuity, so the extension is not unique; for a fixed form he proves uniqueness in the marginally bound case. His metric is bounded but not continuous. He already pointed out that this non-uniqueness occurs for open sets of data and that it bears on cosmic censorship. The non-uniqueness in the present paper is of a different kind. The equations are fixed, the metric is $C^{1,1}$, so that $\nabla_aT^{ab}=0$ holds, the fluid has pressure, and entropy does not decrease. Recently Smith \cite{Smith2026} continued dust beyond shell crossing by thin shells, uniquely among piecewise smooth solutions with a determinism condition, and obtained a unique maximal solution of this kind for generic data.

\emph{Formation and development of shocks.} Christodoulou proved the formation of shocks for relativistic fluids in Minkowski space without symmetry \cite{Christodoulou2007} and solved a restricted form of the development problem \cite{Christodoulou2019}. For the non-relativistic Euler equations in three space dimensions a recent preprint of Wang \cite{Wang2026} shows that shocks form from all small, smooth, compactly supported perturbations of a constant state in which the pressure or its time derivative is perturbed. In spherical symmetry Christodoulou and Lisibach \cite{ChristodoulouLisibach2016} constructed the shock beyond the first singularity and proved uniqueness among continuously differentiable solutions of the free boundary problem with a prescribed behaviour at the cusp. Their determinism condition requires that the shock is supersonic relative to the state ahead and subsonic relative to the state behind; for weak shocks it is equivalent to the entropy condition. There is no contradiction to our result. Theorem~\ref{thm:C} contains a uniqueness statement of the same kind, and the bursts of Theorem~\ref{thm:A} lie behind a shock that satisfies the determinism condition in the ordinary solution $M$. (In the new solutions we have not examined this condition over the cells.) The bursts show that piecewise smoothness is an assumption which conservation laws and entropy do not supply. For non-relativistic flows with azimuthal symmetry, formation and development were treated in \cite{BuckmasterDrivasShkollerVicol2022}; the authors, too, point out that the entropy condition alone does not give uniqueness among bounded solutions, and they prove uniqueness in a class with the symmetry and a weak shock. With gravity Rendall and St\aa hl \cite{RendallStahl2008} proved that smooth solutions break down in plane symmetry. For the spherically symmetric Einstein--Euler system Smith writes in November 2026 that he knows no result on the formation of shocks from smooth data, and none on their development \cite[Section 1.5]{Smith2026}. In the same place he mentions upcoming work of Anderson and Luk on stable shock formation for the Einstein--Euler system, not in spherical symmetry; we know of no published version at the date of this text. Theorem~\ref{thm:C} gives formation and development in spherical symmetry, for short times. Without symmetry, a recent preprint of An and Yu \cite{AnYu2026} proves the formation of trapped surfaces for the Einstein--Euler system from smooth characteristic data; shocks are not the subject there. Weak solutions of the Einstein--Euler equations with symmetry have been constructed by several authors \cite{GroahTemple2004,BarnesEtAl2004,LeFlochRendall2011,BurtscherLeFloch2014}. LeFloch and Rendall note that uniqueness in their class is not known, not even in Minkowski space \cite{LeFlochRendall2011}. A recent preprint of B.~Le Floch and P.~G.~LeFloch \cite{LeFlochLeFloch2026} treats fluids and vacuum with $T^2$ symmetry on the $3$-torus. The connection coefficients are only square integrable, so shocks and impulsive gravitational waves are included. Besides global existence and stability it contains an instability theorem: for data with rapid oscillations of the geometry the energy tensor receives a correction in the limit. That fast oscillations of the metric act like matter is also the idea of Section~\ref{sec:idea}. Their theorem is about sequences of oscillating data, ours about different solutions with the same data.

\emph{Selection.} For plane shocks of small amplitude in a non-relativistic barotropic gas in two dimensions the limit of vanishing viscosity, with a viscosity that depends on the density, selects the plane shock \cite{ChenChengVasseurWang2026}; a text that is not refereed and rests on this and other cited results treats pairs of plane waves and the collision of two weak shocks \cite{Chen2026PC10781}. For the relativistic Euler equations in one space dimension, without gravity, LeFloch and Pascual-de-Zulueta \cite{LeFlochPascual2026} consider Riemann data of any size and a Lorentz-invariant viscosity. For genuinely nonlinear laws whose speed of sound stays away from $0$ and from the speed of light, they show that self-similar viscous solutions converge to the classical solution. For relativistic fluids in more than one space dimension, and with gravity, we know of no published result of this kind. At almost every time the total entropy of a solution of Theorem~\ref{thm:B} is at most that of the given one, see Remark~\ref{rem:freedom}(4). So a rule that asks for the largest total entropy at every time excludes the new solutions. The criterion of Dafermos \cite{Dafermos1973} is different: it compares the rates at which entropy is produced at the moment when two solutions separate. For the bursts constructed here and a given time function these rates are equal if the burst lies in a sufficiently small ball, so by this criterion the given solution does not exclude them, see Remark~\ref{rem:freedom}(5). For the Euler equations the criterion does not always choose the classical solution \cite{ChiodaroliKreml2014,ChiodaroliFeireislKremlMarkfelder2026}. Whether a general principle, or a limit of more complete models, selects one of the solutions is one of the questions in Section~\ref{sec:questions}.

\subsection{What is not claimed}\label{sec:notclaimed}
\begin{itemize}[beginpenalty=10000]
\item We do not refute strong cosmic censorship, which is a statement about the maximal smooth development, and we do not say that general relativity is not deterministic. The statement concerns the Einstein--Euler system with the entropy inequality.
\item We do not say that no physical principle selects one of the solutions. Viscosity, heat conduction or a rule on entropy production may do this; for viscosity the class of solutions matters \cite{HuangZhou2026}.
\item The sets of data in Theorem~\ref{thm:A} are open among spherically symmetric data. We do not say that such data are typical. They are close to the background in $C^0$ but have steep gradients. In this theorem nothing is said about data without symmetry. Such data are the subject of Theorem~\ref{thm:dense}, which gives a set that is dense in the topology named there, and no open one.
\item The theorems of Section~\ref{sec:further} are not proved in this paper but in \cite{Companion}. Theorem~\ref{thm:D} there is a statement on \emph{maximal} developments and on the causal future of the sphere $X$. We do not say that a development that is not maximal contains the smooth one, or that the future is unique up to some moment of time.
\item Nothing is said about long times. Theorem~\ref{thm:C} gives a short time after the formation of the shock without a lower bound, and near its start the shock is weak, so that the possible bursts are weak, too, see \eqref{eq:weak}.
\item The velocity in a burst is continuous, and we do not show more. It is not claimed that bursts are a model of turbulence, or that they occur in real stars.
\item Not covered are the relativistic Euler equations in a fixed space-time, and non-uniqueness within spherical symmetry. Theorem~\ref{thm:B} does not cover monatomic gases; for these see Theorem~\ref{thm:gas}.
\end{itemize}

\subsection{How the paper is organised, and the use of AI}\label{sec:organised}
Section~\ref{sec:setting} contains the definitions, and simple facts on causality and isometries for $C^{1,1}$ metrics. Section~\ref{sec:bursts} proves Theorem~\ref{thm:B}. It can be read without the later sections. Sections~\ref{sec:cusp} and~\ref{sec:open} contain the proof of Theorem~\ref{thm:C} and, with Section~\ref{sec:bursts}, that of Theorem~\ref{thm:A}. Section~\ref{sec:further} states, without proofs, theorems of the companion paper \cite{Companion}, and lists questions that neither paper answers.

The results and proofs in this paper were developed with an AI system (Claude, by Anthropic) that was directed by the author. No human expert has checked the proofs at the date of this text. Theorems~\ref{thm:A} and~\ref{thm:B} depend on Theorem~B of \cite{Paper1}, a preprint that has not been refereed either. Theorem~B of \cite{Paper1} has not been checked in Lean in this generality; only a restricted form of it has a formal proof. Section~\ref{sec:ai} says what was done to find errors, and what has not been verified.

\section{Solutions, shocks and developments}\label{sec:setting}

\subsection{Conventions}\label{sec:conv}
The signature is $(-,+,+,+)$ and $G=c=1$. $M$ is a connected smooth manifold of dimension $4$, Hausdorff and with a countable basis. All metrics are Lorentzian and time-oriented. A metric is of class $C^{1,1}$ if in the charts of $M$ its components are $C^1$ with locally Lipschitz derivatives. Such a metric is twice differentiable almost everywhere, and its curvature, computed there by the usual formula, is a locally bounded function. This function is also the curvature in the sense of distributions, because the connection coefficients are Lipschitz. We put
\[
T^{ab}[g]:=\frac1{8\pi}G^{ab}[g].
\]
For vectors $v,w$ we write $vw$ for the tensor $v^aw^b$; $\ginv$ is the inverse metric and $|g|=-\det g$. The equation $\nabla_aV^a=0$, or $\ge0$, means $\partial_a(\sg\,V^a)=0$, or $\ge0$, in the sense of distributions. For tensors $|\cdot|$ is the Euclidean norm of the components in the chart under consideration. Smooth means $C^\infty$.

\subsection{The fluids}\label{sec:fluids}
We consider two kinds of perfect fluids. The energy density is $\eps$, the pressure $p$, the velocity $u$, and $w=\eps+p$. The energy tensor is $T=w\,uu+p\,\ginv$.

\emph{Barotropic fluids.} The pressure is a smooth function $p=p(\eps)$, where $\eps$ runs through $(0,\infty)$ or through an open interval of positive densities, and $w>0$. The sound speed is $c_s$, $c_s^2=p'(\eps)$. The function $n(\eps)>0$ is defined up to a constant factor by
\begin{equation}\label{eq:n}
\frac{dn}n=\frac{d\eps}{\eps+p}.
\end{equation}
The most important case is the \emph{radiation fluid}: $p=\eps/3$, $c_s^2=\frac13$, $n=c\,p^{3/4}$ with a constant $c>0$. Here $n$ is, up to the constant, the density of the thermodynamic entropy.

\emph{Gases.} The density $n>0$ of the particles is a second independent variable; $p=p(\eps,n)$ and the entropy per particle $s=s(\eps,n)$ are smooth functions on an open set of states, $w>0$, and there is a positive smooth function $\Te$, the temperature, with
\begin{equation}\label{eq:gibbs}
n\,\Te\,ds=d\eps-\frac wn\,dn .
\end{equation}
The sound speed is given by $c_s^2=\frac{\partial p}{\partial\eps}\big|_n+\frac nw\,\frac{\partial p}{\partial n}\big|_\eps$. An example is the \emph{ideal gas} $p=(\Gamma-1)(\eps-n)$, $1<\Gamma\le2$, with particles of mass $1$; then $c_s^2=\Gamma p/w$.

\begin{definition}[solution]\label{def:solution}
Let one of these laws be given. A \emph{solution} consists of a manifold $M$ as above, a metric $g$ of class $C^{1,1}$ on $M$, locally bounded measurable functions $\eps$, and $n$ for a gas, with values in the domain of the law, and a locally bounded measurable field $u$ of future directed unit timelike vectors, for a gas with $sn$ locally integrable, such that
\begin{equation}\label{eq:einstein}
G^{ab}[g]=8\pi\big[(\eps+p)u^au^b+p\,g^{ab}\big]\quad\text{almost everywhere on }M,
\end{equation}
and such that on $M$ in the sense of distributions
\begin{align}
&\text{for a barotropic fluid:}&&\nabla_a(nu^a)\ge0;\label{eq:entB}\\
&\text{for a gas:}&&\nabla_a(nu^a)=0,\qquad\nabla_a(s\,nu^a)\ge0.\label{eq:entG}
\end{align}
We allow that there is no fluid in a part of $M$. There $T=0$, and $n$ is put equal to $0$.
\end{definition}

By Section~\ref{sec:conv} equation \eqref{eq:einstein} holds almost everywhere if and only if it holds in the sense of distributions. No gravitational surface layers are possible in this class. It is the class in which shock waves are usually considered: across a shock the metric is $C^1$ in suitable coordinates, and its second derivatives jump together with the fluid variables.

\begin{lemma}[conservation laws]\label{lem:conservation}
Let $g$ be a metric of class $C^{1,1}$. Then $\nabla_aG^{ab}[g]=0$ in the sense of distributions. So every solution satisfies $\nabla_aT^{ab}=0$. In an open set in which a solution is smooth, $\nabla_a(nu^a)=0$, and for a gas also $u^a\partial_as=0$.
\end{lemma}

\begin{proof}
In a chart let $g_\rho$ be the convolution of $g$ with a mollifier of radius $\rho$. For $\rho\to0$ the metrics $g_\rho$ and their first derivatives converge locally uniformly to those of $g$; the second derivatives are locally bounded uniformly in $\rho$ and converge in $L^1_{loc}$. So the connection coefficients converge locally uniformly and $G[g_\rho]\to G[g]$ in $L^1_{loc}$. We can therefore pass to the limit in
\[
\partial_a\big(\sqrt{|g_\rho|}\,G^{ab}[g_\rho]\big)+\sqrt{|g_\rho|}\,\Gamma^b_{ac}[g_\rho]\,G^{ac}[g_\rho]=0 .
\]
For a smooth fluid $0=-u_b\nabla_aT^{ab}=w\nabla_au^a+u^a\partial_a\eps$. For a barotropic law the right side is $\frac wn\nabla_a(nu^a)$ by \eqref{eq:n}. For a gas $\nabla_au^a=-\frac1nu^a\partial_an$ by \eqref{eq:entG}, and the right side is $n\Te\,u^a\partial_as$ by \eqref{eq:gibbs}.
\end{proof}

\subsection{The entropy inequality}\label{sec:entropy}
For a gas \eqref{eq:entG} is the conservation of particles together with the second law of thermodynamics. For the radiation fluid \eqref{eq:entB} is the second law. For a general barotropic fluid \eqref{eq:entB} is the entropy condition of the theory of conservation laws, as the following lemma shows; it is known in greater generality, see \cite{FriedrichsLax1971,RuggeriStrumia1981}.

\begin{lemma}[concavity]\label{lem:concave}
Let the law be barotropic with $0<c_s^2<1$. In an orthonormal frame at a point consider $U^b=T^{0b}$ and $S=nu^0$ as functions of $(\eps,u)$. Then $(\eps,u)\mapsto U$ is a local diffeomorphism, and $S$ is a function of $U$ with $dS=-\frac nw\,u_b\,dU^b$ and with negative definite second derivative.
\end{lemma}

\begin{proof}
Let $\lambda_b=-\frac nwu_b$. As $u_bu^b=-1$ and $u_bdu^b=0$, differentiation of $T^{ab}=wu^au^b+pg^{ab}$ gives
\[
u_b\,dT^{ab}=-(d\eps\,u^a+w\,du^a),\qquad\text{hence}\qquad\lambda_b\,dT^{ab}=\frac nwd\eps\,u^a+n\,du^a=d(nu^a).
\]
By \eqref{eq:n} $d\frac nw=\frac n{w^2}(d\eps-dw)=-\frac n{w^2}dp$, so $d\lambda_b=-\frac nw\big(du_b-\frac{dp}wu_b\big)$. With $|du|^2=du_bdu^b\ge0$ it follows that
\[
d\lambda_b\,dT^{ab}=-\frac nw\Big[u^a\Big(w|du|^2+\frac{dp\,d\eps}w\Big)+2\,dp\,du^a\Big].
\]
Let $a=0$, $u^0=\gamma$, and note $dp=c_s^2d\eps$. As $du$ is orthogonal to $u$, $|du^0|\le(\gamma^2-1)^{1/2}|du|$. So
\[
2|dp\,du^0|\le2c_s^2(\gamma^2-1)^{1/2}|d\eps||du|\le c_s(\gamma^2-1)^{1/2}\Big(w|du|^2+\frac{c_s^2d\eps^2}w\Big),
\]
and $d\lambda_b\,dU^b\le-\frac nw\big(\gamma-c_s(\gamma^2-1)^{1/2}\big)\big(w|du|^2+\frac1wc_s^2d\eps^2\big)<0$ for $(d\eps,du)\ne0$. In particular $dU\ne0$ then, so $(\eps,u)\mapsto U$ is a local diffeomorphism, and $d\lambda_bdU^b$ is the second derivative of $S$ in the direction $dU$.
\end{proof}

\subsection{Shock points}\label{sec:shockpoints}

\begin{definition}[shock point]\label{def:shock}
Let a solution be given, $\Sigma\subset M$ a smooth embedded timelike hypersurface and $q\in\Sigma$. Suppose that there is fluid on both sides of $\Sigma$ near $q$, and that near $q$ the metric and the fluid variables are smooth on each side of $\Sigma$ up to $\Sigma$. Let $\nu$ be the unit conormal of $\Sigma$ for which the flux $j=nu^a\nu_a$ is positive; we assume that $j$ is not zero, and by Lemma~\ref{lem:sides} it then has the same sign on both sides. The fluid leaves the side \emph{ahead} of $\Sigma$, index $a$, and enters the side \emph{behind} $\Sigma$, index $b$. The point $q$ is a \emph{shock point} if entropy is produced strictly at $q$:
\begin{itemize}
\item for a barotropic fluid, $\Lambda:=j_b/j_a>1$;
\item for a gas, $s_b>s_a$. (Here $j_a=j_b$, since $\nabla_a(nu^a)=0$.)
\end{itemize}
\end{definition}

\emph{Behind} is thus the side on which the fluid is after it has passed the shock. The points of $\Sigma$ near a shock point are shock points, too. The definition contains the requirement that $g$ is $C^1$ in the charts in which it is smooth on both sides up to $\Sigma$. This is no restriction for ordinary shocks. If metric and fluid are smooth on each side, and the first and second fundamental forms of $\Sigma$ from both sides agree, then Gaussian coordinates based on $\Sigma$ are smooth on each side, and in them $g$ is $C^1$.

By Lemma~\ref{lem:conservation} the jumps satisfy $[T^{ab}]\nu_b=0$.

\begin{lemma}\label{lem:sides}
Let metric and fluid be smooth on both sides of a smooth timelike hypersurface $\Sigma$ up to $\Sigma$, with $g\in C^1$, fluid on both sides and $[T^{ab}]\nu_b=0$. Then at each point of $\Sigma$ the number $u^a\nu_a$ is positive on both sides, negative on both sides, or zero on both sides. If it is not zero, there is a rest frame of $\Sigma$ in which the fluid moves in the direction normal to $\Sigma$ on both sides.
\end{lemma}

\begin{proof}
Let $u\cdot\nu=u^a\nu_a$ and $u_{\tan}=u-(u\cdot\nu)\nu$. The part of $T^{ab}\nu_b$ that is tangential to $\Sigma$ is $V=w\,(u\cdot\nu)\,u_{\tan}$. It is the same from both sides. As $g(u_{\tan},u_{\tan})=-1-(u\cdot\nu)^2<0$ and $u_{\tan}$ is future directed, $V$ is future timelike, past timelike or $0$ according to the sign of $u\cdot\nu$. If $V\neq0$, take its direction as the time axis. In this frame $u_{\tan}$ has no spatial part on either side.
\end{proof}

For radiation the jump conditions lead to a simple formula.

\begin{lemma}[shocks in a radiation fluid]\label{lem:radshock}
Let $p=\eps/3$, and let the states on the two sides of $\Sigma$ be different. In the rest frame of $\Sigma$ of Lemma~\ref{lem:sides}, in which there is no tangential velocity on either side, let the fluid enter with the speed $v=v_a$ and leave with the speed $v_b$. Then
\begin{equation}\label{eq:radshock}
v_av_b=\frac13,\qquad\frac{p_b}{p_a}=\frac{9v^2-1}{3(1-v^2)},\qquad\Lambda^4=\frac{9v^2-1}{27v^4(1-v^2)}=1+\frac{(3v^2-1)^3}{27v^4(1-v^2)} .
\end{equation}
So $\Lambda>1$ if and only if $p_b>p_a$: every compressive shock consists of shock points, however weak it is.
\end{lemma}

\begin{proof}
The jump conditions say that $m=4p\gamma^2v$ and $mv+p$ are the same on both sides, $\gamma=(1-v^2)^{-1/2}$. The first gives $p=m(1-v^2)/4v$, so the second is that $\frac34v+\frac1{4v}$ is the same on both sides. As $v_a\ne v_b$, this is $v_av_b=\frac13$, and the quotient of the pressures follows. As $n\propto p^{3/4}$ and $j=n\gamma v$,
\[
\Lambda^4=\Big(\frac{p_b}{p_a}\Big)^3\frac{(\gamma_bv_b)^4}{(\gamma_av_a)^4}=\Big(\frac{9v^2-1}{3(1-v^2)}\Big)^3\frac{(1-v^2)^2}{(9v^2-1)^2v^4}.
\]
The last equation in \eqref{eq:radshock} holds because $27v^6-27v^4+9v^2-1=(3v^2-1)^3$. Both $\Lambda>1$ and $p_b>p_a$ say $v^2>\frac13$.
\end{proof}

\subsection{Causality and developments}\label{sec:causality}
A causal curve is a locally Lipschitz curve whose derivative is almost everywhere a non-zero causal vector, future directed or past directed throughout. $J^+(X)$ is the union of $X$ and of all future directed causal curves that start in $X$; $J^-(X)$ is defined in the same way. A hypersurface $S_0$ is a \emph{Cauchy surface} if every inextendible causal curve meets it for exactly one value of its parameter. These notions depend only on the light cones, and so on the metric and not on the sound speed; for metrics of low regularity see \cite{ChruscielGrant2012,KunzingerEtAl2014}. The few facts that we need are proved here.

\begin{definition}[development]\label{def:development}
Let $S_0$ be a $3$-manifold with initial data, that is, with a Riemannian metric $\bar g$, a symmetric tensor $k$ and fluid variables. A \emph{development} of these data is a solution $(M,g,\dots)$ with an embedding of $S_0$ as a smooth spacelike Cauchy surface, such that $g$ induces $\bar g$ and $k$ on $S_0$, and such that at almost every point of $S_0$ the fluid variables are continuous (after a change on a set of measure zero in $M$) and have the given values there. The data are \emph{smooth} if $\bar g,k$ and the fluid variables are.
\end{definition}

Let $S_0$ be a smooth spacelike Cauchy surface and $M^\pm:=J^\pm(S_0)\setminus S_0$, the \emph{future} and the \emph{past} of $S_0$.

\begin{lemma}\label{lem:Mpm}
$M$ is the disjoint union of $M^-$, $S_0$ and $M^+$, and $M^\pm$ are open. A future directed causal curve that starts in $S_0\cup M^+$ stays in $M^+$ after its start.
\end{lemma}

\begin{proof}
Every point outside $S_0$ lies on an inextendible causal curve, which meets $S_0$, and so belongs to $M^+$ or $M^-$. It does not belong to both, for otherwise there is an inextendible causal curve that meets $S_0$ twice. The last statement follows in the same way. Let $Y$ be a smooth future directed timelike vector field. Every integral curve of $Y$ meets $S_0$ exactly once and transversally. So the flow of $Y$, starting on $S_0$, is a diffeomorphism of an open subset of $\RR\times S_0$ onto $M$, and $M^\pm$ are the images of the points with positive and with negative first coordinate.
\end{proof}

\begin{lemma}[limit curves]\label{lem:limit}
Let $h$ be a complete Riemannian metric on $M$, and let continuous Lorentzian metrics $g_k$ converge locally uniformly to $g$, with converging time orientations. Let $\gamma_k:[0,\infty)\to M$ be past directed $g_k$-causal curves, parametrised by $h$-length, with $\gamma_k(0)\to x$. A subsequence converges locally uniformly to a past directed $g$-causal curve $\gamma:[0,\infty)\to M$ that has no past endpoint.
\end{lemma}

\begin{proof}
The curves are Lipschitz with constant $1$, and closed $h$-balls are compact. By the theorem of Arzel\`a and Ascoli a subsequence converges locally uniformly to a curve $\gamma$ with Lipschitz constant $1$. Let $z\in M$. In a chart around $z$ in which $g$ is the Minkowski metric at $z$ there are a neighbourhood $V$ of $z$ and a constant $C$ such that for large $k$ every past directed $g_k$-causal vector $\xi$ over $V$ has $-\xi^0\ge|\xi|_h/C$. So if $\gamma([\sigma,\sigma'])\subset V$, then for large $k$ also $\gamma_k([\sigma,\sigma'])\subset V$, and in the limit
\begin{equation}\label{eq:decrease}
x^0(\gamma(\sigma))-x^0(\gamma(\sigma'))\ge(\sigma'-\sigma)/C .
\end{equation}
Hence $\gamma'\ne0$ almost everywhere. The derivatives of $\gamma_k$ converge weakly$^*$ in $L^\infty$ to $\gamma'$, and the past causal vectors form a closed convex cone that depends continuously on point and metric, so $\gamma'$ is past causal almost everywhere. If $\gamma(\sigma)\to z$ for $\sigma\to\infty$, then \eqref{eq:decrease} holds for some $\sigma$ and all $\sigma'>\sigma$. This is impossible, as $x^0$ is bounded on $V$.
\end{proof}

A causal curve without past endpoint has infinite $h$-length to the past, because $h$ is complete. So it can be parametrised as in the lemma.

\begin{lemma}[changes in a compact set]\label{lem:stable}
Let $S_0$ be a smooth spacelike Cauchy surface for $g$, and let $\mathcal K\subset M^+$ be compact. If $g'$ is a continuous Lorentzian metric with $g'=g$ outside $\mathcal K$ that is sufficiently close to $g$ on $\mathcal K$ in $C^0$, then $S_0$ is a Cauchy surface for $g'$.
\end{lemma}

\begin{proof}
If $g'$ is close to $g$, the field $Y$ of Lemma~\ref{lem:Mpm} is timelike for $g'$ and defines its time orientation. We show first that a future directed $g'$-causal curve $\gamma$ meets $S_0$ at most once. Let $\gamma(t_0)\in S_0$. Near $S_0$ the two metrics coincide, so $\gamma(t)\in M^+$ for $t>t_0$ close to $t_0$ by Lemma~\ref{lem:Mpm}. If $\gamma$ returns to $S_0$, let $t_1>t_0$ be the first time. Then $\gamma\big((t_0,t_1)\big)\subset M^+$, and shortly before $t_1$ the curve is $g$-causal and goes from $M^+$ to $S_0$. This contradicts Lemma~\ref{lem:Mpm}.

Suppose that the lemma is false. Then there are metrics $g_k$ that converge uniformly to $g$, $g_k=g$ outside $\mathcal K$, and inextendible $g_k$-causal curves $\gamma_k$ that do not meet $S_0$. Each lies in $M^+$ or in $M^-$ and meets $\mathcal K$, for otherwise it is $g$-causal and meets $S_0$. So $\gamma_k\subset M^+$, and there are points $x_k\in\mathcal K$ on $\gamma_k$. We may assume $x_k\to x\in\mathcal K$. Apply Lemma~\ref{lem:limit} to the parts of $\gamma_k$ to the past of $x_k$. The limit $\gamma$ is $g$-causal, starts at $x\in M^+$ and has no past endpoint. Continued from $x$ to the future by an integral curve of $Y$, which stays in $M^+$, it is inextendible, so it meets $S_0$, say at $\gamma(\sigma)$, and $\gamma(\sigma+1)\in M^-$. As $M^-$ is open, $\gamma_k(\sigma+1)\in M^-$ for large $k$, a contradiction.
\end{proof}

\begin{proposition}[the common smooth part]\label{prop:common}
Let $S_0$ be a smooth spacelike Cauchy surface of a solution $M$, let $X\subset M^+$ be compact, and $D:=M\setminus J^+(X)$. Then $D$ is open and connected, and $S_0$ is a Cauchy surface of $D$. If $M$ is smooth on $D$, then $D$ is a smooth globally hyperbolic development of the data on $S_0$, and $D$ is contained in every development that is equal to $M$ outside $J^+(X)$.
\end{proposition}

\begin{proof}
\emph{$J^+(X)$ is closed.} Let $x_k\in J^+(X)$, $x_k\to x$. Let $\gamma_k$ be past directed causal curves from $x_k$ to a point $\gamma_k(\sigma_k)\in X$, continued to the past without endpoint and parametrised by $h$-length. Let $\gamma$ be a limit curve by Lemma~\ref{lem:limit}, with $g_k=g$. As in the last proof there is a $\sigma$ with $\gamma(\sigma)\in M^-$ (if $x\in M^-\cup S_0$ this is clear). So $\gamma_k(\sigma)\in M^-$ for large $k$, and $\sigma_k<\sigma$ since $X\subset M^+$. For a subsequence $\sigma_k\to\sigma_\infty$, and $\gamma(\sigma_\infty)\in X$. So $x\in J^+(X)$.

So $D$ is open. With a point it contains the past $J^-$ of the point, and it contains $S_0\cup M^-$. Hence every point of $D$ is joined to $S_0$ within $D$, and $S_0$ is connected because $M$ is, by the proof of Lemma~\ref{lem:Mpm}.

\emph{$S_0$ is a Cauchy surface of $D$.} Let $\gamma$ be an inextendible causal curve of $D$. If it is inextendible in $M$, it meets $S_0$ exactly once. Otherwise it has an endpoint $z\in M\setminus D=J^+(X)$. This is not a past endpoint, for then $\gamma\subset J^+(z)\subset J^+(X)$. So $z$ is a future endpoint. Continue $\gamma$ beyond $z$ to an inextendible curve of $M$. The new part lies in $J^+(X)\subset M^+$, so the point where the whole curve meets $S_0$ lies on $\gamma$. The last sentence of the proposition is clear.
\end{proof}

\begin{remark}[the maximal development]\label{rem:max}
In Theorem~\ref{thm:A} let $X$ be the sphere on which the shock begins. All futures constructed there are equal to $M$ outside $J^+(X)$, so they all contain the same smooth globally hyperbolic development $D$. For smooth solutions with positive density there is a unique maximal globally hyperbolic development \cite{FouresBruhat1958,ChoquetBruhatGeroch1969}. It contains $D$, and there is no contradiction to its uniqueness: the futures differ where they are no longer smooth. Theorem~\ref{thm:D}, a result of the companion paper, says more: $D$ is contained in \emph{every} maximal development in the wide sense of Definition~\ref{def:wide}, whether or not it was constructed here. Here ``globally hyperbolic'' refers to the light cones. In the literature on fluids without gravity it refers to the sound cones, and then the shock lies \emph{inside} the maximal classical development, see \cite{Christodoulou2019,AbbresciaBlueSbierskiSpeck2025}.
\end{remark}

\begin{remark}[future developments]\label{rem:boundary}
In Theorems~\ref{thm:A} and~\ref{thm:C} only the future of $S_0$ is given, and $M$ has $S_0$ as its boundary. Then we call $S_0$ a Cauchy surface of $M$ if $S_0$ is spacelike and every causal curve of $M$, followed to the past as far as this is possible in $M$, ends on $S_0$. The statements of this section remain true, with $M^-=\emptyset$: by the following lemma a thin collar can be attached to $M$ in the past of $S_0$ so that $S_0$ is a Cauchy surface of the larger manifold $\hat M$ in the usual sense. We apply the statements to $\hat M$, and in Lemma~\ref{lem:stable} to the metric that is $g'$ on $M$ and unchanged in the collar. The proofs above do not use Einstein's equations.
\end{remark}

\begin{lemma}[a collar]\label{lem:collar}
Let $M$ have the spacelike boundary $S_0$, let $g$ be of class $C^{1,1}$ up to $S_0$, and let $S_0$ be a Cauchy surface of $M$ in the sense of Remark~\textup{\ref{rem:boundary}}. Then $M$ is contained in a manifold $\hat M=M\cup\{\text{collar of }S_0\}$ with a metric of class $C^{1,1}$ that extends $g$, in which every inextendible causal curve meets $S_0$ for exactly one value of its parameter.
\end{lemma}

\begin{proof}
Attach $(-1,0]\times S_0$ to $M$ along $\{0\}\times S_0$ and extend $g$ to it: extend the components in charts, use a partition of unity, and restrict to a neighbourhood of $S_0$ in which the result is Lorentzian. Let $t$ be the first coordinate, continued to a neighbourhood of $S_0$ in $M$ as a smooth function that is positive in the interior. As $S_0$ is spacelike, $dt$ is timelike near $S_0$. Let $\pi$ be the projection of the collar to $S_0$ and $h$ a complete Riemannian metric on $S_0$. There are continuous functions $\rho>0$ and $C\ge1$ on $S_0$ with $dt(v)>0$ and $|d\pi(v)|_h\le C\,dt(v)$ for every future causal vector $v$ over $\{-\rho<t\le0\}$. Let $\delta$ be a smooth function on $S_0$ with
\[
0<\delta\le\min(\rho,1),\qquad\delta\,C\le\tfrac12,\qquad|d\delta|_h\,C\le\tfrac12 .
\]
(Take $\delta=\sum_ic_i\varkappa_i$ with a locally finite partition of unity $\varkappa_i$ with compact supports and sufficiently small constants $c_i>0$.) The collar is $\{-\delta<t\le0\}$. On it let $\varsigma=t/(\delta\circ\pi)\in(-1,0]$. For a future causal vector $v$, as $|t|<\delta$,
\[
d\varsigma(v)=\frac{dt(v)}\delta-\frac{t\,d\delta(v)}{\delta^2}\ge\frac{dt(v)}\delta\big(1-|d\delta|_hC\big)\ge\frac{dt(v)}{2\delta},\qquad|d\pi(v)|_h\le2C\delta\,d\varsigma(v)\le d\varsigma(v).
\]
Let $\gamma$ be an inextendible causal curve of $\hat M$. \emph{It meets $S_0$.} If it has a point in $M$, follow it from there to the past; it reaches $S_0$ by hypothesis. If it has a point in the collar, follow it to the future. If it did not reach $S_0$, it would stay in the collar, $\varsigma$ would increase to a limit in $(-1,0]$, the curve $\pi\circ\gamma$ would have $h$-length at most $1$ and converge in $S_0$, and $\gamma$ would have a future endpoint in $\hat M$. \emph{It meets $S_0$ only once.} Near $S_0$ the function $t$ increases along $\gamma$. So just before each meeting $\gamma$ is in $\{t<0\}$, and just after it in the interior of $M$. Between two consecutive meetings it would stay in the interior of $M$, and just before the second one it would be in $\{t<0\}$, a contradiction.
\end{proof}

The following class is used only in Section~\ref{sec:further}, in Theorem~\ref{thm:D}.

\begin{definition}[developments in the wide sense]\label{def:wide}
Let data on $S_0$ be given for a barotropic law with $0<p'\le1$, with the density $\eps_0$, the velocity $u_0$ and $n_0=n(\eps_0)$. A \emph{future development in the wide sense} is a manifold $M$ with the boundary $S_0$, a metric $g$ of class $C^{1,1}$ up to $S_0$ that induces $\bar g$ and $k$ on $S_0$ and for which $S_0$ is a Cauchy surface of $M$, a locally bounded measurable function $\eps\ge0$ and, where $\eps>0$, a measurable field $u$ of future directed unit timelike vectors, such that Einstein's equations \eqref{eq:einstein} hold almost everywhere, with $T=0$ and $nu=0$ where $\eps=0$, and
\begin{equation}\label{eq:entS0}
-\int_M nu^a\,\partial_a\varphi\,dV\ \ge\ \int_{S_0}\varphi\,n_0\,\big(-g(u_0,\mathsf n)\big)\,dS
\end{equation}
for all Lipschitz functions $\varphi\ge0$ with compact support in $M$. Here $\mathsf n$ is the future unit normal of $S_0$, which points into $M$.
\end{definition}

For such a development $T$ and $nu$ are locally bounded: $T$ because the curvature is, and then $nu$, because $p'\le1$. The inequality \eqref{eq:entS0} is \eqref{eq:entB} together with the statement that no entropy disappears on $S_0$. The future developments in the sense of Definition~\ref{def:development} and Remark~\ref{rem:boundary} satisfy it. To see this, apply \eqref{eq:entB} to $\varphi\min(t/\delta,1)$ with a time function $t$ that vanishes on $S_0$, let $\delta\to0$, and use that the fluid variables are bounded near the support of $\varphi$ and continuous at almost every point of $S_0$.

\subsection{Isometry relative to the initial surface}\label{sec:isometry}

\begin{definition}\label{def:isometric}
Two developments $(M,g)$, $(M',g')$ of the same data on $S_0$ are \emph{isometric relative to $S_0$} if there is a $C^2$ diffeomorphism $\psi:M\to M'$ with $\psi^*g'=g$ that preserves the time orientation and maps the points of $S_0$ to the same points of $S_0$.
\end{definition}

This is the usual notion of equality for solutions of the initial value problem in general relativity.

\begin{lemma}[isometries near a common part]\label{lem:rigid}
Let $g,g'$ be metrics of class $C^{1,1}$ on $M$ and $\psi$ a $C^2$ diffeomorphism of $M$ with $\psi^*g'=g$. Let $N\subset M$ be open and connected with $g=g'$ on $N$. If $\psi(x)=x$ and $d\psi_x=1$ for one $x\in N$, then $\psi=\id$ on $N$. More generally, let $R$ be another $C^2$ diffeomorphism with $R^*g'=g$ on $N$. If $\psi(x)=R(x)$ and $d\psi_x=dR_x$ for one $x\in N$, then $\psi=R$ on $N$.
\end{lemma}

\begin{proof}
The first statement is the second one with $R=\id$. Let $F$ be the set of all $x\in N$ with $\psi(x)=R(x)$ and $d\psi_x=dR_x$. It is closed in $N$ and not empty. On $N$ both $\phi=\psi$ and $\phi=R$ satisfy
\begin{equation}\label{eq:isom}
\partial_a\partial_b\phi^d=\Gamma^c_{ab}\,\partial_c\phi^d-\Gamma'^d_{ef}(\phi)\,\partial_a\phi^e\,\partial_b\phi^f
\end{equation}
with the connection coefficients $\Gamma$ of $g$ and $\Gamma'$ of $g'$. Let $x\in F$. Along a short curve that starts at $x$, \eqref{eq:isom} is a system of ordinary differential equations for $(\phi,d\phi)$ whose right side is Lipschitz in $(\phi,d\phi)$, because $\Gamma'$ is locally Lipschitz. The two solutions have the same initial values. So they agree, and $F$ is open.
\end{proof}

If $\psi$ is an isometry relative to $S_0$ of two metrics $g,g'$ on $M$ that coincide near $S_0$, then $d\psi_x=1$ for $x\in S_0$, since $d\psi_x$ is the identity on $T_xS_0$ and maps the future unit normal to itself. So Lemma~\ref{lem:rigid} applies to every connected open set $N$ that meets $S_0$ and on which $g=g'$.

\section{Bursts behind a shock}\label{sec:bursts}

In this section we show that behind every shock point of a radiation fluid, and of many gases, the solution can be changed in small sets, and nowhere else. Section~\ref{sec:facts} collects what we need from \cite{Paper1}. The algebra is in Section~\ref{sec:algebra}, the theorem in Section~\ref{sec:burstthm}, its proof in Sections~\ref{sec:cells} to~\ref{sec:different}, and consequences for the initial value problem in Section~\ref{sec:consequences}.

\subsection{Facts from \texorpdfstring{\cite{Paper1}}{the first paper}}\label{sec:facts}

A tensor $A^{ab}$ is \emph{positive definite}, $A>0$, if $A^{ab}\xi_a\xi_b>0$ for all covectors $\xi\ne0$. For a timelike vector $J$ let $|J|=(-g(J,J))^{1/2}$. The \emph{angle} $\ang(J,J')$ of two future timelike vectors is their hyperbolic distance, $\cosh\ang(J,J')=-g(J,J')/|J||J'|$. For a timelike $J$ with $\hat u=J/|J|$ let $|\cdot|_J$ be the norm on tensors that belongs to the positive definite inner product $g+2\,g(\hat u,\cdot)\,g(\hat u,\cdot)$. As long as $J/|J|$ stays in a compact set of timelike directions, $|\cdot|_J$ and $|\cdot|$ are equivalent.

\begin{definition}[{\cite[Definitions 2.1 and 2.2]{Paper1}}]\label{def:sub}
A \emph{law} is an open interval $I$ with smooth functions $\eps,p,n:I\to\RR$ such that $w:=\eps+p>0$ and $n>0$; $\kappa:=w/n^2$. A \emph{strict subsolution} for a law on an open set $\Omega\subset\RR^4$ is a triple $(g_0,J_0,s_0)$ of a smooth Lorentzian metric, a smooth timelike vector field and a smooth function $s_0:\Omega\to I$ with
\begin{gather}
\tr T[g_0]=3p(s_0)-\eps(s_0),\qquad\nabla_aJ_0^a=0,\label{eq:sub1}\\
A_0:=T[g_0]-p(s_0)\,g_0^{-1}-\kappa(s_0)\,J_0J_0\ \text{ positive definite},\qquad|J_0|>n(s_0).\label{eq:sub2}
\end{gather}
\end{definition}

The tensor $A_0$ is the energy tensor of the unresolved motion: $g_0$ and $J_0$ are the averages of the metric and of the current $nu$ of a fluid that moves irregularly on small scales. The parameter of the law is called $s$ in \cite{Paper1}. It has nothing to do with the entropy per particle of a gas.

\begin{theorem}[{\cite[Theorem B]{Paper1}}]\label{thm:P1}
For every law, every strict subsolution $(g_0,J_0,s_0)$ on $\Omega$ and every continuous $\eta_0:\Omega\to(0,1)$ there are a Lorentzian metric $g\in C^2(\Omega)$ and a continuous unit timelike vector field $u$ with
\begin{enumerate}
\item $G^{ab}[g]=8\pi\big[(\eps(s_0)+p(s_0))u^au^b+p(s_0)g^{ab}\big]$ at every point of $\Omega$;
\item $\nabla_a(n(s_0)u^a)=0$ in the sense of distributions;
\item $|g-g_0|+|\partial g-\partial g_0|\le\eta_0$, and $\sg\,n(s_0)u^a=\sqrt{|g_0|}\,J_0^a+\partial_b\beta^{ab}$ with a continuous antisymmetric $\beta$, $|\beta|\le\eta_0$; moreover $J_0$ is timelike for $g$ and $g(u,J_0)<0$.
\end{enumerate}
\end{theorem}

The density, the pressure and the particle density of the exact solution are thus \emph{equal} to the smooth functions $\eps(s_0),p(s_0),n(s_0)$. Only the velocity is not smooth.

\begin{lemma}[{\cite[Lemma 5.4]{Paper1}}]\label{lem:P1boundary}
Let $w_0=w(s_0)$ and $n_0=n(s_0)$, and let $|\cdot|_{J_0}$ be the norm that belongs to $g_0$ and $J_0$. Suppose that near a point of $\partial\Omega$
\begin{equation}\label{eq:bdcond}
\tr A_0\ge\frac{|A_0|}{K_0},\qquad|A_0|\le K_0w_0,\qquad|J_0|\le K_0n_0 .
\end{equation}
Then the metric in Theorem~\textup{\ref{thm:P1}} can be chosen such that near this point $|\partial^2(g-g_0)|_{J_0}\le K(K_0)\,w_0$, $|u|_{J_0}\le K(K_0)$ and $\ang(J_0,u)\le K(K_0)$, where the angle is measured with $g$. If \eqref{eq:bdcond} holds on all of $\Omega$ with one constant $K_0$, then the metric can be chosen such that these bounds hold on all of $\Omega$ with one constant $K(K_0)$.
\end{lemma}

We have omitted statements on stationary solutions. In the lemma we have also omitted that one metric serves for all points and all constants $K_0$ at the same time, and a statement on extensions of class $C^2$. We use the last sentence of the lemma, because we need the bounds at all boundary points for one and the same solution.

The third fact is a version of \cite[Lemma 5.5]{Paper1} for currents that are only bounded. The proof is the same.

\begin{lemma}[no layer on the boundary]\label{lem:glue}
Let $\Omega_0\subset\RR^4$ be open and let $\beta^{ab}$ be continuous and antisymmetric on $\Omega_0$ with $|\beta(x)|\le K\dist(x,\RR^4\setminus\Omega_0)^2$. Suppose that the distribution $f^a:=\partial_b\beta^{ab}$ on $\Omega_0$ is a function that is bounded on bounded sets. Then $1_{\Omega_0}\beta$ is continuous on $\RR^4$, and in the sense of distributions
\[
\partial_b\big(1_{\Omega_0}\beta^{ab}\big)=1_{\Omega_0}f^a,\qquad\partial_a\big(1_{\Omega_0}f^a\big)=0\qquad\text{on }\RR^4 .
\]
\end{lemma}

\begin{proof}
For $r>0$ let $\chi_r$ be smooth, $0\le\chi_r\le1$, $\chi_r=0$ where $\dist(x,\RR^4\setminus\Omega_0)\le r$, $\chi_r=1$ where this distance is at least $2r$, and $|\partial\chi_r|\le K'/r$. For a test function $\varphi$ on $\RR^4$
\[
\int_{\Omega_0}f^a\varphi\,dx=\lim_{r\to0}\int\chi_r\varphi\,\partial_b\beta^{ab}\,dx=-\lim_{r\to0}\int\big(\varphi\,\partial_b\chi_r+\chi_r\,\partial_b\varphi\big)\beta^{ab}\,dx=-\int_{\Omega_0}\beta^{ab}\,\partial_b\varphi\,dx,
\]
since $|\beta^{ab}\partial_b\chi_r|\le K'r^{-1}K(2r)^2$. This is the first equation. The second one follows, because $\beta$ is antisymmetric.
\end{proof}

\subsection{The algebra of a burst}\label{sec:algebra}
Let a smooth fluid be given, with the energy tensor $T=w\,uu+p\,\ginv$ and the current $nu$. We keep the metric, and with it $T$. We ask whether the same $T$ can be the average of a fluid with a lower pressure $p'$ that moves irregularly around the mean velocity $u$. According to \eqref{eq:sub2} the average current $J_0=\mu\,nu$ has to be longer than the density $n'$ of this fluid, and
\begin{equation}\label{eq:A0}
A_0=T-p'\ginv-\frac{\eps'+p'}{n'^2}J_0J_0=(p-p')(\ginv+uu)+\Big(\eps+p'-(\eps'+p')\frac{\mu^2n^2}{n'^2}\Big)uu
\end{equation}
has to be positive definite. This is so if and only if both brackets are positive:
\begin{equation}\label{eq:algebra}
p'<p,\qquad(\eps+p')\,n'^2>(\eps'+p')\,\mu^2n^2,\qquad\text{and in addition}\qquad n'<\mu n .
\end{equation}
The trace condition in \eqref{eq:sub1} is $\eps'-3p'=\eps-3p$, since the trace of $T$ does not change.

\subsubsection*{Radiation} The trace condition is $0=0$. It puts no restriction on $p'$, and this is why radiation is the simplest case. Let
\[
p'=y^4p,\qquad\eps'=3p',\qquad n'=y^3n,\qquad\mu=1-\theta,\qquad0<y<1,\ 0<\theta<1 .
\]
Then
\begin{equation}\label{eq:A0rad}
A_0=p\,(1-y^4)(\ginv+uu)+p\Big(3+y^4-\frac{4(1-\theta)^2}{y^2}\Big)uu,
\end{equation}
and \eqref{eq:algebra} becomes
\begin{equation}\label{eq:window}
y^3<1-\theta<\Phi(y),\qquad\Phi(y):=\tfrac12\,y\,(3+y^4)^{1/2}.
\end{equation}
For every $y\in(0,1)$ there are such $\theta$, because $y^6<\frac14y^2(3+y^4)$ means $y^4<1$. The function $\Phi$ increases from $\Phi(0)=0$ to $\Phi(1)=1$. So $1-\theta<1$: the entropy current becomes shorter by the factor $1-\theta$ when pressure turns into motion. Only a shock can pay for this. It has increased the entropy flux by the factor $\Lambda$, and if $(1-\theta)\Lambda>1$, entropy still increases across it. There are $\theta$ with this property and with \eqref{eq:window} if and only if
\begin{equation}\label{eq:ymin}
y_{\min}<y<1,\qquad\text{where}\qquad\Phi(y_{\min})=\frac1\Lambda .
\end{equation}

\subsubsection*{Gases} Particles are conserved, so $\mu=1$. What decreases is the entropy per particle, from $s$ to a value $\sst$. Inside the burst the fluid is isentropic. The conditions at a shock point $q$, with the state $b$ behind the shock, are the following.

\begin{definition}[condition (W)]\label{def:W}
A shock point of a gas satisfies \textup{(W)} if there are a number $\sst\in(s_a,s_b)$ and a state $(\eps',p',n')$ of the gas with the entropy $\sst$ per particle and with $c_s'^2\ne\frac13$ such that
\begin{equation}\label{eq:W}
\eps'-3p'=\eps_b-3p_b,\qquad p'<p_b,\qquad n'<n_b,\qquad(\eps_b+p')\,n'^2>(\eps'+p')\,n_b^2 .
\end{equation}
\end{definition}

\begin{lemma}[when (W) holds]\label{lem:W}
Put $p_\eps=\frac{\partial p}{\partial\eps}\big|_n$. If at the state behind the shock $p_\eps$ lies strictly between $\frac13$ and $\frac23-c_s^2$, then \textup{(W)} holds, no matter how weak the shock is. For the ideal gas $p=(\Gamma-1)(\eps-n)$ this condition is
\begin{equation}\label{eq:idealW}
\frac43<\Gamma<\frac53\qquad\text{and}\qquad c_s^2<\frac53-\Gamma\quad\text{behind the shock.}
\end{equation}
\end{lemma}

For $\Gamma=\frac75$, the index of air at moderate temperatures, \eqref{eq:idealW} says $p_b<\frac47n_b$: the pressure behind the shock is less than $\frac47$ of the rest energy density. Lemma~\ref{lem:W} does not cover the monatomic gas, $\Gamma=\frac53$; for this gas see Theorem~\ref{thm:gas}.

\begin{proof}
From \eqref{eq:gibbs} and $c_s^2=p_\eps+\frac nwp_n$, $p_n=\frac{\partial p}{\partial n}\big|_\eps$, the Jacobian determinant of $(\eps,n)\mapsto(s,\eps-3p)$ is
\begin{equation}\label{eq:jacobian}
\frac{\partial(s,\eps-3p)}{\partial(\eps,n)}=\frac1{n\Te}\Big(-3p_n+\frac wn(1-3p_\eps)\Big)=\frac w{n^2\Te}\,(1-3c_s^2).
\end{equation}
If $p_\eps$ lies strictly between $\frac13$ and $\frac23-c_s^2$, then $c_s^2\ne\frac13$. So for every small $\varsigma>0$ there is exactly one state $(\eps',n')$ near $(\eps_b,n_b)$ with entropy $\sst=s_b-\varsigma$ and with $\eps'-3p'=\eps_b-3p_b$, and it depends smoothly on $\varsigma$. Let $\delta=\eps_b-\eps'$ and $\bar\nu=n_b-n'$. All state functions in the following three equations are taken at $b$. The condition $\eps'-3p'=\eps_b-3p_b$ says $(1-3p_\eps)\delta=3p_n\bar\nu$ to first order in $\varsigma$, and $p_n=\frac wn(c_s^2-p_\eps)$. So to first order
\begin{align*}
\bar\nu&=\delta\,\frac{n\,(1-3p_\eps)}{3w\,(c_s^2-p_\eps)},\\
n\Te\varsigma&=\delta-\frac wn\bar\nu=\delta\,\frac{3c_s^2-1}{3(c_s^2-p_\eps)},\\
(\eps_b+p')-(\eps'+p')\frac{n_b^2}{n'^2}&=\delta-\frac{2w}n\bar\nu=\delta\,\frac{3c_s^2+3p_\eps-2}{3(c_s^2-p_\eps)} .
\end{align*}
Either $\frac13<p_\eps<\frac23-c_s^2$, and then $c_s^2<\frac13<p_\eps$; or $\frac23-c_s^2<p_\eps<\frac13$, and then $p_\eps<\frac13<c_s^2$. In both cases the three quotients are positive. So for small $\varsigma>0$ we have $\delta>0$, $\bar\nu>0$, $p_b-p'=\frac13\delta>0$, and the last inequality in \eqref{eq:W} holds. Moreover $c_s'^2\ne\frac13$ and $\sst>s_a$ for small $\varsigma$.

For the ideal gas $p_\eps=\Gamma-1$. The first case is \eqref{eq:idealW}; there $\Gamma<\frac53$ follows from $c_s^2>0$. The second case does not occur: it requires $c_s^2>\frac13$ and $\Gamma-1<\frac13$, but $c_s^2=\Gamma p/w<\Gamma-1$ since $w=n+\frac\Gamma{\Gamma-1}p$. For $\Gamma=\frac75$ and $x=p/n$ we have $c_s^2=\frac{1.4x}{1+3.5x}$, and this is less than $\frac4{15}$ if and only if $x<\frac47$.
\end{proof}

\subsection{The theorem}\label{sec:burstthm}

\begin{theorem}[bursts behind a shock]\label{thm:bursts}
Let $(M,g,\dots)$ be a solution for the radiation fluid or for a gas, and let $q\in\Sigma$ be a shock point, for a gas with \textup{(W)}. Let $\Uc$ be a neighbourhood of $q$ and $\eta>0$. For radiation let $y$ be any constant in $(y_{\min},1)$, with $y_{\min}$ from \eqref{eq:ymin} for $\Lambda=\Lambda(q)$. There are non-empty open sets $O_1,O_2,\dots\subset\Uc$ behind $\Sigma$ whose closures are compact, disjoint, and converge to $q$, and for every $A\subset\NN$ there is a solution $(M,g_A,\dots)$ for the same law with the following properties.
\begin{enumerate}
\item \emph{Locality.} Each $O_j$ is bounded by a piece of $\Sigma$, by streamlines that start at the boundary of this piece, and by a later surface $E_j$, the \emph{end} of $O_j$. Metric and fluid are equal to the given ones outside $\bigcup_{j\in A}O_j$, and in a fixed chart $|g_A-g|+|\partial g_A-\partial g|\le\eta$ everywhere.
\item \emph{In the bursts.} Let $j\in A$. In $O_j$ the metric $g_A$ is $C^2$ and solves Einstein's equations at every point, the velocity is continuous, and density and pressure are smooth. They are lower than before by an amount that does not depend on $\eta$: for radiation they are $y^4\eps$ and $y^4p$, for a gas they and $n$ are the solutions $\eps',p',n'$ of
\begin{equation}\label{eq:gasstate}
s(\eps',n')=\sst,\qquad\eps'-3p'=\eps-3p,\qquad p'=p(\eps',n')
\end{equation}
near the state in \textup{(W)}.
\item \emph{Entropy.} The entropy produced by $g_A$ is that of the given solution, except for $j\in A$ on $\overline{O_j}$. No entropy is produced in $O_j$ and on the boundary formed by streamlines. Entropy is produced strictly at the shock and at the end. Per unit area of $\Sigma$, with $E_j$ parametrised by the streamlines through $\Sigma$, the amounts are
\begin{center}
\begin{tabular}{lll}
& at $\Sigma\cap\partial O_j$ & at $E_j$\\[2pt]
radiation: & $(1-\theta)\,j_b-j_a>0$ & $\theta\,j_b>0$\\
gas: & $j\,(\sst-s_a)>0$ & $j\,(s-\sst)>0$
\end{tabular}
\end{center}
Here $\theta\in(0,1)$ is a constant with \eqref{eq:window}, and $s$ is the entropy per particle of the given solution. The sum of the two is what the given solution produces at $\Sigma$. For a gas particles are conserved on all of $M$.
\item \emph{The solutions are different.} If $A\ne A'$, there is no $C^2$ diffeomorphism $\psi$ of $M$ with $\psi^*g_{A'}=g_A$ that is the identity on some non-empty open subset of $M\setminus\overline{\bigcup_jO_j}$.
\item \emph{Global hyperbolicity.} If $M$ has a smooth spacelike Cauchy surface $S_0$, $\overline\Uc$ is compact and lies in the future of $S_0$, and $\eta$ is small enough, then $S_0$ is a Cauchy surface for all $g_A$.
\end{enumerate}
\end{theorem}

So behind any shock of a radiation fluid, and behind any shock of a gas with (W), at any moment of its life and at any place, a finite part of the pressure can turn into irregular motion and later back into heat, and nothing in the past announces it. We call this a \emph{burst}. The proof occupies the next three subsections.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1.15,>={Stealth[length=2mm]}]
\fill[blue!6] (-3.9,-0.2) rectangle (0,4.7);
\begin{scope}
\clip (0,-0.2) rectangle (3.4,4.7);
\foreach \y in {0.1,0.8,...,9.2} \draw[gray!80,thin] (3.4,\y-4.25) -- (0,\y);
\end{scope}
\begin{scope}
\clip (-3.9,-0.2) rectangle (0,4.7);
\foreach \y in {-9.0,-8.3,...,4.5} \draw[gray!80,thin] (0,\y) -- (-6,\y+14.4);
\end{scope}
\filldraw[fill=orange!45,draw=black] (0,0.450) -- (0,1.500) -- (-0.875,3.600) -- (-0.875,2.550) -- cycle;
\filldraw[fill=orange!45,draw=black] (0,2.150) -- (0,2.600) -- (-0.458,3.700) -- (-0.458,3.250) -- cycle;
\filldraw[fill=orange!45,draw=black] (0,3.000) -- (0,3.200) -- (-0.208,3.700) -- (-0.208,3.500) -- cycle;
\filldraw[fill=orange!45,draw=black] (0,3.450) -- (0,3.550) -- (-0.100,3.790) -- (-0.100,3.690) -- cycle;
\draw[very thick] (0,-0.2) -- (0,4.7) node[above] {$\Sigma$};
\fill (0,3.85) circle (1.5pt);
\node[fill=white,inner sep=1.5pt] at (0.28,3.85) {$q$};
\node at (-0.42,1.95) {$O_1$};
\node[fill=white,inner sep=1.5pt] (O2) at (0.45,2.75) {$O_2$};
\draw[thin] (O2.west) -- (-0.2,2.85);
\node[fill=blue!6,inner sep=1.5pt] (E1) at (-1.75,2.75) {$E_1$};
\draw[thin,->] (E1.east) -- (-0.90,3.0);
\node[fill=blue!6,inner sep=1.5pt] at (-2.7,0.9) {behind};
\node[fill=white,inner sep=1.5pt] at (2.5,1.6) {ahead};
\draw[->] (-4.3,1.7) -- (-4.3,3.0) node[above] {time};
\end{tikzpicture}
\caption{Bursts behind a shock, in the rest frame of the shock. The fluid comes from the right, and its speed falls from $\frac45$ to $\frac5{12}$. Thin lines are streamlines. In the cells $O_j$ the pressure is lower and the velocity is only continuous. Outside the cells nothing is changed. For each cell one is free to have the burst or not.}
\label{fig:bursts}
\end{figure}

\subsection{Proof: the cells and the subsolution}\label{sec:cells}
We work in a chart around $q$, contained in $\Uc$, in which $g$ is $C^{1,1}$, $\Sigma$ is smooth, and metric and fluid are smooth on both sides up to $\Sigma$. All points of $\Sigma$ in this chart may be assumed to be shock points.

\step{Coordinates along the streamlines.} The velocity $u_b$ behind $\Sigma$ is smooth up to $\Sigma$ and transversal to it. Extend it smoothly across $\Sigma$, and let $(\zeta,\sv)$, $\zeta\in\RR^3$, be the coordinates given by its flow, starting at the point $\zeta$ of $\Sigma$ at the parameter $\sv=0$. They are smooth coordinates near $q$; the side behind is $\sv>0$, and there $\sv$ is the proper time along the streamlines after the shock. Let $q$ be the origin. For a closed ball $\overline B\subset\RR^3$ around $0$ and $\sv_0>0$, both small, let $Q=\{(\zeta,\sv):\zeta\in B,\ 0<\sv<\sv_0\}$. On $Q$ we have $u=\partial_\sv$ and $\nabla_a(nu^a)=0$ by Lemma~\ref{lem:conservation}. So in these coordinates
\begin{equation}\label{eq:flux}
\sg\,nu=j_b(\zeta)\,\partial_\sv\qquad\text{on }Q,
\end{equation}
where $j_b(\zeta)\,d\zeta$ is the flux of $nu$ through $\Sigma$ on the side behind. Let $j_a(\zeta)$ be the corresponding function for the side ahead. In this normalisation, too, $j_b/j_a=\Lambda$ for radiation and $j_a=j_b=:j$ for a gas.

\step{The new state for radiation.} Let $y\in(y_{\min},1)$. By \eqref{eq:ymin} and since $y^3<\Phi(y)$ we can choose $\theta\in(0,1)$ with \eqref{eq:window} and $(1-\theta)\Lambda(q)>1$. For small $B$
\begin{equation}\label{eq:pay}
(1-\theta)\,\Lambda>1\qquad\text{on }\overline B .
\end{equation}
Let $p'=y^4p$, $\eps'=3p'$, $n'=y^3n$, $J_0=(1-\theta)\,nu$ on $\overline Q$. By \eqref{eq:A0rad} and \eqref{eq:window} $A_0>0$ and $|J_0|=(1-\theta)n>n'$ on $\overline Q$. We have $\tr T[g]=0=3p'-\eps'$, and $J_0$ is conserved. So $(g,J_0,p')$ is a strict subsolution on $Q$ for the law of radiation, whose parameter is the pressure.

\step{The new state for a gas.} Let $\sst$ and the state $(\eps',p',n')$ be those of (W). On $\{s=\sst\}$, near this state, $\eps$ is a smooth function of $n$ by \eqref{eq:gibbs}, so $\{s=\sst\}$ is there a law in the sense of Definition~\ref{def:sub}, with the parameter $n$. By \eqref{eq:jacobian} and $c_s'^2\ne\frac13$ the first two equations of \eqref{eq:gasstate} can be solved for $(\eps',n')$ if $(\eps,n)$ is near $(\eps_b,n_b)(q)$, and the solution is smooth. If $B$ and $\sv_0$ are small, this defines smooth functions $\eps',p',n'$ on $\overline Q$, the inequalities \eqref{eq:W} hold on $\overline Q$ with $(\eps,p,n)$ in place of $(\eps_b,p_b,n_b)$, and
\begin{equation}\label{eq:sstar}
s_a<\sst\ \text{ on }\overline B,\qquad\sst<s\ \text{ on }\overline Q .
\end{equation}
Let $J_0=nu$. By \eqref{eq:A0} with $\mu=1$ and \eqref{eq:algebra} $A_0>0$, and $|J_0|=n>n'$. The trace condition holds by \eqref{eq:gasstate}. So $(g,J_0,n')$ is a strict subsolution on $Q$ for the law $\{s=\sst\}$.

\step{Uniform bounds.} In both cases $A_0$, $J_0$, $w'=\eps'+p'$ and $n'$ are continuous on the compact set $\overline Q$, $\tr A_0>0$ (by \eqref{eq:sub1}, \eqref{eq:sub2} $\tr A_0=\frac{w'}{n'^2}(|J_0|^2-n'^2)$), and $w',n'>0$. So \eqref{eq:bdcond} holds on $Q$ with one constant $K_0$, and on $Q$ the norms $|\cdot|_{J_0}$ and $|\cdot|$ are equivalent.

\step{The cells.} Choose closed balls $\overline{B_j}\subset B\setminus\{0\}$, $j=1,2,\dots$, that are disjoint and converge to $0$, and numbers $\sv_j\in(0,\sv_0)$ with $\sv_j\to0$. Let
\[
O_j=\{(\zeta,\sv):\zeta\in B_j,\ 0<\sv<\sv_j\},\qquad\Omega=\bigcup_jO_j\subset Q .
\]
Then the closures $\overline{O_j}$ are disjoint and converge to $q$, and $q$ lies in none of them. The end of $O_j$ is $E_j=\{\zeta\in\overline{B_j},\ \sv=\sv_j\}$. The boundary of $\Omega$ is $\{q\}\cup\bigcup_j\partial O_j$; it is compact and has measure $0$.

\subsection{Proof: the solutions}\label{sec:solutions}
Let $\mathsf d(x)=\dist(x,\RR^4\setminus\Omega)$ in the chart. We may assume $\eta<1$. Apply Theorem~\ref{thm:P1} on $\Omega$ to the strict subsolution of Section~\ref{sec:cells} with
\[
\eta_0=\tfrac12\eta\,\min(1,\mathsf d^2),
\]
and choose the metric such that the bounds of Lemma~\ref{lem:P1boundary} hold on all of $\Omega$. This gives $g'\in C^2(\Omega)$ and a continuous $u'$ with
\begin{equation}\label{eq:gprime}
\begin{gathered}
T[g']=w'u'u'+p'g'^{-1},\qquad\sqrt{|g'|}\,n'u'^a=\sg\,J_0^a+\partial_b\beta^{ab},\\
|g'-g|+|\partial g'-\partial g|\le\eta_0,\qquad|\beta|\le\eta_0 .
\end{gathered}
\end{equation}
The norm $|\cdot|_{J_0}$ in this lemma belongs to the given metric $g$, and by Section~\ref{sec:cells} it is equivalent to $|\cdot|$ on $Q$. As $w'$ is bounded there, the first two bounds of the lemma give $|\partial^2(g'-g)|\le K$ and $|u'|\le K$ on $\Omega$ with a constant $K$. By Theorem~\ref{thm:P1}(iii) $J_0$ is timelike for $g'$ and $g'(u',J_0)<0$, so $u'$ is future directed.

For $A\subset\NN$ let $\Omega_A=\bigcup_{j\in A}O_j$. On $\Omega_A$ let the metric $g_A$ be $g'$, the velocity $u'$, and the other fluid variables $\eps',p',n'$, with the entropy $\sst$ per particle for a gas. On $M\setminus\Omega_A$ let all be as given. If $x\in O_j$, then a shortest segment from $x$ to $\RR^4\setminus\Omega$ ends at $\partial O_j$. Hence for $j\in A$ and $x\in O_j$ we have $\dist(x,\RR^4\setminus\Omega_A)=\mathsf d(x)$.

\step{Regularity.} Let $k=1_{\Omega_A}(g'-g)$. We have $|k|+|1_{\Omega_A}\partial(g'-g)|\le\eta\min(1,\mathsf d^2)$. So $k$ is differentiable at the points of $\partial\Omega_A$ with derivative $0$, and $k$ is $C^1$ with $\partial k=1_{\Omega_A}\partial(g'-g)$. The derivative $\partial k$ is Lipschitz. To see this, let $x,x'$ be two points of a ball in the chart. If the segment between them lies in one $O_j$ with $j\in A$, use the bound for $\partial^2(g'-g)$. Otherwise, if $x\in\Omega_A$, the segment contains a point of $\partial\Omega_A$, so $\mathsf d(x)\le|x-x'|$ and $|\partial k(x)|\le\mathsf d(x)\le|x-x'|$; if $x\notin\Omega_A$, then $\partial k(x)=0$. The same is true for $x'$, and so $|\partial k(x)-\partial k(x')|\le2|x-x'|$. Hence $g_A=g+k$ is of class $C^{1,1}$.

\step{Einstein's equations.} The curvature of $g_A$ is computed almost everywhere by the usual formula. The sets $\partial\Omega_A$ and $\Sigma$ have measure $0$. In the open set $\Omega_A$ equation \eqref{eq:einstein} holds by \eqref{eq:gprime}, and in the open set $M\setminus\overline{\Omega_A}$ it holds because nothing has been changed. So it holds almost everywhere on $M$. The fluid variables are locally bounded, and the states $(\eps',p',n')$ belong to the same law of the fluid.

\step{Entropy.} Let $\beta_A=1_{\Omega_A}\beta$. As $\partial_b\beta^{ab}$ is bounded by \eqref{eq:gprime}, Lemma~\ref{lem:glue} gives $1_{\Omega_A}\partial_b\beta^{ab}=\partial_b\beta_A^{ab}$. This field has divergence $0$ on the whole chart. So
\begin{equation}\label{eq:currentA}
\sqrt{|g_A|}\,n_Au_A^a=\Jc_A^a+\partial_b\beta_A^{ab},\qquad\Jc_A=\begin{cases}(1-\theta1_{\Omega_A})\,\sg\,nu&\text{(radiation)}\\\sg\,nu&\text{(gas)}\end{cases}
\end{equation}
and $\partial_a(\sqrt{|g_A|}\,n_Au_A^a)=\partial_a\Jc_A^a$.

\emph{Radiation.} $\Jc_A$ is piecewise smooth, so its divergence is the sum of the divergences in the smooth pieces, which are $0$, and of the jumps of its flux through $\Sigma$ and through $\partial\Omega_A$. In the coordinates $(\zeta,\sv)$ it is by \eqref{eq:flux}, for $\zeta\in B$ and $\sv<\sv_0$,
\[
\partial_a\Jc_A^a=\big(j_b(\zeta)-j_a(\zeta)\big)\delta(\sv)-\theta\,j_b(\zeta)\sum_{j\in A}1_{B_j}(\zeta)\big[\delta(\sv)-\delta(\sv-\sv_j)\big].
\]
There is no contribution of the sides of the cells, since they consist of streamlines. Over $B_j$, $j\in A$, the coefficient of $\delta(\sv)$ is $(1-\theta)j_b-j_a$. It is positive by \eqref{eq:pay}. So \eqref{eq:entB} holds, and we have proved the statement on entropy for radiation.

\emph{Gas.} $\Jc_A=\sg\,nu$ has divergence $0$, so particles are conserved. The entropy per particle $s_A$ is $\sst$ on $\Omega_A$, and $\beta_A$ vanishes outside $\Omega_A$. Hence
\[
s_A\sqrt{|g_A|}\,n_Au_A^a=s_A\,\sg\,nu^a+\sst\,\partial_b\beta_A^{ab},
\]
and the last term has divergence $0$. The first term is piecewise smooth. In every smooth piece its divergence is $0$, at $\Sigma$ over $B_j$, $j\in A$, its flux jumps by $j(\sst-s_a)$, at $E_j$ by $j(s-\sst)$, and on the sides of the cells there is no jump. The signs follow from \eqref{eq:sstar}. So \eqref{eq:entG} holds.

This proves (i), (ii) and (iii). For (v) note that $g_A=g$ outside the compact set $\overline\Uc$, and that $|g_A-g|\le\eta$ in the chart. By Lemma~\ref{lem:stable} with $\mathcal K=\overline\Omega$, $S_0$ is a Cauchy surface for all $g_A$ if $\eta$ is small.

\subsection{Proof: the solutions are different}\label{sec:different}
Let $M_0:=M\setminus\overline\Omega$.

\step{$M_0$ is connected.} Two points of $M_0$ are joined by a curve in $M$ that avoids the point $q$, because $\dim M>1$. It meets only finitely many of the $\overline{O_j}$, as these converge to $q$. Each $\overline{O_j}$ is a closed cylinder in the coordinates $(\zeta,\sv)$, and a slightly larger open cylinder $N_j$ meets no other $\overline{O_i}$ and does not contain $q$ or the two given points. The set $N_j\setminus\overline{O_j}$ is connected. So we can replace the part of the curve between a point shortly before it first meets $\overline{O_j}$ and a point shortly after it last meets $\overline{O_j}$ by a curve in $N_j\setminus\overline{O_j}$. After finitely many such steps the curve lies in $M_0$.

\step{$\psi$ is the identity on $M\setminus\Omega$.} Let $A\ne A'$ and let $\psi$ be as in (iv). On $M_0$ both metrics are equal to $g$, and $\psi$ is the identity on a non-empty open subset of $M_0$. By Lemma~\ref{lem:rigid}, with $N=M_0$, $\psi=\id$ on $M_0$, and by continuity on $\overline{M_0}$. This is $M\setminus\Omega$, because the interior of $\overline\Omega$ is $\Omega$: the point $q$ and the points of $\partial O_j$ are limits of points outside $\overline\Omega$.

\step{Contradiction.} So $\psi$ maps $\Omega$ onto itself, and it maps each component $O_j$ onto a component with the same boundary, that is, onto itself. Exchanging $A$ and $A'$ if necessary, we may assume that there is a $j\in A\setminus A'$. In $O_j$ the metric $g_A=g'$ is $C^2$ and $g_{A'}=g$ is smooth. By \eqref{eq:isom} the second derivatives of $\psi$ are $C^1$ in $O_j$, so $\psi$ is $C^3$ there and maps the curvature of $g_A$ to that of $g_{A'}$. Therefore $\psi$ maps $T[g_A]$ to $T[g_{A'}]$. The tensor $T^a{}_b$ of a perfect fluid with $w>0$ has the threefold eigenvalue $p$ and the simple eigenvalue $-\eps\ne p$. We conclude $p(\psi(x))=p'(x)$ for all $x\in O_j$, and so $\sup_{O_j}p=\sup_{O_j}p'$. But $p-p'$ is bounded below by a positive constant on $O_j\subset Q$. This is a contradiction, and Theorem~\ref{thm:bursts} is proved. \qed

\subsection{Consequences}\label{sec:consequences}

\begin{corollary}[one shock is enough]\label{cor:oneshock}
Let $M$ be a development of data on $S_0$, for radiation or for a gas, that has in the future of $S_0$ a shock point, for a gas with \textup{(W)}. Then the data have a continuum of developments for the same law, pairwise not isometric relative to $S_0$. Given a neighbourhood $\Uc$ of the shock point, they can be chosen on the same manifold $M$, equal to $M$ outside $\Uc$, metric included, and arbitrarily close to $M$ in $C^1$.
\end{corollary}

\begin{proof}
Shrink $\Uc$ so that $\overline\Uc$ is compact and lies in the future of $S_0$, and take the solutions $g_A$, $A\subset\NN$, of Theorem~\ref{thm:bursts} with a small $\eta$. By (v) $S_0$ is a Cauchy surface for each of them, and near $S_0$ nothing has been changed. So they are developments of the same data. Let $\psi$ be an isometry relative to $S_0$ of $g_A$ and $g_{A'}$, that is, $\psi^*g_{A'}=g_A$. By the remark after Lemma~\ref{lem:rigid} $d\psi=1$ at the points of $S_0$. As $S_0\subset M\setminus\overline\Omega$, the lemma gives $\psi=\id$ on the connected open set $M\setminus\overline\Omega$. By Theorem~\ref{thm:bursts}(iv) $A=A'$.
\end{proof}

Corollary~\ref{cor:oneshock} does not ask how the shock came into being, and the data need not be smooth. It needs a solution that contains, near one point, an ordinary shock. For smooth data such solutions are the subject of Sections~\ref{sec:cusp} and~\ref{sec:open}.

The new solutions also break symmetries of the data.

\begin{proposition}[the symmetry is lost]\label{prop:symmetry}
In the situation of Theorem~\textup{\ref{thm:bursts}} let $R:M\to M$ be a smooth isometry of the given solution that preserves the fluid, with $R(\overline\Uc)\cap\overline\Uc=\emptyset$, and let $A\ne\emptyset$. There is no $C^2$ diffeomorphism $\phi$ of $M$ with $\phi^*g_A=g_A$ that is equal to $R$ on some non-empty open subset of $M\setminus\big(\overline\Uc\cup R^{-1}(\overline\Uc)\big)$.
\end{proposition}

\begin{proof}
Let $\phi$ be such a map and $W=M\setminus\big(\overline{\Omega_A}\cup R^{-1}(\overline{\Omega_A})\big)$. The two sets that are removed are disjoint, and as in Section~\ref{sec:different} one sees that $W$ is connected. For $x\in W$ neither $x$ nor $R(x)$ lies in $\overline{\Omega_A}$, so $R^*g_A=g_A$ on $W$. By Lemma~\ref{lem:rigid} $\phi=R$ on $W$, and by continuity on $\overline W$.

Let $z$ be a point on the side of a cell $O_j$, $j\in A$, that lies neither on $\Sigma$ nor on $E_j$, and $x=R^{-1}(z)$. Then $x\in\partial R^{-1}(O_j)\subset\overline W$, so $\phi(x)=z$. The map $\phi$ satisfies \eqref{eq:isom} with $g=g'=g_A$, so its second derivatives are Lipschitz, and it maps $T[g_A]$ to itself almost everywhere. Hence the pressure $p_A$ of $g_A$ satisfies $p_A(\phi(x'))=p_A(x')$ for almost all $x'$. Near $x\notin\overline{\Omega_A}$ we have $p_A=p=p\circ R$, and this is continuous near $x$, since $p$ is smooth near $z$. So $p_A$ agrees almost everywhere near $z$ with a continuous function. But at $z$ it jumps from $p$ to $p'<p$.
\end{proof}

If the data are spherically symmetric and $M$ is their spherically symmetric solution with a shock, every rotation $R$ acts on $M$. Take $\Uc$ so small that $R(\overline\Uc)\cap\overline\Uc=\emptyset$ for one rotation $R$. Then the isometry $R$ of the data does not extend to an isometry of $g_A$, for any $A\ne\emptyset$. In this sense the spherical symmetry of the data is lost. The following proposition excludes every other spherical symmetry, too, if the given solution has no further symmetries. Nothing is said here about non-uniqueness within spherical symmetry.

\begin{proposition}[no other spherical symmetry]\label{prop:nosphere}
Let the given solution $M$ in Theorem~\textup{\ref{thm:bursts}} be spherically symmetric, $R$ a rotation with $R(\overline\Uc)\cap\overline\Uc=\emptyset$, and $A\ne\emptyset$. Suppose that there is a non-empty connected open set $N\subset M\setminus\big(\overline\Uc\cup R^{-1}(\overline\Uc)\big)$, invariant under all rotations, on which every $C^1$ Killing field of $g$ is the field of a one-parameter group of rotations. Then every action of $SO(3)$ on $M$ by isometries of $g_A$ of class $C^2$ whose Killing fields are $C^1$ is trivial.
\end{proposition}

\begin{proof}
On $N$ the metric $g_A$ is $g$. So the Killing fields of the action, restricted to $N$, define a homomorphism of the Lie algebra $so(3)$ into the Lie algebra of the rotations, which is $so(3)$. As $so(3)$ is simple, this homomorphism is $0$ or an isomorphism. If it is $0$, every element of the action is the identity on $N$, and by Lemma~\ref{lem:rigid}, applied to $g_A$ on all of $M$, it is the identity on $M$. If it is an isomorphism, one of the Killing fields of the action is equal on $N$ to a field whose flow at the parameter $1$ is $R$. As $N$ is invariant under rotations, an element of the action is equal to $R$ on $N$. This contradicts Proposition~\ref{prop:symmetry}.
\end{proof}

\begin{remark}[how much freedom there is]\label{rem:freedom}
(1) \emph{Large and lasting cells.} The proof needs small balls $B$ only to have \eqref{eq:pay} or \eqref{eq:W} and good coordinates. For radiation the same constants $y,\theta$ serve wherever $\Lambda\ge\Lambda_0>1$. So a single cell $O$ may be based on any closed ball in $\Sigma$ on which this holds, and it may follow the fluid as long as $(\zeta,\sv)$ are coordinates on $\overline O$ and the solution is smooth there.

(2) \emph{A free function.} For radiation $y$ may be any smooth function on $\overline Q$ that satisfies \eqref{eq:window} with a fixed $\theta$ for which \eqref{eq:pay} holds, since the trace condition does not restrict it. The pressure in a burst is then a freely prescribed function between two bounds.

(3) \emph{Size of the effect.} For a strong shock in radiation, $v_a=0.999$ in \eqref{eq:radshock}, we have $\Lambda=3.49$ and $y_{\min}^4=0.012$. Behind such a shock the pressure can fall to $1.2$ percent of its value. For weak shocks $\Phi(y)=1-\frac32(1-y)+O((1-y)^2)$ gives
\begin{equation}\label{eq:weak}
1-y_{\min}^4=\tfrac83\ln\Lambda\,(1+o(1)),\qquad\ln\Lambda=3\sqrt3\,\big(v_a-\tfrac1{\sqrt3}\big)^3(1+o(1)),
\end{equation}
so the possible drop of the pressure is of third order in the strength of the shock.

(4) \emph{Entropy.} A burst does not produce more entropy than the ordinary shock but the same amount, later. By \eqref{eq:currentA} the entropy current of $g_A$ differs from that of the given solution by $-\theta1_{\Omega_A}\sg\,nu+\partial_b\beta_A^{ab}$, and for a gas by $(\sst-s)1_{\Omega_A}\sg\,nu+\sst\partial_b\beta_A^{ab}$. If $t$ is a time function of class $C^2$, the term with $\beta_A$ does not contribute to the flux through almost every level of $t$, because $\int\partial_b\beta_A^{ab}\,\partial_at\,\varphi(t)\,dx=-\int\beta_A^{ab}\,\partial_b\big(\varphi(t)\,\partial_at\big)\,dx=0$ for all $\varphi$ by antisymmetry. So at almost every time the total entropy of $g_A$ is at most that of the given solution, and during a burst it is less. A rule that asks for the largest total entropy at every time would therefore exclude these solutions. The equations and the entropy inequality do not.

(5) \emph{The entropy rate.} The criterion of Dafermos \cite{Dafermos1973} is a different rule. It compares solutions that agree up to a time $\tau$ by the right derivatives of the total entropy at $\tau$. Let $A=\{j\}$, let $\tau$ be the minimum of $t$ on $\overline{O_j}$, and let $h>0$ be small. As $t$ increases along the streamlines, the minimum is taken on the base of the cell, and the end $E_j$ is not reached before $\tau+h$. By (4) the total entropy of $g_A$ at the time $\tau+h$ is, for almost every $h$, less than that of the given solution by
\[
F(h)=\theta\int_{B_j\cap\{t<\tau+h\}}j_b\,d\zeta,\qquad\text{for a gas}\quad F(h)=\int_{B_j\cap\{t<\tau+h\}}j\,(s-\sst)\,d\zeta .
\]
\emph{For a given $t$, if $B_j$ is a sufficiently small ball, $F(h)\le Ch^2$.} Since $\Sigma$ is timelike, the gradient of $t|_\Sigma$ has at least a length $\lambda>0$ near the cell. Let $K$ be a bound for half of the second derivatives of $t|_\Sigma$, and $r$ the radius of the ball. The minimum $\tau$ is taken at a boundary point $z_0$, and the gradient there is a multiple $\ge\lambda$ of the inner unit normal $\mathbf n$. In the ball $(z-z_0)\cdot\mathbf n\ge|z-z_0|^2/2r$. If $r\le\lambda/4K$, then
\[
t(z)-\tau\ \ge\ \lambda\,(z-z_0)\cdot\mathbf n-K|z-z_0|^2\ \ge\ \tfrac12\lambda\,(z-z_0)\cdot\mathbf n .
\]
So $B_j\cap\{t<\tau+h\}$ lies in a cap of height $2h/\lambda$, whose volume is at most $4\pi rh^2/\lambda^2$. Hence the entropies of the two solutions have the same right derivative at $\tau$, if one of them exists, and by this criterion the given solution does not exclude $g_A$. If the base begins on a level of $t$, that is, $B_j=\{\tau<t<\tau'\}\times B'$ in suitable coordinates of $\Sigma$, the proof of Theorem~\ref{thm:bursts} is the same. Then $F(h)=ch+o(h)$ with $c>0$, and the given solution does exclude $g_A$. How small the ball has to be depends on $t$: for a given burst there may be other time functions by which the given solution excludes it. Whether other solutions exclude the bursts on small balls, or the given solution, is not discussed here.
\end{remark}

\section{Formation and development of a shock}\label{sec:cusp}

This section is the analytic part of Theorem~\ref{thm:C}. We follow a smooth spherically symmetric solution up to its first singularity and beyond it. Section~\ref{sec:open} turns the result into statements on open sets of data. The two sections do not use Section~\ref{sec:bursts}, except at the very end, and some letters, such as $\alpha,\beta,\theta,\psi,y$, have a new meaning in them. The fluid is barotropic, and $0<p'<1$ at the densities that occur.

\subsection{The idea}\label{sec:cuspidea}
Consider first the equation $\partial_tR+R\,\partial_xR=0$. Its solutions are constant along the characteristics. Give every characteristic a label $\alpha$ and let $R=\alpha$ on it. Up to a choice of origin and scales, and up to terms of higher order, a generic solution is near its first singularity
\begin{equation}\label{eq:model}
x=\alpha t-\alpha^3,\qquad R=\alpha,\qquad A:=-\frac{\partial x}{\partial\alpha}=3\alpha^2-t .
\end{equation}
As functions of $(\alpha,t)$ both $x$ and $R$ are smooth at all times. What fails is the change of variables. The distance $A$ between neighbouring characteristics is positive for $t<0$ and vanishes for the first time at $\alpha=t=0$, and there $A=A_\alpha=0$, $A_{\alpha\alpha}>0$, $A_t<0$. We call this a \emph{generic cusp}. For $t>0$ the entropy solution has a shock at $x=0$. It joins the label $-\sqrt t$ ahead to the label $\sqrt t$ behind, its strength is $2\sqrt t$, and the labels between, among them all points with $A\le0$, are cut out. See Figure~\ref{fig:cusp}.

For the Einstein--Euler equations the part of $R$ is played by the Riemann invariant $R_+$, which is carried by the outgoing sound rays, and these get the label $\alpha$. The ingoing sound rays carry a second invariant $R_-$ and get a label $\beta$, which replaces the time. Three facts make the problem tractable.

(1) \emph{In the labels the equations are regular.} They form a semilinear system with smooth coefficients, in which nothing is divided by $A$. So the solution ahead of the shock is a known smooth function of the labels, through the cusp and beyond. Gravity enters only through $r$ and $m$, and no derivative of the metric appears.

(2) \emph{The metric matches by itself.} At a shock $r$ and $m$ have to be continuous. This is not a further condition: it follows from the conditions on the fluid (Lemma~\ref{lem:match}).

(3) \emph{The free boundary can be fixed.} Behind the shock we choose the label $\beta$ such that the shock is the curve $\alpha=\sqrt\beta$. In the variables $(\alpha,y)$, $y=\sqrt\beta$, the region behind the shock is then a triangle. The unknown quantities are the state behind the shock and its path, five functions of the one variable $y$. The jump conditions are a fixed point equation for them. Its linear part at the cusp is explicit, and in a suitable sup norm its norm is at most $\frac56$ plus an arbitrarily small number. The same bound holds for the derivatives of all orders.

This gauge was used by Christodoulou and Lisibach in Minkowski space \cite{ChristodoulouLisibach2016}. For earlier work on the formation and development of a shock in one space dimension and in spherical symmetry see \cite{ChenDong2001,Kong2002,Yin2004}.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[>={Stealth[length=2mm]}]
\begin{scope}[xscale=1.75,yscale=1.75]
\begin{scope}
\clip (-2.0,-1.1) rectangle (1.25,1.1);
\foreach \a in {-1.68,-1.54,-1.40,-1.26,-1.12,-0.98,-0.84,-0.70,-0.56,-0.42,-0.28,-0.14,0,0.14,0.28,0.42,0.56,0.70,0.84,0.98,1.12,1.26,1.40,1.54,1.68}
 {\pgfmathsetmacro\T{min(1.1,\a*\a)}
  \draw[gray!75,thin] ({-0.55+0.35*(-1.1*\a-\a*\a*\a)},-1.1) -- ({0.5*\T+0.35*(\a*\T-\a*\a*\a)},\T);}
\draw[densely dashed] (-1.1,1.1) -- (0,0) -- (1.1,1.1);
\end{scope}
\draw[very thick] (0,0) -- (0.55,1.1) node[above] {$\Sigma$};
\draw[thick,blue!60!black] (0,0) -- (-0.55,1.1) node[above] {$\Cc$};
\draw[thick] (-2.0,-1.1) -- (1.25,-1.1) node[below left] {$S_0$};
\fill (0,0) circle (1.3pt);
\node[fill=white,inner sep=1.2pt] at (0.2,-0.06) {$X$};
\node[fill=white,inner sep=1.2pt] at (-1.35,0.72) {behind};
\node[fill=white,inner sep=1.2pt] at (0.98,0.42) {ahead};
\draw[->] (-1.9,-1.35) -- (-1.2,-1.35) node[right] {$r$};
\draw[->] (-2.2,-0.4) -- (-2.2,0.3) node[above] {$t$};
\end{scope}
\begin{scope}[shift={(6.7,-0.45)},xscale=2.0,yscale=2.0]
\fill[orange!30] plot[domain=0:1.05,samples=30] ({-\x},{\x*\x}) -- (-1.05,0) -- cycle;
\fill[blue!7] plot[domain=0:1.05,samples=30] ({\x},{\x*\x}) -- (1.3,1.1025) -- (1.3,-0.6) -- (-1.35,-0.6) -- (-1.35,0) -- (0,0) -- cycle;
\draw[very thick] plot[domain=0:1.05,samples=30] ({-\x},{\x*\x});
\draw[very thick] plot[domain=0:1.05,samples=30] ({\x},{\x*\x});
\draw[densely dotted,thick] plot[domain=-0.6:0.6,samples=30] ({\x},{3*\x*\x});
\draw[thick,blue!60!black] (0,0) -- (-1.35,0);
\draw[gray!90!black] plot[domain=-1.3:1.2,samples=40] ({-\x},{-0.3*\x*\x*\x});
\draw[gray!90!black] plot[domain=-1.2:-0.5,samples=20] ({-\x},{0.25-0.3*(\x*\x*\x+0.125)});
\draw[gray!90!black] plot[domain=0.5:1.25,samples=20] ({-\x},{0.25-0.3*(\x*\x*\x-0.125)});
\draw[<->,densely dashed,thin] (-0.47,0.25) -- (0.47,0.25);
\fill (0,0) circle (1.2pt) node[below=2pt] {$p_*$};
\node at (-0.86,0.27) {$\mathcal T$};
\node at (0.85,-0.33) {ahead};
\node at (-1.17,1.12) {$\Sigma$};
\node at (1.12,1.16) {$\Sigma$};
\node at (0,1.2) {\small $A=0$};
\node[left] at (-1.35,0) {$\Cc$};
\draw[->] (2.0,-0.4) -- (2.0,0.2) node[above] {$\beta$};
\draw[->] (2.0,-0.4) -- (1.65,-0.4) node[left] {$\alpha$};
\end{scope}
\end{tikzpicture}
\caption{Left: outgoing sound rays (thin) run into each other at the sphere $X$. The shock $\Sigma$ starts there with strength $0$. The solution is $C^\infty$ up to $\Sigma$ from both sides, except on the ingoing sound ray $\Cc$ that leaves $X$. Dashed: the future light cone of $X$. Right: the same in the label plane; $\alpha$ increases to the left. The shock is seen twice, from behind (left branch) and from ahead (right branch), and corresponding points (double arrow) are identified. The points in between are cut out. $\mathcal T$ is a triangle in the variables $(\alpha,\sqrt\beta)$. Grey: two slices $t=\mathrm{const}$, one through the cusp $p_*$ and a later one.}
\label{fig:cusp}
\end{figure}

\subsection{The equations along the sound rays}\label{sec:labels}
\emph{The static frame.} A spherically symmetric metric is $g=h+r^2d\Omega^2$ with a Lorentzian metric $h$ on a surface. All functions below live on this surface. The mass is $m=\frac r2(1-|\nabla r|^2)$, and we put $f=1-2m/r$. We assume $f>0$ and that $r$ increases outwards, that is, to the right. The static frame is the orthonormal frame $e_0$ (to the future), $e_1$ (outwards) of $h$ with $e_0r=0$ and $e_1r=\sqrt f$; the dual frame is $e^0,e^1$. We write
\[
\mathbf t(z)=\cosh z\,e_0+\sinh z\,e_1,\qquad u=\mathbf t(\psi),
\]
and $\mathsf e=w\cosh^2\psi-p$, $\mathsf j=w\sinh\psi\cosh\psi$, $\mathsf s=w\sinh^2\psi+p$ for the components $T^{00},T^{01},T^{11}$. For such metrics $G_{ab}=-\frac2r(\nabla_a\nabla_br-h_{ab}\Box r)-\frac{2m}{r^3}h_{ab}$ on the surface, and on the spheres $G=(\frac1r\Box r-\mathsf K)\,r^2d\Omega^2$, where $\mathsf K$ is the Gauss curvature of $h$. So Einstein's equations on the surface are
\begin{equation}\label{eq:hess}
\nabla_a\nabla_br=\frac m{r^2}h_{ab}-4\pi r\,(T_{ab}-h_{ab}h^{cd}T_{cd}) .
\end{equation}
If one takes the components of \eqref{eq:hess} in the static frame and differentiates $m$, one finds that \eqref{eq:hess} is equivalent to
\begin{equation}\label{eq:frame}
\begin{gathered}
e_0m=-4\pi r^2\sqrt f\,\mathsf j,\qquad e_1m=4\pi r^2\sqrt f\,\mathsf e,\qquad\nabla_{e_0}e_0=\mathfrak a\,e_1,\qquad\nabla_{e_1}e_0=\mathfrak k\,e_1,\\
\mathfrak a:=\frac1{\sqrt f}\Big(\frac m{r^2}+4\pi r\,\mathsf s\Big),\qquad\mathfrak k:=-\frac{4\pi r\,\mathsf j}{\sqrt f} .
\end{gathered}
\end{equation}
In particular $[e_0,e_1]=\mathfrak a\,e_0-\mathfrak k\,e_1$, $e_0\sqrt f=4\pi r\,\mathsf j$ and $e_1\sqrt f=\frac m{r^2}-4\pi r\,\mathsf e$.

\emph{Riemann invariants.} Let $c=\sqrt{p'}=\tanh\theta$, $\ell=\int c\,d\eps/w$, and $R_\pm=\psi\pm\ell$. We use $\ell$ as the variable for the density. Let $e=\sinh\psi\,e_0+\cosh\psi\,e_1$ and
\begin{equation}\label{eq:Lpm}
L_\pm=u\pm c\,e=\frac{\mathbf t(\psi\pm\theta)}{\cosh\theta},\qquad N:=\frac12\Big(\frac1c-c+\frac{c_\ell}c\Big)=\frac{(\eps+p)\,p''+2p'(1-p')}{4c^3} .
\end{equation}
So genuine nonlinearity \eqref{eq:G} says $N>0$. As $\psi=\frac12(R_++R_-)$ and $\ell=\frac12(R_+-R_-)$, the derivative of $\psi+\theta$ with respect to $R_+$ at fixed $R_-$ is $\frac{Nc}{1-c^2}$. Let $\nabla_uu=\mathsf a\,e$ and $\nabla_eu=\mathsf k\,e$. Then $\nabla_aT^{ab}=0$ is equivalent to
\begin{equation}\label{eq:fluid}
u\ell=-c\Big(\mathsf k+\frac{2\sqrt f}r\sinh\psi\Big),\qquad e\ell=-\frac{\mathsf a}c,\qquad
\begin{aligned}\mathsf a&=u\psi+\mathfrak a\cosh\psi+\mathfrak k\sinh\psi,\\\mathsf k&=e\psi+\mathfrak a\sinh\psi+\mathfrak k\cosh\psi .\end{aligned}
\end{equation}
Combining these equations we get
\begin{equation}\label{eq:riemann}
L_\pm R_\pm=F_\pm:=-\frac{\mathfrak a\cosh(\psi\pm\theta)+\mathfrak k\sinh(\psi\pm\theta)}{\cosh\theta}\mp\frac{2c\sqrt f}r\sinh\psi ,
\end{equation}
and $F_\pm$ is a smooth function of $(R_+,R_-,r,m)$.

\emph{Labels.} Let $\alpha$ be constant on the outgoing sound rays, the integral curves of $L_+$, and increase inwards; let $\beta$ be constant on the ingoing sound rays and increase outwards. Then both increase to the future, and
\[
\partial_\alpha=A\,L_-,\qquad\partial_\beta=B\,L_+,\qquad P:=\partial_\alpha R_+,\qquad Q:=\partial_\beta R_-
\]
with $A,B>0$. Indices $\alpha,\beta$ denote derivatives. By \eqref{eq:riemann} $R_{+\beta}=BF_+$, $R_{-\alpha}=AF_-$, so
\begin{equation}\label{eq:ell}
\ell_\alpha=\tfrac12(P-AF_-),\qquad\ell_\beta=\tfrac12(BF_+-Q).
\end{equation}
The condition $[\partial_\alpha,\partial_\beta]=0$, with $[L_-,L_+]=2c\,\mathsf a\,u+2\big(c_\ell\,u\ell-c\,\mathsf k\big)e$ and \eqref{eq:fluid}, is equivalent to
\begin{equation}\label{eq:AB}
\begin{aligned}
A_\beta&=-(N+c)\,\ell_\beta A-N\ell_\alpha B-\tfrac{2\sqrt f\sinh\psi}r\,AB,\\
B_\alpha&=-N\ell_\beta A-(N+c)\,\ell_\alpha B-\tfrac{2\sqrt f\sinh\psi}r\,AB .
\end{aligned}
\end{equation}
Let $\mathsf h(z)=\sqrt f\,\big(\sinh z,\ 4\pi r^2(\mathsf e\sinh z-\mathsf j\cosh z)\big)$; by \eqref{eq:frame} this is the derivative of $(r,m)$ in the direction $\mathbf t(z)$. So
\begin{equation}\label{eq:constraints}
R_{+\alpha}=P,\qquad R_{-\beta}=Q,\qquad(r,m)_\alpha=\frac A{\cosh\theta}\,\mathsf h(\psi-\theta),
\end{equation}
and $(r,m)_\beta=\frac B{\cosh\theta}\mathsf h(\psi+\theta)$. We differentiate $R_{+\beta}=BF_+$ by $\alpha$ and $R_{-\alpha}=AF_-$ by $\beta$ and insert all these formulas on the right. In this way $V=(A,R_+,P,r,m)$ and $W=(B,R_-,Q)$ satisfy a system
\begin{equation}\label{eq:label}
V_\beta=\Phi(V,W),\qquad W_\alpha=\Psi(V,W)
\end{equation}
with functions $\Phi,\Psi$ that are $C^\infty$ for $r>0$, $2m<r$, $\eps>0$ and polynomial in $A,B,P,Q$. \emph{Nothing is divided by $A$ or $B$}, so \eqref{eq:label} makes sense also where $A\le0$. By \eqref{eq:ell} and \eqref{eq:AB}
\begin{equation}\label{eq:Abeta}
A_\beta=-\tfrac12NPB+A\cdot(\text{a smooth function of }V,W).
\end{equation}

\begin{lemma}\label{lem:labels}
\textup{(a)} A smooth solution of the Einstein--Euler equations with labels satisfies \eqref{eq:label} and \eqref{eq:constraints}. \textup{(b)} Conversely, a smooth solution of \eqref{eq:label}, \eqref{eq:constraints} with $A,B>0$ gives a solution of the Einstein--Euler equations. \textup{(c)} Let \eqref{eq:label} hold, and put $\mathsf Y=R_{-\beta}-Q$ and $\mathsf Z=\big(R_{+\alpha}-P,\ (r,m)_\alpha-\frac A{\cosh\theta}\mathsf h(\psi-\theta)\big)$. Then, with a locally bounded $C$,
\[
\mathsf Y_\alpha=A\,\frac{\partial F_-}{\partial R_-}\,\mathsf Y,\qquad|\mathsf Z_\beta|\le C\,(|\mathsf Y|+|\mathsf Z|).
\]
\end{lemma}

\begin{proof}
(a) has been shown. (b) Define $L_+=B^{-1}\partial_\beta$, $L_-=A^{-1}\partial_\alpha$, then $u,e,e_0,e_1$ by \eqref{eq:Lpm}, and let $h$ be the metric for which $e_0,e_1$ are orthonormal. The equations for $(r,m)$ say $e_0r=0$, $e_1r=\sqrt f$ and give $e_0m,e_1m$ as in \eqref{eq:frame}; so $m$ is the mass. Equation \eqref{eq:AB} says that $\nabla_uu=\mathsf a\,e$ and $\nabla_eu=\mathsf k\,e$ with the $\mathsf a,\mathsf k$ that the first two equations of \eqref{eq:fluid} assign to $u\ell,e\ell$. Now \eqref{eq:riemann} gives the two other equations of \eqref{eq:fluid} with the functions $\mathfrak a,\mathfrak k$ of \eqref{eq:frame}, that is, $\nabla_{e_0}e_0=\mathfrak a\,e_1$ and $\nabla_{e_1}e_0=\mathfrak k\,e_1$. So \eqref{eq:frame}, hence \eqref{eq:hess}, and $\nabla_aT^{ab}=0$ hold. By the Bianchi identity $E=G-8\pi T$, which has only a component $\mathsf x\,r^2d\Omega^2$ on the spheres, satisfies $0=\nabla_aE^{ab}=-\frac2r\mathsf x\nabla^br$. As $dr\ne0$, $\mathsf x=0$.

(c) The first equation is the difference of $\partial_\beta(AF_-)$, computed from the solution, and the equation for $Q_\alpha$. In the same way $\partial_\beta(R_{+\alpha}-P)$ is $B$ times a linear combination of the components of $\mathsf Z$. For the other components of $\mathsf Z$ consider
\[
\partial_\alpha\Big(\frac B{\cosh\theta}\mathsf h(\psi+\theta)\Big)-\partial_\beta\Big(\frac A{\cosh\theta}\mathsf h(\psi-\theta)\Big).
\]
If one replaces $R_{+\alpha}$, $R_{-\beta}$, $(r,m)_\alpha$ in it by the right sides of \eqref{eq:constraints}, it changes by terms that are linear in $\mathsf Y,\mathsf Z$. After this replacement it is $0$ for all values of $(V,W)$. To see this we may assume $A,B>0$, because it is a polynomial in $A,B$. The rules \eqref{eq:label}, \eqref{eq:constraints} define derivatives of functions of $(R_\pm,r,m)$ in the directions $e_0,e_1$, and by \eqref{eq:AB} the claim is that $e_0(e_1x)-e_1(e_0x)=\mathfrak a\,e_0x-\mathfrak k\,e_1x$ for $x=r$ and $x=m$. For $x=r$ this is $e_0\sqrt f=-\mathfrak k\sqrt f$, which is true. For $x=m$ it is
\[
e_0\big(4\pi r^2\sqrt f\,\mathsf e\big)+e_1\big(4\pi r^2\sqrt f\,\mathsf j\big)=-4\pi r^2\sqrt f\,(\mathfrak a\,\mathsf j+\mathfrak k\,\mathsf e).
\]
This follows from the formulas for $e_0\sqrt f$, $e_1\sqrt f$ after \eqref{eq:frame} and from the balance of energy, $e_0\mathsf e+e_1\mathsf j=-(\mathsf e+\mathsf s)\,\mathfrak k-2\,\mathsf j\,\mathfrak a-\frac{2\sqrt f}r\,\mathsf j$, which is one of the two equations \eqref{eq:riemann} in another form.
\end{proof}

\subsection{Data, slices and light rays}\label{sec:data}
\emph{Data.} Let $S$ be a spherically symmetric spacelike hypersurface with $2m<r$ on which $r$ increases with the radial proper length $l$. Its unit normal is $\mathbf t(\zeta)$ with a function $\zeta$, and its radial unit tangent is $\sinh\zeta\,e_0+\cosh\zeta\,e_1$. By \eqref{eq:frame}
\begin{equation}\label{eq:data}
\frac{dr}{dl}=\sqrt f\cosh\zeta,\qquad\mathbf t(\zeta)\,r=\sqrt f\sinh\zeta,\qquad\frac{dm}{dr}=4\pi r^2(\mathsf e-\mathsf j\tanh\zeta).
\end{equation}
Up to the sign convention for $k$, $\mathbf t(\zeta)r$ is $r$ times the eigenvalue of $k$ on the spheres. So $m$ and $\zeta$ are functions of $\bar g$ and $k$, and $\psi-\zeta$ is the rapidity of $u$ against the normal. The last equation in \eqref{eq:data} is a combination of the constraint equations. The other combination, the momentum constraint, gives the radial component of $k$, whose coefficient $\frac2r\frac{dr}{dl}$ is not zero. Hence \emph{data on a shell $I=\{r_1\le r\le r_2\}$ are the same as three functions $\eps>0,\psi,\zeta\in C^\infty(I)$ and a number $m(r_1)$, with $2m<r$}. We say that data on $I$ are close in $C^k$ if these functions of $r$ and this number are. In a chart of a surface $S$ this means the following. Let the area radius of $S$ increase and take all values in $I$, and let $\bar g$ be changed little in $C^{k+1}$ and $k,\eps,u$ in $C^k$, such that the new area radius still takes all values in $I$. Then the new data, as functions of the new area radius on $I$, are close to the old ones in $C^k$. One derivative of $\bar g$ is lost, because $dr/dl$ contains a derivative of $r$. The surface is \emph{polar} if $\zeta=0$.

\emph{The label problem.} On $S$ let $\alpha=-r$ and $\beta=r$. Then $\partial_r=BL_+-AL_-$ along $S$, and this is $(\sqrt f\cosh\zeta)^{-1}$ times the unit tangent. So on the line $\{\alpha+\beta=0\}$
\begin{equation}\label{eq:initial}
A=\frac{\cosh(\psi+\theta-\zeta)}{2\sinh\theta\,\sqrt f\cosh\zeta},\quad B=\frac{\cosh(\psi-\theta-\zeta)}{2\sinh\theta\,\sqrt f\cosh\zeta},\quad P=BF_+-\partial_rR_+,\quad Q=\partial_rR_-+AF_- .
\end{equation}
In particular $A,B>0$, and
\begin{equation}\label{eq:slopeS}
\varrho^{-1}<\frac AB<\varrho\quad\text{on }S,\qquad\varrho:=e^{2\theta} .
\end{equation}
The constraints \eqref{eq:constraints} hold on this line, by the definition of $P,Q$ and by \eqref{eq:data}. For $p=(\alpha,\beta)$ let $T(p)=\{(\alpha',\beta'):\alpha'\le\alpha,\ \beta'\le\beta,\ \alpha'+\beta'\ge0\}$. A \emph{past set} is a finite union of such triangles whose tips have $\alpha\le-r_1$, $\beta\le r_2$. Let $\Delta_\omega=\{\alpha\le-r_1,\ \beta\le r_2,\ 0\le\alpha+\beta\le\omega\}$.

\begin{lemma}\label{lem:picard}
Consider \eqref{eq:label} with initial values \eqref{eq:initial} on $\{\alpha+\beta=0\}$. The solution at $(\alpha,\beta)$ depends only on the data on $[-\alpha,\beta]$, and \eqref{eq:constraints} holds.
\begin{enumerate}
\item[\textup{(a)}] If the initial values lie in a compact set $\mathsf C$ of values $(V,W)$ with $r>0$, $2m<r$, $\eps>0$, there is an $\omega>0$ that depends only on $\mathsf C$ such that a $C^\infty$ solution exists on $\Delta_\omega$, with values in a small neighbourhood of $\mathsf C$.
\item[\textup{(b)}] If a $C^\infty$ solution exists on a past set $G$, then for all initial values that are close to its initial values in $C^k$ the solution exists on $G$ and is close to it in $C^k(G)$. The same is true if $\Phi,\Psi$ depend smoothly on parameters.
\end{enumerate}
\end{lemma}

\begin{proof}
The problem is $V(\alpha,\beta)=V(\alpha,-\alpha)+\int_{-\alpha}^\beta\Phi\,d\beta'$, $W(\alpha,\beta)=W(-\beta,\beta)+\int_{-\beta}^\alpha\Psi\,d\alpha'$, and the segments stay in $T(\alpha,\beta)$. Change $\Phi,\Psi$ outside a neighbourhood of the values in question such that they and their derivatives are bounded. Then the right sides define a contraction in the norm $\sup e^{-\lambda(\alpha+\beta)}|\cdot|$ for large $\lambda$, and the fixed point depends continuously on the initial values. In (a) for small $\omega$, and in (b) for close initial values, the change is not seen. The derivatives solve linear equations of the same type. The constraints hold by Lemma~\ref{lem:labels}(c): first $\mathsf Y=0$, then $\mathsf Z=0$.
\end{proof}

\emph{Slices and light rays.} From \eqref{eq:Lpm} one has
\begin{equation}\label{eq:rays}
2\sinh\theta\,e_1=\cosh(\psi-\theta)L_+-\cosh(\psi+\theta)L_-,\qquad2\sinh\theta\,(e_0\pm e_1)=e^{\mp\psi}\big(e^{\theta}L_\pm-e^{-\theta}L_\mp\big).
\end{equation}
Let $l_\pm=e_0\pm e_1$. The \emph{slices}, that is, the integral curves of $e_1$, are therefore graphs $\beta=\varphi(\alpha)$ in the label plane, and so are the light rays:
\begin{equation}\label{eq:slopes}
\varphi'=-\frac{\cosh(\psi-\theta)}{\cosh(\psi+\theta)}\,\frac AB\ \text{ (slices)},\quad\varphi'=-\varrho\,\frac AB\ \text{ (outgoing light)},\quad\varphi'=-\frac1\varrho\,\frac AB\ \text{ (ingoing light)}.
\end{equation}
These equations are regular wherever $B>0$, whatever the sign of $A$ is. Where $A>0$, the slope of a slice lies strictly between the two others. By \eqref{eq:slopeS} so does the slope $-1$ of $S$, and $S$ is a slice if it is polar. Along a slice
\begin{equation}\label{eq:drda}
\frac{dr}{d\alpha}=-\frac{2\sinh\theta\,\sqrt f}{\cosh(\psi+\theta)}\,A .
\end{equation}
If $t$ is constant on the slices and increases to the future, let $\mu$ be defined by $e_0t=e^{-\mu}f^{-1/2}$. The commutator of $e_0,e_1$ applied to $t$ gives $e_1(\mu+\frac12\ln f)=\mathfrak a$, and so
\begin{equation}\label{eq:polar}
g=-e^{2\mu}f\,dt^2+f^{-1}dr^2+r^2d\Omega^2,\qquad\partial_r\mu=\mathfrak m:=\frac{4\pi r(\mathsf e+\mathsf s)}f .
\end{equation}
We call $t$ a \emph{polar time}.

\begin{definition}\label{def:CD}
Data on $I=[r_1,r_2]$ satisfy condition \textup{(C)} if there are $r_1<r_1'<r_2'<r_2$ and a past set $G$ on which the label solution exists with $B>0$, such that with $J:=[-r_2',-r_1']$ the following is true.
\begin{itemize}
\item[\textup{(C0)}] There is a slice $\beta=\varphi_1(\alpha)>-\alpha$, $\alpha\in J$, such that $\mathcal K:=\{\alpha\in J,\,-\alpha\le\beta\le\varphi_1(\alpha)\}$ lies in the interior of $G$ relative to $\{\alpha+\beta\ge0\}$.
\item[\textup{(C1)}] There is a point $p_*=(\alpha_*,\beta_*)$, $\alpha_*$ in the interior of $J$, on a slice $\varphi_*$ with $-\alpha<\varphi_*(\alpha)<\varphi_1(\alpha)$ on $J$, such that $A>0$ on $\mathcal K_*:=\{\alpha\in J,\,-\alpha\le\beta\le\varphi_*(\alpha)\}$ except at $p_*$.
\item[\textup{(C2)}] At $p_*$ we have $N>0$ and
\begin{equation}\label{eq:cusp}
A=0,\qquad A_\alpha=0,\qquad A_{\alpha\alpha}>0,\qquad A_\beta<0 .
\end{equation}
\end{itemize}
They satisfy condition \textup{(D)} if in addition the two light rays from $p_*$ to the past, the outgoing one with $\alpha\ge\alpha_*$ and the ingoing one with $\alpha\le\alpha_*$, reach $\{\alpha+\beta=0\}$ at points with $\alpha$ in the interior of $J$.
\end{definition}

So (C) says that up to the slice $\varphi_*$ the solution is smooth, except at one sphere of this slice, where it has a generic cusp. (D) says that this sphere lies in the domain of dependence of the shell $r_1'<r<r_2'$. \emph{The light rays in \textup{(D)} lie below $\varphi_*$, where $A>0$.} To see this for the outgoing ray $\lambda(\alpha)$, $\alpha\ge\alpha_*$, consider $\mathsf D=\varphi_*-\lambda$. By \eqref{eq:slopes} and \eqref{eq:cusp} both curves differ from $\beta_*$ by at most $C(\alpha-\alpha_*)^3$, so on both $A=\frac12A_{\alpha\alpha}(p_*)(\alpha-\alpha_*)^2(1+O(\alpha-\alpha_*))$, and $\mathsf D'>0$ just after $\alpha_*$. At a later first zero of $\mathsf D$ we would have $\mathsf D'\le0$, but there $A>0$ and $\mathsf D'>0$ by \eqref{eq:slopes}. The other ray is treated in the same way.

\subsection{Short pulses form a cusp}\label{sec:pulses}

\begin{proposition}\label{prop:pulse}
Let $(\mathring\eps,\mathring\psi,\mathring m)$ be $C^\infty$ polar data on $I=[r_1,r_2]$, let \eqref{eq:G} hold at $\mathring\eps(r_*)$, and let $r_1<r_1'<r_*-\delta_1<r_*+\delta_1<r_2'<r_2$. For every $\nu>0$ there are $C^\infty$ polar data $(\eps,\psi,m)$ on $I$ that satisfy \textup{(C)} and \textup{(D)} with these $r_1',r_2'$ and with $G\subset\Delta_\nu$, that are equal to the given data for $|r-r_*|\ge\delta_1$, $m$ included, and for which $|\eps-\mathring\eps|+|\psi-\mathring\psi|+|m-\mathring m|\le\nu$.
\end{proposition}

On a polar slice $\bar g=f^{-1}dr^2+r^2d\Omega^2$, and the only component of $k$ is $\pm\mathfrak k$. So $\bar g$ and $k$ are close to those of the given data, too. The pulse has a small width $\eta$ and an amplitude $h$. It breaks after a time of the order $\eta/h$, before gravity and curvature matter.

\begin{proof}
\step{The data.} Let $\vartheta(x)=e^{-1/(1-x^2)}$ for $|x|<1$ and $\vartheta=0$ otherwise. As $\vartheta''=\frac{6x^4-2}{(1-x^2)^4}\vartheta$, the function $\vartheta'$ has exactly one minimum, at $x_0=3^{-1/4}$, and $\vartheta'(x_0)<0<\vartheta'''(x_0)$. Let the index $0$ denote values of the given data at $r_*$. The function $\tanh(\psi+\theta)$ is strictly increasing in $R_+$ near these values, since $N>0$. So for small $h>0$ there is a small $\Theta\in C_c^\infty([-1,1])$ such that for the states $R_+=R_{+0}+\Theta(x)$, $R_-=R_{-0}$
\[
\mathsf L(x):=\tanh(\psi+\theta)=\tanh(\psi_0+\theta_0)+h\,\vartheta(x),\qquad|\Theta|\le Ch .
\]
Fix $h$. Then $\mathsf L'\ge-1/\mathsf T_0$ with $\mathsf T_0:=1/(h|\vartheta'(x_0)|)$, with equality only at $x_0$, and $\mathsf L''(x_0)=0<\mathsf L'''(x_0)$. Let $b_+\ge0$, $b_+\ne0$, be a fixed smooth function with support in $(r_*+\frac14\delta_1,r_*+\frac34\delta_1)$. For small $\eta>0$ let $\mathbf d_\eta$ be the polar data with $m=\mathring m$ at $r_1$ and
\[
R_-=\mathring R_-,\ \ R_+=\mathring R_++\Theta\Big(\frac{r-r_*}\eta\Big)\ \text{ for }|r-r_*|\le\tfrac14\delta_1,\qquad(\eps,\psi)=(\mathring\eps+c_\eta b_+,\mathring\psi)\ \text{ otherwise}.
\]
On polar slices $m_r=4\pi r^2\mathsf e(\eps,\psi)$, and $\partial_\eps\mathsf e=\cosh^2\psi+p'\sinh^2\psi>0$. So $m-\mathring m$ at $r_*+\delta_1$ is $O(\eta)+c_\eta\int4\pi r^2\,\partial_\eps\mathsf e\,b_+\,dr+O(c_\eta^2)$, and it vanishes for a suitable $c_\eta=O(\eta)$. With this choice $\mathbf d_\eta$ is equal to the given data for $|r-r_*|\ge\delta_1$ and close to it in $C^0$ if first $h$ and then $\eta$ is small.

\step{Far from the pulse.} Let $\mathbf d_\eta^+$ be the data $(\mathring\eps+c_\eta b_+,\mathring\psi)$ on all of $I$ with the mass function that agrees with that of $\mathbf d_\eta$ for $r\ge r_*+\eta$. They are bounded in $C^\infty(I)$ uniformly in $\eta$. By Lemma~\ref{lem:picard}(a) their label solution, and that of the given data, exist on some $\Delta_{\omega_0}$ with $C^{-1}\le A,B\le C$, where $\omega_0$ and $C$ do not depend on $\eta$. The solution of $\mathbf d_\eta$ is equal to that of $\mathbf d^+_\eta$ where $-\alpha\ge r_*+\eta$, and to that of the given data where $\beta\le r_*-\eta$.

\step{Near the pulse.} Put $\alpha=-r_*+\eta\alpha_1$, $\beta=r_*+\eta\beta_1$, $P_1=\eta P$, $Q_1=\eta Q$, and keep the other unknowns. In these variables \eqref{eq:label} becomes a system whose right sides are smooth in the unknowns and in $\eta$, also at $\eta=0$, because every term with $F_\pm$, $1/r$, $(r,m)_\alpha$ or $(r,m)_\beta$ gets a factor $\eta$. The initial values at $\alpha_1+\beta_1=0$, as functions of $x=\beta_1$, are smooth in $(x,\eta)$ up to $\eta=0$. At $\eta=0$ they are $r=r_*$, $m=m_0$, $R_-=R_{-0}$, $Q_1=0$, $R_+=R_{+0}+\Theta(x)$, $P_1=-\Theta'(x)$, and the system is (we drop the index $1$)
\[
R_{+\beta}=R_{-\alpha}=P_\beta=Q_\alpha=0,\qquad A_\beta=-N\ell_\alpha B,\qquad B_\alpha=-(N+c)\,\ell_\alpha B,\qquad\ell_\alpha=\tfrac12P,
\]
with $r$ and $m$ constant.
So $R_+=R_{+0}+\Theta(-\alpha)$, the state depends only on $\alpha$, and $B(\alpha,\beta)=B(-\beta,\beta)\exp\big(-\int_{-\beta}^\alpha(N+c)\,d\ell\big)$ lies between two positive constants. The solution exists for all $\alpha+\beta\ge0$. Let $C_\pm=\cosh(\psi\pm\theta)/\cosh\theta$, and let $\mathsf T$ be defined by $\mathsf T=0$ on $\{\alpha+\beta=0\}$ and $\mathsf T_\beta=\sqrt{f_0}\,B\,C_+$. We claim that
\begin{equation}\label{eq:simple}
A=\frac{C_+}{2c\sqrt{f_0}}\,\big(1+\mathsf L'(-\alpha)\,\mathsf T\big),\qquad\mathsf T_\alpha=\sqrt{f_0}\,A\,C_- .
\end{equation}
($\mathsf T$ is the time, and \eqref{eq:simple} is the formula $A\propto-\partial x/\partial\alpha$ for a simple wave.) On $\{\mathsf T=0\}$ the first formula is \eqref{eq:initial} with $\zeta=0$. The $\beta$-derivative of its right side is $\frac{C_+^2}{2c}\mathsf L'(-\alpha)B$. As $R_-$ is constant, $\frac{d}{d\alpha}(\psi+\theta)=\frac{2Nc}{1-c^2}\ell_\alpha$, hence $-\mathsf L'(-\alpha)=\frac{2Nc}{C_+^2}\ell_\alpha$, and the derivative is $-N\ell_\alpha B=A_\beta$. On $\{\mathsf T=0\}$ the second formula holds because there $\mathsf T_\alpha=\mathsf T_\beta=\sqrt{f_0}\,BC_+=\frac{C_-C_+}{2c}=\sqrt{f_0}\,AC_-$. The $\beta$-derivatives of its two sides are $\sqrt{f_0}\,\partial_\alpha(BC_+)$ and $\sqrt{f_0}\,A_\beta C_-$, and they agree if $-(N+c)\,C_++\frac{dC_+}{d\ell}=-NC_-$. Here $\psi_\alpha=\ell_\alpha$, so $\frac{dC_+}{d\ell}=(1+c_\ell)\sinh\psi+c\cosh\psi$, and the equation reduces to $2Nc=1-c^2+c_\ell$, the definition of $N$.

\step{The cusp at $\eta=0$.} By \eqref{eq:simple} and \eqref{eq:slopes} the slices are the curves $\mathsf T=\mathrm{const}$. For $\mathsf T\le\mathsf T_0$ we have $A\ge0$, with equality only at the point $p_0$ given by $\alpha=-x_0$, $\mathsf T=\mathsf T_0$. At $p_0$ in turn $\mathsf T_\alpha=0$; $A_\alpha=0$, because $\mathsf L''(x_0)=0$; $\mathsf T_{\alpha\alpha}=0$; and
\[
A_{\alpha\alpha}=\frac{C_+}{2c\sqrt{f_0}}\,\mathsf L'''(x_0)\,\mathsf T_0>0,\qquad A_\beta=\frac{C_+}{2c\sqrt{f_0}}\,\mathsf L'(x_0)\,\mathsf T_\beta<0 .
\]
The past light rays from $p_0$ reach $\{\mathsf T=0\}$. They stay in $\{\mathsf T\le\mathsf T_0\}$, on them $\mathsf T$ decreases by \eqref{eq:slopes} and \eqref{eq:simple}, and for $|\alpha|>1$, where $A$ is a positive constant, it decreases at least at a constant rate in $\alpha$.

\step{Small $\eta$.} By Lemma~\ref{lem:picard}(b) the solution near the pulse converges in $C^\infty$ to that at $\eta=0$, uniformly on bounded sets of $(\alpha_1,\beta_1)$. Let $c_2>0$ be a lower bound of $\mathsf T_{\beta_1}$ at $\eta=0$; then $\mathsf T\le2\mathsf T_0$ implies $\alpha_1+\beta_1\le2\mathsf T_0/c_2$. Along a slice $\varphi$ of the solution of $\mathbf d_\eta$ let $\mathsf w(\alpha)=(\alpha+\varphi(\alpha))/\eta$. In the far regions $\varphi'+1$ vanishes for $\alpha+\beta=0$, as $S$ is a slice, so $|\frac{d\mathsf w}{d\alpha}|\le C\mathsf w$ there. Hence in these regions $\mathsf w$ changes at most by a factor $C'$ that does not depend on $\eta$. Let $\mathsf w_1=C'(2\mathsf T_0/c_2+1)$. A point with $0\le\alpha+\beta\le(\mathsf w_1+1)\eta$ that lies in none of the two far regions has $|\alpha_1|,|\beta_1|\le\mathsf w_1+2$. So for small $\eta$ the solution of $\mathbf d_\eta$ exists on $\Delta_\omega$, $\omega=(\mathsf w_1+1)\eta$, with $B>0$. The slice $\varphi_1$ through the point $\alpha_1=-2$, $\mathsf T=\frac32\mathsf T_0$ is close to the curve $\mathsf T=\frac32\mathsf T_0$ near the pulse and satisfies $0<\mathsf w\le\mathsf w_1$ everywhere. If $G\subset\Delta_\omega$ is a past set whose tips lie close together on $\alpha+\beta=\omega$, this is (C0).

The rest is perturbation. The map $(A,A_\alpha)$ has at $p_0$ the Jacobian determinant $-A_\beta A_{\alpha\alpha}>0$. So for small $\eta$ it has exactly one zero $p_*$ near $p_0$, and (C2) holds there. The argument that $A>0$ on and below the slice through $p_*$, except at $p_*$, is the one in the proof of Proposition~\ref{prop:open} below, with $\eta$ in place of the change of the data; in the far regions $A\ge C^{-1}$. So (C1) holds. The light rays from $p_*$ converge to those from $p_0$. They reach $\{\alpha+\beta=0\}$ transversally by \eqref{eq:slopeS}, at bounded values of $\alpha_1$, that is, at $r=r_*+O(\eta)$. This is (D).
\end{proof}

\subsection{Weak shocks}\label{sec:weak}
Let a shock move outwards into the fluid. We mark the state ahead of it, on its right side, by a hat; the state behind has no mark, and $[\,\cdot\,]$ is the value behind minus the value ahead. If $r$ and $m$ are continuous, the static frame is the same on both sides. Let $\mathbf t(z)$ be tangent to the shock. The jump conditions $[T^{ab}]\nu_b=0$ are
\begin{equation}\label{eq:RH}
[\mathsf j]=\tanh z\,[\mathsf e],\qquad[\mathsf s]=\tanh z\,[\mathsf j].
\end{equation}

\begin{lemma}[weak shocks]\label{lem:weak}
Let \eqref{eq:G} hold for all $\hat\eps$ in a compact set $\mathsf C$. There are $\delta_0>0$ and $C^\infty$ functions $E_0,E_1,E_2,E_3$ on $(-\delta_0,\delta_0)\times\mathsf C$ such that for every state $(\hat\psi,\hat\eps)$, $\hat\eps\in\mathsf C$, and every $\delta\in(0,\delta_0)$ there are a state $(\psi,\eps)$ with $\eps>\hat\eps$ and a $z$ that satisfy \eqref{eq:RH} and
\begin{gather}
R_+=\hat R_++\delta,\qquad R_-=\hat R_-+\delta^3E_0(\delta,\hat\eps),\label{eq:jumpR}\\
\frac{\sinh(\psi+\theta-z)}{\sinh(z-\psi+\theta)}=\delta E_1,\qquad\frac{\sinh(z-\hat\psi-\hat\theta)}{\sinh(z-\hat\psi+\hat\theta)}=\delta E_2,\qquad\frac{\sinh\hat\theta\,\sinh(z-\psi+\theta)}{\sinh\theta\,\sinh(z-\hat\psi+\hat\theta)}=E_3,\label{eq:E123}
\end{gather}
with $E_1=E_2=\frac N4$ and $E_3=1$ at $\delta=0$. The shock is supersonic relative to the fluid ahead and subsonic relative to the fluid behind, $z-\hat\psi>\hat\theta$ and $0<z-\psi<\theta$, and it produces entropy, $\Lambda>1$ in Definition~\textup{\ref{def:shock}}.
\end{lemma}

\begin{proof}
\step{The states.} In the rest frame of the shock let $v$ be the normal speed of the fluid, $\mathsf q=w\gamma^2v$ the flux of energy and $\Pi=\mathsf qv+p$ that of momentum, $\gamma^2=1/(1-v^2)$. Then $p=\Pi-\mathsf qv$ and $\eps=\mathsf q/v-\Pi$. If $\mathsf q,\Pi$ are the same on both sides, $\hat v$ ahead and $v$ behind, then $p-\hat p=\mathsf q(\hat v-v)$, $\eps-\hat\eps=\mathsf q\,\frac{\hat v-v}{\hat vv}$, $\hat\eps+p=\mathsf q\,\frac{1-\hat vv}{\hat v}$ and $\eps+\hat p=\mathsf q\,\frac{1-\hat vv}v$. Hence
\begin{equation}\label{eq:speeds}
\hat v^2=\frac{(p-\hat p)(\eps+\hat p)}{(\eps-\hat\eps)(\hat\eps+p)},\qquad v^2=\frac{(p-\hat p)(\hat\eps+p)}{(\eps-\hat\eps)(\eps+\hat p)} .
\end{equation}
Conversely, if $\hat v,v$ are given by \eqref{eq:speeds} and $\mathsf q:=(p-\hat p)/(\hat v-v)$, the four equations follow, and with them the equality of the fluxes. So \eqref{eq:RH} is equivalent to $z-\hat\psi=\mathsf S(\hat\eps,\eps)$ and $z-\psi=\mathsf S(\eps,\hat\eps)$, where
\[
\tanh^2\mathsf S(x,x')=\frac{p(x)-p(x')}{x-x'}\cdot\frac{x'+p(x)}{x+p(x')} .
\]
$\mathsf S$ is smooth near the diagonal, and $\mathsf S(x,x)=\theta(x)$. So $\psi-\hat\psi=\mathsf S(\hat\eps,\eps)-\mathsf S(\eps,\hat\eps)$, and by \eqref{eq:speeds} its hyperbolic tangent $\frac{\hat v-v}{1-\hat vv}$ has the square $\frac{(p-\hat p)(\eps-\hat\eps)}{(\hat\eps+p)(\eps+\hat p)}$. So $\psi-\hat\psi=\frac cw(\eps-\hat\eps)+O((\eps-\hat\eps)^2)$, and this is also the first term of $\ell-\hat\ell$. The function $\mathsf D:=(\psi-\hat\psi)-(\ell-\hat\ell)$ is smooth and antisymmetric in $(\eps,\hat\eps)$. So $\mathsf D=(\eps-\hat\eps)\mathsf D_1$ with $\mathsf D_1$ smooth, symmetric, and zero on the diagonal. On the diagonal the two partial derivatives of $\mathsf D_1$ are equal by symmetry, and their sum is zero. So $\mathsf D_1$ is divisible by $(\eps-\hat\eps)^2$, and $\mathsf D=(\eps-\hat\eps)^3\cdot\text{smooth}$. Let $\delta=[R_+]=[\psi]+[\ell]$. Its derivative with respect to $\eps$ at $\eps=\hat\eps$ is $2c/w>0$. So $\eps$ is a smooth function of $(\delta,\hat\eps)$, and $[R_-]=\mathsf D=\delta^3E_0$.

\step{The factors.} All arguments in \eqref{eq:E123} depend only on $(\delta,\hat\eps)$. Let $\varkappa$ be the derivative of $\mathsf S(x,x')$ with respect to $x'$ on the diagonal. Then $z-\hat\psi-\hat\theta=\mathsf S(\hat\eps,\eps)-\mathsf S(\hat\eps,\hat\eps)$ and $\psi+\theta-z=\mathsf S(\eps,\eps)-\mathsf S(\eps,\hat\eps)$ are both $\varkappa\,(\eps-\hat\eps)+O((\eps-\hat\eps)^2)$. Their sum is $[\psi+\theta]=\frac{Nc}{1-c^2}\delta+O(\delta^2)$, so each of them is $\frac{Nc}{2(1-c^2)}\delta+O(\delta^2)$. The denominators in \eqref{eq:E123} tend to $\sinh2\theta=\frac{2c}{1-c^2}$. This gives $E_1,E_2$, and $E_3=1$ at $\delta=0$ is clear. As $E_1,E_2>0$, the statement on the speeds follows.

\step{Entropy.} In the rest frame of the shock let $v$ run from $\hat v$ down to the speed $v$ behind, call the running speed $v'$, and let $\eps(v')$ be defined by $w\gamma^2v'=\mathsf q$ with the fixed flux $\mathsf q$. With $\Pi=\mathsf qv'+p$ and $j=n\gamma v'$ one computes, using $dn/n=d\eps/w$,
\[
d\Pi=\mathsf q\,\frac{v'^2-c^2}{(1+c^2)v'^2}\,dv',\qquad d\ln j=-\frac{\gamma^2v'}{\mathsf q}\,d\Pi,\qquad\frac{d(v'^2-c^2)}{dv'}\Big|_{v'=c}=\frac{2c^2(1-c^2)+wp''}{c\,(1-c^2)}>0 .
\]
For a weak shock all these $v'$ are close to $c$, so $v'^2-c^2$ is increasing. Therefore $\Pi$ first falls and then rises as $v'$ increases from $v$ to $\hat v$, and it is equal at the ends to a value $\Pi_0$. So $\Pi<\Pi_0$ in between, and integration by parts gives $\ln\Lambda=\frac1{\mathsf q}\int_v^{\hat v}\gamma^2v'\,d\Pi=\frac1{\mathsf q}\int_v^{\hat v}(\Pi_0-\Pi)\,d(\gamma^2v')>0$.
\end{proof}

\begin{lemma}[matching with gravity]\label{lem:match}
Let two solutions of \eqref{eq:label}, \eqref{eq:constraints} with $A,B>0$ be given, one behind and one ahead, the latter marked by hats. In the label plane let a curve behind be $\beta\mapsto(\alpha(\beta),\beta)$ and a curve ahead $\beta\mapsto(\sigma(\beta),\chi(\beta))$, $\chi'>0$. Let the states at corresponding points be related by \eqref{eq:jumpR} with some $\delta\in(0,\delta_0)$. The tangent vectors of the two curves are the same vector $\mathfrak l\,\mathbf t(z)$, $\mathfrak l>0$, in the static frames, if and only if
\begin{equation}\label{eq:M}
\alpha'A=\delta E_1\,B,\qquad\sigma'\hat A=-\delta E_2\,\chi'\hat B,\qquad B=E_3\,\chi'\hat B .
\end{equation}
Then, if $(r,m)=(\hat r,\hat m)$ at one point, or in the limit at one end while $\mathfrak l$ is bounded, it follows that $(r,m)=(\hat r,\hat m)$ along the whole curve.
\end{lemma}

\begin{proof}
The tangent vectors are $\mathbf T=\alpha'AL_-+BL_+$ and $\hat{\mathbf T}=\sigma'\hat A\hat L_-+\chi'\hat B\hat L_+$. For $\mathbf t(x)\wedge\mathbf t(x')=\sinh(x'-x)\,e_0\wedge e_1$ and \eqref{eq:Lpm} the condition $\mathbf T\wedge\mathbf t(z)=0$ is $\alpha'A\sinh(z-\psi+\theta)=B\sinh(\psi+\theta-z)$, which is the first equation of \eqref{eq:M}, and $\hat{\mathbf T}\wedge\mathbf t(z)=0$ is the second. The wedge products with $\mathbf t(\psi-\theta)$ and $\mathbf t(\hat\psi-\hat\theta)$ give the lengths
\begin{equation}\label{eq:tau}
\mathfrak l=\frac{2B\sinh\theta}{\sinh(z-\psi+\theta)},\qquad\hat{\mathfrak l}=\frac{2\chi'\hat B\sinh\hat\theta}{\sinh(z-\hat\psi+\hat\theta)},
\end{equation}
and these are equal if and only if the third equation holds. Along the curve $\frac d{d\beta}(r,m)=\mathfrak l\,\mathsf h(z)=\mathfrak l\sqrt f\,\big(\sinh z,\ 4\pi r^2(\mathsf e\sinh z-\mathsf j\cosh z)\big)$. By \eqref{eq:RH} $\mathsf e\sinh z-\mathsf j\cosh z$ is the same on both sides. So $(r,m)$ and $(\hat r,\hat m)$ solve the same ordinary differential equation with the same initial value.
\end{proof}

\subsection{The shock from a generic cusp}\label{sec:shockcusp}
Let $(\hat V,\hat W)$ be a $C^\infty$ solution of \eqref{eq:label} and \eqref{eq:constraints} in a neighbourhood of a point $p_*$ of the label plane, with $\hat B>0$, $N>0$ and \eqref{eq:cusp} at $p_*$. We move $p_*$ to the origin. The index $0$ denotes values of this solution at $p_*$. By \eqref{eq:Abeta} $\hat A_\beta(0)=-\frac12N_0P_0B_0$, so $P_0>0$: the wave is compressive. Let $\gamma_0:=\frac12N_0P_0B_0>0$. If we replace $\alpha$ by a multiple of itself, $\hat A$, $P$ and $\partial_\alpha$ are multiplied by the same number. So we may assume $\hat A_{\alpha\alpha}(0)=6\gamma_0$, and then
\begin{equation}\label{eq:Ahat}
\hat A(\alpha,\beta)=\gamma_0\,(3\alpha^2-\beta)+O\big(|\alpha|^3+|\alpha\beta|+\beta^2\big).
\end{equation}
Behind the shock we use $\beta=y^2$, and $\alpha=y$ on the shock. For $\eta>0$ let $\mathcal T_\eta=\{(\alpha,y):0\le y\le\alpha\le\eta\}$.

\begin{theorem}[the shock from a generic cusp]\label{thm:cusp}
There are $y_0>0$, functions $\sigma,\chi\in C^\infty([0,y_0])$ and $V,W\in C^\infty(\mathcal T_{y_0})$ with the following properties.
\begin{enumerate}
\item \emph{Behind the shock.} With $\beta=y^2$, $(V,W)$ satisfies \eqref{eq:label} and \eqref{eq:constraints} for $y>0$, and $(V,W)=(\hat V,\hat W)$ for $y=0$. Moreover $B>0$ and $A\ge\gamma_0\alpha^2$.
\item \emph{Ahead of the shock.} $\sigma=-y+O(y^2)$, $\chi=y^2+O(y^3)$, and $\chi_y>0$ for $y>0$. We have $\hat A\ge\gamma_0\alpha^2$ at all points $(\alpha,\beta)$ with $\beta=\chi(y)$, $0<y\le y_0$, $-y_0\le\alpha\le\sigma(y)$.
\item \emph{At the shock.} For $0<y\le y_0$ the point $(\alpha,y)=(y,y)$ behind and the point $(\sigma(y),\chi(y))$ ahead have the same $r$ and $m$, the two curves have there the same tangent vector $\mathfrak l\,\mathbf t(z)$, and the states satisfy the jump conditions \eqref{eq:RH} and
\begin{equation}\label{eq:strength}
[R_+]=\delta=2P_0\,y+O(y^2)>0,\qquad[R_-]=\delta^3E_0=O(y^3).
\end{equation}
\item \emph{Uniqueness.} Let $0<y_1\le y_0$. Let $V',W'$ be continuous on $\mathcal T_{y_1}$, let $\sigma',\chi'$ be continuous on $[0,y_1]$, continuously differentiable for $y>0$, and $0$ at $y=0$, with values $(\sigma'(y),\chi'(y))$ at which $(\hat V,\hat W)$ is defined, and let them solve the same problem: \eqref{eq:label} and \eqref{eq:constraints} hold behind the shock for $y>0$, $V'=\hat V$ for $y=0$, and for $0<y\le y_1$ the states on both sides of the shock satisfy \eqref{eq:jumpR} with some $\delta'\in(0,\delta_0)$, and \eqref{eq:M} holds. If $\delta'/y$ does not tend to $0$ for $y\to0$, this solution is the one of \textup{(i)} to \textup{(iii)}.
\end{enumerate}
\end{theorem}

By Lemma~\ref{lem:weak} the shock is supersonic relative to the fluid ahead, subsonic relative to the fluid behind, and produces entropy. (iv) says that a generic cusp determines strength and path of the shock. No smallness is assumed there. The class is the following. Behind the shock the label $\beta$ is normalised such that the shock is the curve $\alpha=\sqrt\beta$. In these labels $A,B,R_\pm,R_{+\alpha},R_{-\beta},r,m$ are continuous functions up to the cusp, and the strength $\delta'$ of the shock is not $o(\sqrt\beta)$. As the normalisation uses the shock, the continuity of $B$ and $R_{-\beta}$ at the cusp is also a condition on its path. Apart from this nothing is assumed about the path, except that it stays where the solution ahead is defined. By Remark~\ref{rem:regularity}(1) the last condition can also be stated with the time: the strength is not $o(\sqrt{t-t_*})$.

\begin{proof}
\step{Step 1: the problem behind the shock for given values on the shock.} For a function $\varphi$ of $y$, or of $(\alpha,y)$, let
\[
\langle\varphi\rangle(y)=\int_0^12\lambda\,\varphi(\lambda y)\,d\lambda,\qquad\text{or}\qquad\langle\varphi\rangle(y)=\int_0^12\lambda\,\varphi(y,\lambda y)\,d\lambda=\frac1{y^2}\int_0^y2y'\varphi(y,y')\,dy' .
\]

\begin{lemma}\label{lem:inner}
Let $W_d$ be a continuous function on $[0,y_0]$ with values in a compact set. If $y_0$ is small, the problem
\[
V_y=2y\,\Phi(V,W),\quad W_\alpha=\Psi(V,W)\ \text{ on }\mathcal T_{y_0},\qquad V(\alpha,0)=\hat V(\alpha,0),\quad W(y,y)=W_d(y)
\]
has exactly one continuous solution. With constants $C$ that do not depend on $y_0$ or $k$ the following holds.
\begin{enumerate}
\item[\textup{(a)}] $|V-V_0|+|W(\alpha,y)-W_d(y)|\le Cy_0$.
\item[\textup{(b)}] For the solutions of two functions $W_d,W_d'$ we have, in sup norms, $|V-V'|\le Cy_0^2\|W_d-W_d'\|$ and $\big|(W-W')(\alpha,y)-(W_d-W_d')(y)\big|\le Cy_0\|W_d-W_d'\|$.
\item[\textup{(c)}] If $W_d\in C^k$, $k\ge1$, then $V,W\in C^k(\mathcal T_{y_0})$ and $|\partial_y^kW(\alpha,y)-W_d^{(k)}(y)|\le Cy_0\|W_d^{(k)}\|+C_k$. All other derivatives of $V,W$ of order at most $k$ are bounded by $C_k$. Here $C_k$ depends on $k$ and on a bound of $W_d$ in $C^{k-1}$.
\end{enumerate}
\end{lemma}

\begin{proof}
The problem says $V=\hat V(\alpha,0)+\int_0^y2y'\Phi\,dy'$, $W=W_d(y)+\int_y^\alpha\Psi\,d\alpha'$, and the segments stay in $\mathcal T_{y_0}$. The right sides define a contraction for small $y_0$; solutions are unique for every $y_0$, as one sees with the weight $e^{-\lambda(\alpha+y)}$. This gives (a) and (b). For (c) let $V,W\in C^{k-1}$. Then $W_\alpha=\Psi$ and $V_y=2y\Phi$ are in $C^{k-1}$. $V$ solves an ordinary differential equation in $y$ whose parameter $\alpha$ enters through $W$, and $\partial_\alpha^kW=\partial_\alpha^{k-1}\Psi$ is continuous; so $\partial_\alpha^kV$ exists and is continuous. In the same way $\partial_y^kW$ exists. So $V,W\in C^k$. For the bounds suppose that all derivatives of order at most $k-1$ are bounded by $C_k$. A derivative $\partial_\alpha^i\partial_y^jW$ of order $k$ with $i\ge1$ is a derivative of order $k-1$ of $\Psi(V,W)$, and $\partial_\alpha^i\partial_y^jV$ with $j\ge1$ is one of $2y\Phi(V,W)$. The derivative $\partial_\alpha^kV$ solves a linear equation in $y$ whose inhomogeneous terms are of these kinds. So all of them are bounded by $C_k$. Finally $\partial_\alpha(\partial_y^kW)=\Psi_W\,\partial_y^kW+O(C_k)$ and
\[
W_d^{(k)}(y)=(\partial_\alpha+\partial_y)^kW\big|_{\alpha=y}=\partial_y^kW(y,y)+O(C_k).\qedhere
\]
\end{proof}

\step{Step 2: the fixed point problem.} The unknown is $\mathbf x=(e,k,q,\rho,\varsigma)$, five functions on $[0,y_0]$, with
\begin{equation}\label{eq:unknown}
W_d=\big(B_0(1+e),\ R_{-0}+\rho,\ Q_0+\varsigma\big),\qquad\chi=y^2\langle1+k\rangle,\qquad\sigma=-y\,(1+q).
\end{equation}
So $\chi_\beta=\chi_y/2y=1+k$. (In this proof $e$ and $k$ are these functions, not the vector $e$ and the second fundamental form.) For given $\mathbf x$ let $(V,W)$ be the solution of Lemma~\ref{lem:inner}. On the shock we write $V,W$ for the values at $(y,y)$, and hats for values at $(\sigma,\chi)$. Let $\delta=R_+-\hat R_+$ and
\begin{equation}\label{eq:quotients}
\begin{gathered}
\mathsf A:=\frac A{y^2}=\frac{\hat A(y,0)}{y^2}+\langle\Phi_A\rangle,\qquad\hat{\mathsf A}:=\frac{\hat A(\sigma,\chi)}{y^2},\\
\mathsf d:=\frac\delta y=\frac{\hat R_+(y,0)-\hat R_+(\sigma,\chi)}y+y\,\langle BF_+\rangle ,
\end{gathered}
\end{equation}
where $\Phi_A$ is the right side of the equation for $A$. By Taylor's formula and \eqref{eq:Ahat} the first term of $\mathsf A$ is a smooth function of $y$, and $\hat{\mathsf A}$ and the first term of $\mathsf d$ are smooth functions of $(y,q,\langle k\rangle)$. At $y=0$ these three are $3\gamma_0$, $\gamma_0\big(3(1+q)^2-1-\langle k\rangle\big)$ and $P_0(2+q)$. \emph{So no derivative is lost by the division by powers of $y$.}

On the shock $\alpha_\beta=\frac1{2y}$ and $\sigma_\beta=-\frac1{2y}(1+q+yq_y)$. So \eqref{eq:M} is equivalent to
\begin{equation}\label{eq:My}
\mathsf A=2B\,\mathsf dE_1,\qquad(1+q+yq_y)\,\hat{\mathsf A}=2(1+k)\hat B\,\mathsf dE_2,\qquad B=(1+k)\hat BE_3 ,
\end{equation}
with $E_i$ taken at $(\delta,\hat\eps)$. The second equation is an equation for $q$ with a singular point at $y=0$. Written as $(y^{7/2}q)_y=y^{5/2}\mathsf f$ it can be integrated. We are led to the map $\mathcal F(\mathbf x)=\mathbf x^+=(e^+,k^+,q^+,\rho^+,\varsigma^+)$,
\begin{equation}\label{eq:map}
\begin{aligned}
1+e^+&=\frac{\mathsf A}{2B_0\,\mathsf dE_1},\qquad1+k^+=\frac{B_0(1+e^+)}{\hat BE_3},\qquad R_{-0}+\rho^+=\hat R_-+\delta^3E_0,\\
q^+(y)&=\int_0^1\lambda^{5/2}\,\mathsf f(\lambda y)\,d\lambda,\qquad\mathsf f:=\tfrac52q-1+\frac{2(1+k)\hat B\,\mathsf dE_2}{\hat{\mathsf A}},\\
Q_0+\varsigma^+&=(1+k)\big(\hat Q-\delta E_2\hat B\hat F_-\big)-\delta E_1BF_-+\mathsf R .
\end{aligned}
\end{equation}
The last line is what one gets by differentiating $R_-=\hat R_-+\delta^3E_0$ along the shock by $\beta$, with \eqref{eq:constraints} and \eqref{eq:M}. In it $\mathsf R$ stands for $\frac d{d\beta}\big(\delta^3E_0(\delta,\hat\eps)\big)$, written without derivatives of $\mathbf x$:
\begin{equation}\label{eq:dots}
\begin{gathered}
\mathsf R=\delta^2\,\partial_\delta(\delta E_0)\,\dot\delta+2\delta^2E_0\,\dot\delta+\delta^3\,\partial_{\hat\eps}E_0\,\dot\eps,\qquad\dot\sigma=-\frac{(1+k)\hat B\,\mathsf dE_2}{y\,\hat{\mathsf A}},\\
\dot\delta=\frac P{2y}+BF_+-\dot\sigma\hat P-(1+k)\hat B\hat F_+,\qquad\dot\eps=\dot\sigma\,\hat\eps_\alpha+(1+k)\,\hat\eps_\beta .
\end{gathered}
\end{equation}
Since $y\dot\delta$, $y\dot\eps$ are smooth functions of $y$ and of the values of the unknowns, and $\delta=y\,\mathsf d$, $\mathsf R$ is $y$ times such a function.

\step{Step 3: contraction.} For $K\ge1$ let $|\mathbf x|_*=\sup\max\big(|e|,|k|,\frac32|q|,K|\rho|,K^{-1}|\varsigma|\big)$, and consider the ball $\{|\mathbf x|_*\le\nu\}$, $\nu\le1$ small. For two expressions we write $\mathsf p\equiv\mathsf p'$ if $\mathsf p-\mathsf p'$, as a function of $\mathbf x$ in this ball, is Lipschitz with a constant $C_K(\nu+y_0)$ in the norm $|\cdot|_*$, and is at most $C_Ky_0$ at $\mathbf x=0$. Here $C_K$ depends on $K$, while constants $C$ do not. By Lemma~\ref{lem:inner} $V\equiv V_0$ and $W(\alpha,y)\equiv W_d(y)$ on $\mathcal T_{y_0}$; moreover $A=O(y_0^2)$ with a Lipschitz constant $C_Ky_0^2$. So by \eqref{eq:Abeta} $\varsigma$ enters $\Phi_A$ only with a small factor, and $\Phi_A\equiv-\gamma_0(1+e)+c_1\rho$ with a constant $c_1$. Hence
\[
\begin{gathered}
\mathsf A\equiv\gamma_0(2-\langle e\rangle)+c_1\langle\rho\rangle,\qquad\hat{\mathsf A}\equiv\gamma_0(2+6q-\langle k\rangle),\qquad\mathsf d\equiv P_0(2+q),\\
E_1\equiv E_2\equiv\tfrac14N_0,\qquad E_3\equiv1,\qquad\hat B\equiv B_0 .
\end{gathered}
\]
As $\frac12N_0P_0B_0=\gamma_0$, this gives
\begin{equation}\label{eq:frozen}
\begin{gathered}
1+e^+\equiv\frac{2-\langle e\rangle+\frac{c_1}{\gamma_0}\langle\rho\rangle}{2+q}\equiv1-\tfrac12\langle e\rangle-\tfrac12q+\tfrac{c_1}{2\gamma_0}\langle\rho\rangle,\qquad k^+\equiv e^+,\\
\mathsf f\equiv\tfrac52q-1+\frac{(1+k)(2+q)}{2+6q-\langle k\rangle}\equiv k+\tfrac12\langle k\rangle,\qquad\rho^+\equiv0,\qquad\varsigma^+\equiv Q_0k .
\end{gathered}
\end{equation}
Now $\langle\cdot\rangle$ has norm $1$, and $\int_0^1\lambda^{5/2}d\lambda=\frac27$. So for the difference of two arguments, divided by $|\mathbf x-\mathbf x'|_*$, we have up to $C_K(\nu+y_0)$ the bounds
\[
|e^+|,\,|k^+|:\ \tfrac12+\tfrac12\cdot\tfrac23+\tfrac CK=\tfrac56+\tfrac CK,\qquad\tfrac32|q^+|:\ \tfrac32\cdot\tfrac27\cdot\tfrac32=\tfrac9{14},\qquad K^{-1}|\varsigma^+|:\ \tfrac CK,\qquad K|\rho^+|:\ 0 .
\]
Choose first $K$ large, then $\nu$ small, then $y_0$ small. Then $\mathcal F$ is Lipschitz with the constant $\frac9{10}$, and $|\mathcal F(0)|_*\le C_Ky_0\le\frac\nu{20}$. So $\mathcal F$ maps the ball into itself and has exactly one fixed point $\mathbf x$ in it. It satisfies $|\mathbf x|_*\le\frac\nu2$, and $\mathbf x_n:=\mathcal F^n(0)\to\mathbf x$ uniformly. The values of $\mathcal F(\mathbf x)$ on $[0,y]$ depend only on those of $\mathbf x$ on $[0,y]$. So all this is true on every smaller interval, too; in particular $|\mathbf x(y)|\le C_Ky$, and $\mathbf x(0)=0$.

\step{Step 4: all derivatives.} Let $k'\ge1$, and let the $\mathbf x_n$ be bounded in $C^{k'-1}([0,y_0])$ uniformly in $n$. Apply $\partial_y^{k'}$ to \eqref{eq:map}. A term that contains a derivative of order $k'$ of $\mathbf x_n$ has as its coefficient a \emph{first} partial derivative of the functions in \eqref{eq:map}. So these terms are given by the linearisation used in Step 3, applied to $\mathbf x_n^{(k')}$, with two changes: in the averages $\varphi(\lambda y)$ is replaced by $\lambda^{k'}\varphi^{(k')}(\lambda y)$, which makes them smaller, and by Lemma~\ref{lem:inner}(c) $\partial_y^{k'}W$ is equal to $W_d^{(k')}$ up to $Cy_0\|W_d^{(k')}\|+C_{k'}$. With the \emph{same} $K$, $\nu$, $y_0$ we obtain
\[
|\mathbf x_{n+1}^{(k')}|_*\le\tfrac9{10}\,|\mathbf x_n^{(k')}|_*+C_{k'} .
\]
So the $\mathbf x_n$ are bounded in every $C^{k'}([0,y_0])$, and $\mathbf x\in C^\infty([0,y_0])$. By Lemma~\ref{lem:inner} $V,W\in C^\infty(\mathcal T_{y_0})$.

\step{Step 5: the fixed point solves the problem.} For the fixed point $(y^{7/2}q)_y=y^{5/2}\mathsf f$, and this is the second equation of \eqref{eq:My}; the first and the third are immediate. $\delta=y\,\mathsf d$ with $\mathsf d(0)=2P_0>0$, so $0<\delta<\delta_0$ for small $y>0$, and \eqref{eq:jumpR} and \eqref{eq:M} hold. It remains to prove the constraints. Let $\mathsf Y,\mathsf Z$ be as in Lemma~\ref{lem:labels}(c). For $y=0$ we have $V=\hat V$, and $W=\hat W$ because both solve $W_\alpha=\Psi$ and agree at $\alpha=0$; so $\mathsf Z(\alpha,0)=0$. On the shock $R_{-\beta}=\frac d{d\beta}R_-(y,y)-\frac1{2y}AF_-$, since $R_{-\alpha}=AF_-$ is one of the equations \eqref{eq:label}. By \eqref{eq:M} and the definition of $\mathsf R$ the right side would be $Q$ if $\dot\delta$ in \eqref{eq:dots} contained $R_{+\alpha}$ in place of $P$. So
\[
\mathsf Y(y,y)=\frac{\partial(\delta^3E_0)}{\partial\delta}\,\frac1{2y}\,(R_{+\alpha}-P)(y,y),\qquad|\mathsf Y(y,y)|\le Cy\,|\mathsf Z(y,y)| .
\]
By Lemma~\ref{lem:labels}(c) $|\mathsf Y(\alpha,y)|\le Cy|\mathsf Z(y,y)|$ and $|\mathsf Z(\alpha,y)|\le\int_0^y2y'C(|\mathsf Z|+|\mathsf Y|)(\alpha,y')\,dy'$. Gronwall's inequality for $\sup_\alpha|\mathsf Z(\alpha,y)|$ gives $\mathsf Z=0$ and $\mathsf Y=0$. So \eqref{eq:constraints} holds. By \eqref{eq:tau} $\mathfrak l$ is bounded, and for $y\to0$ both curves tend to $p_*$. So $r=\hat r$ and $m=\hat m$ on the shock by Lemma~\ref{lem:match}. This proves (iii).

\step{Step 6: signs.} We have $\Phi_A=-\gamma_0+O(y_0)$ on $\mathcal T_{y_0}$. For small $y_0$ therefore $A=\hat A(\alpha,0)+\int_0^y2y'\Phi_A\,dy'\ge(3\gamma_0-Cy_0)\alpha^2-(\gamma_0+Cy_0)y^2\ge\gamma_0\alpha^2$, and $B\ge\frac12B_0$. This is (i). In (ii) $\beta=\chi(y)\le(1+C|\alpha|)\alpha^2$, because $|\alpha|\ge|\sigma(y)|=y(1+O(y))$. By \eqref{eq:Ahat} $\hat A\ge\gamma_0(2-C|\alpha|)\alpha^2\ge\gamma_0\alpha^2$ for small $y_0$.

\step{Step 7: $\chi_y/y$ and $\sigma/y$ have limits.} Let a solution as in (iv) be given; we omit the primes. All limits are for $y\to0$. We have $\delta=R_+(y,y)-\hat R_+(\sigma,\chi)\to0$. So \eqref{eq:jumpR} gives $R_-(0,0)=R_{-0}$, the state at the origin is that of $p_*$, and $E_1,E_2\to\frac14N_0$, $E_3\to1$. Let $E=B(0,0)/B_0$ and $\mathsf d=\delta/y>0$. As $\alpha_\beta=\frac1{2y}$ and $\sigma_\beta=\frac{\sigma_y}{2y}$, \eqref{eq:M} says
\begin{equation}\label{eq:Mlimit}
\frac{A(y,y)}{y^2}=2B\,\mathsf dE_1,\qquad-\sigma_y\,\hat A(\sigma,\chi)=2y^2\,\mathsf d\,B\,\frac{E_2}{E_3},\qquad\chi_\beta=\frac B{\hat BE_3}\to E .
\end{equation}
So $\chi=y^2(E+o(1))$. By \eqref{eq:Abeta} and \eqref{eq:Ahat} $A(y,y)/y^2\to\gamma_0(3-E)$. If $E<0$, the first equation of \eqref{eq:Mlimit} is impossible, because $\mathsf d>0$.

\emph{$E=0$ is impossible, too.} In this case $B\,\mathsf d\to6\gamma_0/N_0=3P_0B_0$ and $B\to0$, so $\mathsf d\to\infty$. We have $R_+(y,y)=R_{+0}+P_0y+O(y^2)$ and $\hat R_+(\sigma,\chi)=R_{+0}+\sigma\,(P_0+O(|\sigma|))+O(y^2)$, hence
\begin{equation}\label{eq:sigmad}
\mathsf d=P_0-\frac\sigma y\,\big(P_0+O(|\sigma|)\big)+O(y).
\end{equation}
So $-\sigma/y\to\infty$. Then $\chi=o(y^2)=o(\sigma^2)$, and $\hat A(\sigma,\chi)=3\gamma_0\sigma^2(1+o(1))$ by \eqref{eq:Ahat}. The second equation of \eqref{eq:Mlimit} becomes $-\sigma_y\,\sigma^2=y^2(1+o(1))$. Integration gives $|\sigma|^3=y^3(1+o(1))$, a contradiction.

So $E>0$, and by \eqref{eq:Mlimit} $\mathsf d$ has the limit $P_0(3-E)/E$. This limit is not negative, and it is not $0$ by hypothesis. By \eqref{eq:sigmad} $\sigma/y$ has a limit, too, which we call $-s$. We have
\begin{equation}\label{eq:Elimit}
\mathsf d\to P_0(1+s)>0,\qquad s>-1,\qquad E=\frac3{2+s} .
\end{equation}

\step{Step 8: uniqueness.} Define $\mathbf x$ by \eqref{eq:unknown}. By Step 7 it is continuous on $[0,y_1]$, with $q(0)=s-1$, $e(0)=k(0)=E-1$ and $\rho(0)=0$, and $(V,W)$ is the solution of Lemma~\ref{lem:inner} for its $W_d$. Let $\kappa=1+k(0)=E$. Then $\hat{\mathsf A}\to\gamma_0(3s^2-\kappa)$, and the second equation of \eqref{eq:My} says
\[
-\sigma_y\,\hat{\mathsf A}=2(1+k)\hat B\,\mathsf dE_2\ \to\ \gamma_0\,\kappa\,(1+s)>0 .
\]
If $\hat{\mathsf A}\to0$, then $|\sigma_y|\to\infty$ with a fixed sign, and $\sigma/y$ is unbounded, in contradiction to Step 7. So $\sigma_y$ has a limit. It is equal to $\lim\sigma/y=-s$, and $s(3s^2-\kappa)=\kappa(1+s)$. With $\kappa=\frac3{2+s}$ this is
\begin{equation}\label{eq:quartic}
s^4+2s^3-2s-1=(s-1)(s+1)^3=0 .
\end{equation}
Hence $s=1$ and $E=\kappa=1$. By \eqref{eq:constraints} the last line of \eqref{eq:map} holds with $\varsigma^+=\varsigma$, and for $y\to0$ it gives $\varsigma(0)=0$. So $\mathbf x(0)=0$. On every interval $[0,y_2]$ on which $|\mathbf x|_*\le\nu$, $\mathbf x$ is a fixed point of $\mathcal F$: for $q$ this is true because $(y^{7/2}q)_y=y^{5/2}\mathsf f$ and $y^{7/2}q\to0$. So there $\mathbf x$ is equal to the fixed point $\mathbf x^\circ$ of Step 3. The set of all $y_2\in[0,y_1]$ such that $\mathbf x=\mathbf x^\circ$ on $[0,y_2]$ is closed and contains $0$. It is also open in $[0,y_1]$, because $|\mathbf x^\circ|_*\le\frac\nu2$ and $\mathbf x$ is continuous. So $\mathbf x=\mathbf x^\circ$ on $[0,y_1]$.
\end{proof}

\begin{remark}\label{rem:regularity}
(1) \emph{The excluded case.} If $\delta'/y\to0$ in Theorem~\ref{thm:cusp}(iv), Step 7 gives $E=3$ and $\sigma'/y\to1$. Then the curve ahead lies to first order on $\{\hat A=0\}$, and no shock of the order $\sqrt\beta$ starts. We do not know whether this can happen. For the model \eqref{eq:model} it cannot. Let $a$ be the label behind and $\lambda a$, $\lambda\ne1$, the label ahead. Since $x$ is continuous, $t=(1+\lambda+\lambda^2)a^2$, and the shock has the speed $\frac12(1+\lambda)a$. It follows that $a\,\frac{d\lambda}{da}=\frac{2(1-\lambda^2)}{1+2\lambda}$. So $|\lambda-1|$ grows when $a$ decreases to $0$ and $\lambda$ is close to $1$, and it does not tend to $0$.

In every case $\chi'=y^2(E+o(1))$ with $E>0$ and $\sigma'=O(y)$. A polar time $t$ that is smooth ahead of the shock has $\partial_\alpha t=O(|\hat A|)$, as \eqref{eq:slopes} shows. So on the shock $t-t_*=E\,\partial_\beta t(p_*)\,y^2(1+o(1))$. Hence $\delta'/y\to0$ is the same as $\delta'=o(\sqrt{t-t_*})$.

(2) \emph{Where the solution is not smooth.} Behind the shock $V,W$ are smooth functions of $\alpha$ and $\sqrt\beta$, not of $\beta$. Across the ingoing sound ray $\Cc=\{\beta=0,\ \alpha>0\}$, on which the solutions behind and ahead are joined, the derivatives $L_-R_+=P/A$, $L_+R_-=Q/B$ and $L_\pm R_\pm=F_\pm$ are continuous, and H\"older continuous with the exponent $\frac12$. We prove no more. In Minkowski space it is known that higher derivatives along $L_+$ are in general unbounded there \cite[Section 7.4]{ChristodoulouLisibach2016}; for a similar weak singularity in two dimensions see \cite{BuckmasterDrivasShkollerVicol2022}.
\end{remark}

\subsection{The space-time near the cusp}\label{sec:spacetime}
Let data satisfy (C). We take the label solution near $p_*$ as $(\hat V,\hat W)$ in Theorem~\ref{thm:cusp}. Near $p_*$ we use the labels of Section~\ref{sec:shockcusp}, in which $p_*=0$, but we go on to write $\{\alpha=-r_2'\}$ and $\{\alpha=-r_1'\}$ for the two lines that bound $\mathcal K$. Let
\[
\mathcal A=\big\{(\alpha,\beta)\in\mathcal K:\ \beta\le0,\ \text{or }\alpha\le\sigma(y_0),\ \text{or }\beta=\chi(y)\text{ and }\alpha\le\sigma(y)\text{ for some }y\in(0,y_0]\big\},
\]
and let $\mathcal G$ be the surface that one gets from $\mathcal A$ and $\mathcal T_{y_0}$ by gluing them along $\{\beta=0,\ 0\le\alpha\le y_0\}$ and along the shock $\Sigma$, $(\sigma(y),\chi(y))\sim(y,y)$. By Theorem~\ref{thm:cusp} $(V,W)$ is continuous on the first of these curves, and on $\Sigma$ the functions $r$, $m$ and the tangent vector of $\Sigma$, expressed in the static frame, agree. Let $t$ be a smooth function with positive derivative on the line $\{\alpha=-r_2'\}$, and constant on slices.

\begin{proposition}[slices]\label{prop:slices}
Let $t_*=t(\varphi_*)$. For small $\tau>0$ and $|t-t_*|<\tau$ the slice with the time $t$ runs in $\mathcal G$ from the line $\{\alpha=-r_2'\}$ to the line $\{\alpha=-r_1'\}$. For $t<t_*$ it does not meet $\Sigma$, for $t=t_*$ it passes through $p_*$, and for $t>t_*$ it crosses $\Sigma$ exactly once. Let $\mathcal N$ be the union of these slices.
\begin{enumerate}
\item[\textup{(a)}] On $\mathcal N\setminus\{p_*\}$ we have $A,B>0$. The map $(t,r)$ is a homeomorphism of $\mathcal N$ onto a set $\{|t-t_*|<\tau,\ r^-(t)\le r\le r^+(t)\}$ with continuous $r^\pm$. For $t>t_*$ the shock is a $C^\infty$ curve $r=r_\Sigma(t)$ in it, and $t$ is $C^\infty$ on both sides up to $\Sigma$.
\item[\textup{(b)}] \emph{Strength.} $[R_+]=c_1\sqrt{t-t_*}\,\big(1+O(\sqrt{t-t_*})\big)$ with $c_1=2P_0\,(\partial_\beta t(p_*))^{-1/2}>0$.
\item[\textup{(c)}] \emph{Profile.} On the slice $t=t_*$, with $r_\sharp=r(p_*)$,
\[
R_+-R_{+0}=-c_0\,(r-r_\sharp)^{1/3}\big(1+O(|r-r_\sharp|^{1/3})\big),\qquad c_0=P_0\Big(\frac{\cosh(\psi+\theta)}{2\gamma_0\sinh\theta\,\sqrt f}\Big)^{1/3}(p_*)>0 .
\]
\end{enumerate}
\end{proposition}

\begin{proof}
Near $0$ we have $\hat A=O(\alpha^2+|\beta|)$, so \eqref{eq:slopes} gives $|\varphi_*(\alpha)|\le C|\alpha|^3$.

\emph{$t\le t_*$.} These slices lie on or below $\varphi_*$. For small $\alpha>0$ we have $\varphi_*<0$, and for small $\alpha<0$ a point with $0<\beta\le C|\alpha|^3$ lies in $\mathcal A$ and not on $\Sigma$, since there $\Sigma$ is $\beta=\alpha^2(1+O(\alpha))$. So the slices stay in $\mathcal A$, and by (C1) $A>0$ on them except at $p_*$.

\emph{$t>t_*$.} Let $\varphi_t$ be the slice of the solution $(\hat V,\hat W)$ with the same starting point on $\{\alpha=-r_2'\}$. For small $t-t_*$ it is uniformly close to $\varphi_*$. Seen from ahead $\Sigma$ is a graph $\beta=\mathsf b(\alpha)$, $\alpha\le0$, with $\mathsf b=\alpha^2(1+O(\alpha))$ and $\mathsf b'=2\alpha(1+O(\alpha))$. For a fixed small $\alpha_1<0$ we have $\varphi_t(\alpha_1)<\mathsf b(\alpha_1)$, while $\varphi_t(0)>0=\mathsf b(0)$; and at a common point $\varphi_t'-\mathsf b'\ge2|\alpha|(1-C|\alpha|)-C\alpha^2>0$. So $\varphi_t$ meets $\Sigma$ exactly once, at the parameter $y=y_c$. Before this point it runs in $\mathcal A$, where $\hat A>0$ by Theorem~\ref{thm:cusp}(ii), \eqref{eq:Ahat}, (C1) and compactness. Behind $\Sigma$ the slice starts at $(y_c,y_c)$, and $d(y^2)/d\alpha\le-C^{-1}A\le-C^{-1}\alpha^2$ by Theorem~\ref{thm:cusp}(i). So $y$ reaches $0$ at a value $\alpha_c$ of $\alpha$ with $\alpha_c^3\le Cy_c^2$, which is less than $y_0$ if $\tau$ is small. From $(\alpha_c,0)$ on it is again a slice of $(\hat V,\hat W)$. It starts near $p_*$, so it is close to $\varphi_*$ and reaches $\{\alpha=-r_1'\}$. On it $\hat A>0$, near $p_*$ by \eqref{eq:Ahat} with $\beta\le0$ and elsewhere by (C1) and compactness.

(a) $A,B>0$ has been shown. The function $r$ is continuous on $\mathcal N$ and strictly decreasing along each slice by \eqref{eq:drda}, and $t$ is continuous, also at $p_*$, because slices through points near $p_*$ are close to $\varphi_*$. So $(t,r)$ is continuous and injective, and a homeomorphism on compact parts. Ahead of $\Sigma$ $t$ is a smooth function of the labels, and on $\Sigma$, $y>0$, it is a smooth function of $y$ with $\frac{dt}{d\beta}=\mathfrak l\cosh z\,e_0t>0$. In $\mathcal T_{y_0}$ the slices are, by \eqref{eq:slopes} with $\beta=y^2$, the solutions of
\[
\frac{d\alpha}{dy}=-2y\,\frac BA\,\frac{\cosh(\psi+\theta)}{\cosh(\psi-\theta)} .
\]
The right side is smooth in $(\alpha,y)$ up to $y=0$ as long as $\alpha>0$, because $A\ge\gamma_0\alpha^2$, and it is negative for $y>0$, while $\alpha$ increases with $y$ on $\Sigma$. So the slices are transversal to $\Sigma$, and behind $\Sigma$ $t$ is a smooth function of $(\alpha,y)$ for $\alpha>0$, up to $\Sigma$ and up to $\Cc=\{y=0\}$. Since $A>0$ on $\Cc$, the slices cross $\Cc$ transversally, and beyond it they solve the regular equation \eqref{eq:slopes} for $(\hat V,\hat W)$. So $t$ is a smooth function of the labels up to $\Cc$ from the other side, too.

(b) Ahead of $\Sigma$ the equation $e_1t=0$ gives $t_\alpha=\frac{\cosh(\psi-\theta)}{\cosh(\psi+\theta)}\frac{\hat A}{\hat B}t_\beta$, which vanishes at $p_*$ together with its $\alpha$-derivative. So on $\Sigma$ $t-t_*=t(\sigma,\chi)-t(0,0)=\partial_\beta t(p_*)\,y^2(1+O(y))$, while $\delta=2P_0y(1+O(y))$.

(c) On $\varphi_*$ we have $A=3\gamma_0\alpha^2+O(|\alpha|^3)$. So $r-r_\sharp=-\frac{2\sinh\theta\sqrt f}{\cosh(\psi+\theta)}(p_*)\,\gamma_0\,\alpha^3(1+O(\alpha))$ by \eqref{eq:drda}, and $R_+-R_{+0}=P_0\,\alpha+O(\alpha^2)$.
\end{proof}

The strength may be measured in other ways. All jumps are smooth functions of $\delta=[R_+]$, and those of $\eps$, $p$ and the velocity have a nonzero derivative at $\delta=0$, so they are of the same form as in (b). The jump of $R_-$ and $\ln\Lambda$ are $O(\delta^3)$.

\emph{Null coordinates.} Now we show that the metric is $C^{1,1}$, also at the cusp. There the first derivatives of the fluid variables are unbounded, but they are integrable along slices and light rays, because $dr/A$ is comparable to $|d\alpha|$. Let $\mathcal G_+=\mathcal K_*\cup\mathcal N$. A \emph{base curve} $\mathcal S$ is either $S$ over $J$, or a slice $t=t_1$ in $\mathcal N$, $t_1<t_*$. Let $\mathcal P$ be the set of all points of $\mathcal G_+$ on or to the future of $\mathcal S$ from which both light rays to the past reach $\mathcal S$ at interior points. If $\mathcal S=S$, then $p_*\in\mathcal P$ is condition (D); and if $t_1$ is close to $t_*$, it is true, since the speed of light $e^\mu f$ is bounded in the coordinates $(t,r)$. For $x\in\mathcal P$ let $x^+$ be the value of $r$ at the foot of the ingoing ray through $x$, and $-x^-$ the value of $r$ at the foot of the outgoing one. So on $\mathcal S$ we have $x^+=r=-x^-$.

\begin{proposition}[the metric is $C^{1,1}$]\label{prop:metric}
Let $p_*\in\mathcal P$.
\begin{enumerate}
\item[\textup{(a)}] $\mathcal P$ is open in the part of $\mathcal G_+$ on and above $\mathcal S$. With a point $x$ it contains the closed triangle that is bounded by the two past light rays from $x$ and by $\mathcal S$. The functions $(x^+,x^-)$ are a homeomorphism of $\mathcal P$ onto a relatively open subset of $\{x^++x^-\ge0\}$.
\item[\textup{(b)}] In these coordinates $g=-e^{2\varpi}\,dx^+dx^-+r^2d\Omega^2$, and $\varpi$ and $r$ are of class $C^{1,1}$ on all of $\mathcal P$.
\item[\textup{(c)}] $\mathcal P$ carries a $C^\infty$ structure for which $x^+,x^-$ are $C^{2,1}$ coordinates, so that $g$ is $C^{1,1}$, and for which metric and fluid are $C^\infty$ outside $\Sigma\cup\Cc\cup\{p_*\}$ and $C^\infty$ on both sides up to $\Sigma\setminus\{p_*\}$. Across $\Cc$ the fluid variables are $C^{1,1/2}$.
\item[\textup{(d)}] $\mathcal P\times S^2$ is a solution in the sense of Definition~\textup{\ref{def:solution}}. All points of $\Sigma\setminus\{p_*\}$ are shock points in the sense of Definition~\textup{\ref{def:shock}}.
\end{enumerate}
\end{proposition}

\begin{proof}
All constants are uniform on compact subsets of $\mathcal P$. Functions of the state and of $r,m$ have derivatives of order $1$ in the directions $e_0,e_1,l_\pm$ that are at most
\begin{equation}\label{eq:oneoverA}
C\Big(1+\frac1A\Big),
\end{equation}
since $L_-R_+=P/A$, $L_+R_-=Q/B$ and $L_\pm R_\pm=F_\pm$.

\step{Step 1: $\mu$ is Lipschitz in $(t,r)$, and light rays are unique.} Consider $\mathcal N$ and define $\mu$ by \eqref{eq:polar}. Across $\Sigma$ $e_0t$ is continuous, because $t$ is continuous on $\Sigma$ and $\mathbf t(z)t=\cosh z\,e_0t$ with the same $z$ on both sides. Across $\Cc$ it is continuous, too. For $t$ is smooth up to $\Cc$ from both sides by Proposition~\ref{prop:slices}, $\Cc$ is an integral curve of $L_-$, and $A$ is continuous on it, so $L_-t=A^{-1}\partial_\alpha t$ is the same on both sides; and $L_-t=\frac{\cosh(\psi-\theta)}{\cosh\theta}\,e_0t$ because $e_1t=0$. So $\mu$ and $m$ are continuous along the slices, and
\[
\mu(t,r)=\mu(t,r_e)-\int_r^{r_e}\mathfrak m(t,r')\,dr',
\]
where $r_e$ is a fixed radius near $\{\alpha=-r_2'\}$ at which all is smooth. As $\mathfrak m$ is bounded, and continuous off $\Sigma$, $\mu$ is continuous on $\mathcal N$. So $\partial_r=f^{-1/2}e_1$ and $\partial_t=e^\mu\sqrt f\,e_0$ have continuous coefficients, and by Remark~\ref{rem:regularity}(2) $R_\pm,r,m$ are $C^1$ in $(t,r)$ off $\Sigma\cup\{p_*\}$. For $t\ne t_*$ the slice does not pass through $p_*$, and we may differentiate under the integral:
\begin{equation}\label{eq:mut}
|\partial_t\mu(t,r)|\le C+|[\mathfrak m]\,r_\Sigma'(t)|+C\int\Big(1+\frac1A\Big)dr'\le C+C\int|d\alpha|\le C .
\end{equation}
Here we have used \eqref{eq:drda} and that $\alpha$ is monotone on the two pieces of the slice in $\mathcal A$ and in $\mathcal T_{y_0}$. So $\mu$ is Lipschitz in $(t,r)$; for $m$ this is clear from \eqref{eq:frame}. By the same formula $\partial_t\mu$ is continuous off $\Sigma$ for $t\ne t_*$. Hence near points of $\Cc$, where $t>t_*$, $\mu$ is $C^1$ in $(t,r)$, and so are $l_\pm,\mathfrak a,\mathfrak k$. Light rays in $\mathcal N$ are the solutions of $dr/dt=\pm e^\mu f$. So through each point there is exactly one of each family, and it depends continuously on the point. In $\mathcal K_*$ this is so by \eqref{eq:slopes}.

\step{Step 2: \textup{(a)}.} Light rays cross $\mathcal S$ transversally, by \eqref{eq:slopeS} if $\mathcal S=S$. So $\mathcal P$ is open and $x^\pm$ are continuous. To the future an outgoing ray crosses an ingoing one from the left to the right, so two such rays meet at most once. Hence $(x^+,x^-)$ is injective. Let $x\in\mathcal P$ and let $x'$ be a point of the triangle. To the past the outgoing ray from $x'$ cannot cross the outgoing side. It cannot cross the ingoing side either, because it would have been outside the triangle after that. So it stays in the triangle, which is compact, and as $t$ (in $\mathcal N$) or $\beta$ (in $\mathcal K_*$) decreases strictly along it, it ends on $\mathcal S$. The same is true for the ingoing ray, with $\alpha$ in place of $\beta$: by \eqref{eq:rays} $l_+\beta>0$ and $l_-\alpha>0$ where $A,B>0$. So $x'\in\mathcal P$. Continuous, injective maps between surfaces are open. We apply this to $(x^+,x^-)$ after an extension across $\mathcal S$, where all is smooth, and this proves (a).

\step{Step 3: null coordinates.} From $[e_0,e_1]=\mathfrak a\,e_0-\mathfrak k\,e_1$ we have $d(e^0\pm e^1)=(\pm\mathfrak k-\mathfrak a)\,e^0\wedge e^1$. Let $H_+$ solve $l_-H_+=\mathfrak k-\mathfrak a$ along the ingoing rays and $H_-$ solve $l_+H_-=\mathfrak k+\mathfrak a$ along the outgoing rays, with initial values on $\mathcal S$ such that the forms
\[
\xi^+=e^{-H_+}(e^0+e^1),\qquad\xi^-=e^{-H_-}(e^0-e^1)
\]
have the values $1$ and $-1$ on the tangent vector $\partial_r$ of $\mathcal S$. Since $\mathfrak a,\mathfrak k$ are bounded and continuous off $\Sigma$, and a light ray meets the timelike curve $\Sigma$ at most once, $H_\pm$ are continuous on $\mathcal P$. Let $\mathcal E$ be the union of $\Sigma$, $p_*$ and the light rays through $p_*$. \emph{Off $\mathcal E$ the functions $H_\pm$ are $C^1$.} Indeed, a light ray that does not pass through $p_*$ crosses $\Sigma$ and $\Cc$ transversally; on both sides of $\Sigma$ all is smooth up to $\Sigma$; near $\Cc$ the field $l_\mp$ and the right sides are $C^1$ in $(t,r)$ by Step 1; elsewhere all is smooth. So $H_\pm$ is obtained by integration along the flow of a piecewise $C^1$ field from smooth initial values. By the choice of $H_\pm$ we have $d\xi^\pm=0$ off $\mathcal E$. The forms are continuous on $\mathcal P$, and $\mathcal E$ consists of finitely many Lipschitz curves. So $\xi^\pm$ are closed on $\mathcal P$. As $\xi^+$ vanishes on $l_-$ and $\xi^-$ on $l_+$, it follows that $\xi^\pm=dx^\pm$. Hence $x^\pm$ are $C^1$ in $(t,r)$ and in the labels, and
\begin{equation}\label{eq:null}
h=-e^{2\varpi}\,dx^+dx^-,\qquad2\varpi=H_++H_-,\qquad\partial_\pm:=\frac\partial{\partial x^\pm}=\tfrac12e^{H_\pm}\,l_\pm .
\end{equation}

\step{Step 4: the equation for $\varpi$.} The connection form of the static frame is $\omega=\mathfrak a\,e^0+\mathfrak k\,e^1$. By \eqref{eq:null} and the definition of $H_\pm$ it is $\omega=\partial_+H_-\,dx^+-\partial_-H_+\,dx^-$. It is bounded and, off $\Sigma\cup\{p_*\}$, of class $C^1$ with $d\omega=\mathsf K\,e^0\wedge e^1$. By Einstein's equations on the spheres and the trace of \eqref{eq:hess} the Gauss curvature is
\begin{equation}\label{eq:gauss}
\mathsf K=\frac{\Box r}r-8\pi p=\frac{2m}{r^3}-4\pi(\eps+p),
\end{equation}
so it is bounded. On the tangent vector $\mathbf t(z)$ of $\Sigma$ the jump of $\omega$ is $\cosh z\,[\mathfrak a]+\sinh z\,[\mathfrak k]=\frac{4\pi r}{\sqrt f}\big(\cosh z\,[\mathsf s]-\sinh z\,[\mathsf j]\big)=0$ by \eqref{eq:RH}. The point $p_*$ gives no contribution, because $\omega$ is bounded. So $d\omega=\mathsf K\,e^0\wedge e^1$ holds on $\mathcal P$ in the sense of distributions. As $e^0\wedge e^1=-\frac12e^{2\varpi}dx^+\wedge dx^-$, this says
\begin{equation}\label{eq:wave}
\partial_+\partial_-\varpi=\mathfrak S:=\tfrac14\,e^{2\varpi}\,\mathsf K .
\end{equation}

\step{Step 5: \textup{(b)}.} Near $\mathcal S$ everything is smooth. $\varpi$ is continuous and $\mathfrak S$ is bounded, so \eqref{eq:wave} and the triangles in (a) give the formula of d'Alembert, and
\begin{equation}\label{eq:dalembert}
\partial_-\varpi(x^+,x^-)=(\partial_-\varpi)(-x^-,x^-)+\int_{-x^-}^{x^+}\mathfrak S(x',x^-)\,dx' .
\end{equation}
The integral is over a piece of an outgoing light ray. $\mathfrak S$ is continuous off $\Sigma$, and the ray meets $\Sigma$ at most once. So $\partial_-\varpi$ is continuous, and it is Lipschitz in $x^+$. In the same way $\partial_+\varpi$ is continuous. Now let $x^-\ne x^-(p_*)$. Then the ray does not pass through $p_*$, and we may differentiate \eqref{eq:dalembert} by $x^-$. The derivative is bounded by $C$, which contains the contribution of the jump of $\mathfrak S$ at the timelike curve $\Sigma$, plus $\int|\partial_-\mathfrak S|\,dx'$, and by \eqref{eq:oneoverA}
\[
\int|\partial_-\mathfrak S|\,dx'\le C\int\Big(1+\frac1A\Big)ds\le C+C\int|d\alpha|\le C,
\]
where $s$ is the parameter with $\frac d{ds}=l_+$. Here we have used that by \eqref{eq:rays} $\frac{d\alpha}{ds}=-\frac{e^{-\psi-\theta}}{2\sinh\theta}\,\frac1A$ along the ray, and that $\alpha$ is monotone on its pieces in $\mathcal A$ and in $\mathcal T_{y_0}$. As $\partial_-\varpi$ is continuous, it is Lipschitz. For $\partial_+\varpi$ use the ingoing rays. So $\varpi\in C^{1,1}$. The derivatives $\partial_\mp H_\pm$ are bounded by definition, and $\partial_\pm H_\pm=2\,\partial_\pm\varpi-\partial_\pm H_\mp$. So $H_\pm$ are Lipschitz, and so are $m$ and $\partial_\pm r=\pm\frac12e^{H_\pm}\sqrt f$. Hence $r\in C^{1,1}$.

\step{Step 6: \textup{(c)}.} $\Sigma$ and $\Cc$ start at $p_*$ and are timelike, so they lie in $\mathcal V=\{x^+>x^+(p_*),\,x^->x^-(p_*)\}$. The light rays that reach $\mathcal V$ do not pass through $p_*$. In $\mathcal A$ their equation is smooth in $(\alpha,\beta)$. In $\mathcal T_{y_0}$ it is $\frac{d\alpha}{dy}=-2y\,\varrho^{\mp1}\frac BA$, which is smooth in $(\alpha,y)$ up to $y=0$, $\alpha>0$, and up to $\Sigma$. So in $\mathcal V\cap\mathcal A$ the functions $x^\pm$ are smooth in the labels up to $\Sigma$ and $\Cc$, and in $\mathcal V\cap\mathcal T_{y_0}$ they are smooth in $(\alpha,y)$. We take the labels as coordinates on $\mathcal P\setminus(\Sigma\cup\Cc\cup\{p_*\})$ and $(x^+,x^-)$ on $\mathcal V$. This is a $C^\infty$ atlas of $\mathcal P\setminus\{p_*\}$ with the stated properties at $\Sigma$. At $\Cc$ the first derivatives of $R_\pm$ in $x^\pm$ are products of $e^{H_\pm}$ and functions of the state with $P/A$, $Q/B$, $F_\pm$, which are H\"older continuous with exponent $\frac12$.

It remains to choose coordinates near $p_*$ that are smooth for this atlas outside $p_*$. We may move the origin of $(x^+,x^-)$ to $p_*$. The function $x^+$ is not smooth in the labels only on the ray $\{x^+=0,\,x^->0\}$: the ingoing light rays that pass just before $p_*$ stay in $\mathcal A$, and those that pass just after $p_*$ have crossed $\Sigma$. Let $\tilde x^+$ be the value of $r$ at the point where the ingoing light ray of $(\hat V,\hat W)$ meets $\mathcal S$, minus this value for the ray through $p_*$. By \eqref{eq:slopes} with $\hat B>0$ these rays are the solutions of a regular equation, also where $\hat A\le0$. So $\tilde x^+$ is a smooth function of the labels near $p_*$ with $\partial_\beta\tilde x^+>0$, and it is equal to $x^+$ for $x^+\le0$. Near the ray $\{x^+=0,x^->0\}$ we have $\tilde x^+=\Xi(x^+)$ with $\Xi(\xi)=\xi$ for $\xi\le0$ and $\Xi$ smooth for $\xi>0$. There $h=-e^{2\tilde\varpi}d\tilde x^+dx^-$ with a smooth function $\tilde\varpi$ of $(\tilde x^+,x^-)$, so $\ln\Xi'(x^+)=2\varpi(x^+,x^-)-2\tilde\varpi(\Xi(x^+),x^-)$ for fixed $x^-$. By (b) $\Xi$ is $C^1$, then $C^2$, then $C^{2,1}$. So $|\Xi^{(j)}(\xi)-\id^{(j)}(\xi)|\le C\max(\xi,0)^{3-j}$ for $j\le3$ and $\xi\ne0$. Let $\varkappa(x^+,x^-)$ be homogeneous of degree $0$ and smooth outside $0$, equal to $1$ near the ray $\{x^+=0,x^->0\}$ and with support in a small cone around it. Then
\[
\check x^+=x^++\varkappa\,\big(\Xi(x^+)-x^+\big)
\]
is a smooth function for our atlas outside $p_*$, and $\check x^+-x^+$ has bounded third derivatives and vanishes at $0$ of third order. In the same way one gets $\check x^-$. So $(\check x^+,\check x^-)$ are $C^{2,1}$ coordinates near $p_*$, and with them we have a $C^\infty$ atlas of $\mathcal P$.

\step{Step 7: \textup{(d)}.} The metric is $C^{1,1}$ and the fluid variables are locally bounded. By Lemma~\ref{lem:labels}(b) Einstein's equations hold outside $\Sigma\cup\Cc\cup\{p_*\}$, hence almost everywhere. The current $nu$ is bounded, conserved off this set, continuous across $\Cc$, and its flux through $\Sigma$ increases by Lemma~\ref{lem:weak}. A sphere, which has codimension two, gives no contribution. So $\nabla_a(nu^a)\ge0$, with strict production on $\Sigma$. By (c) the conditions of Definition~\ref{def:shock} are satisfied at $\Sigma\setminus\{p_*\}$.
\end{proof}

\section{Open sets of smooth data}\label{sec:open}

We keep the notation of Section~\ref{sec:cusp}. First we show that the conditions (C) and (D) of Definition~\ref{def:CD} are open. Then we solve the initial value problem for such data, on a shell and on complete surfaces, and prove Theorems~\ref{thm:A} and~\ref{thm:C}.

\subsection{Openness}

\begin{proposition}\label{prop:open}
Let $C^\infty$ data $\mathbf d_0$ on $I=[r_1,r_2]$ satisfy \textup{(C)}, or \textup{(C)} and \textup{(D)}. Then all $C^\infty$ data on $I$ that are close to $\mathbf d_0$ in $C^3$ do so, too, with the same $r_1',r_2'$ and $G$.
\end{proposition}

\begin{proof}
By \eqref{eq:initial} the initial values $(V,W)$ are close in $C^2$, and by Lemma~\ref{lem:picard}(b) the label solutions are close in $C^2(G)$. So $B>0$ on $G$, and (C0) holds for the slice with the same starting point on $\{\alpha=-r_2'\}$. At $p_*$ the map $(\alpha,\beta)\mapsto(A,A_\alpha)$ has the Jacobian determinant $-A_\beta A_{\alpha\alpha}>0$. So for the new data it has exactly one zero $p_*'$ near $p_*$, and (C2) holds there. The slice $\varphi_*'$ through $p_*'$ is close to $\varphi_*$. So it is defined on $J$ and lies strictly between $S$ and the new slice $\varphi_1$.

It remains to show that $A>0$ on and below $\varphi_*'$ except at $p_*'$. Let $\epsilon$ be the distance of the two functions $A$ in $C^2(G)$. Constants $C$ depend only on $\mathbf d_0$; in particular $C$ bounds the third derivatives of the function $A$ of $\mathbf d_0$. We shift $p_*'$ to $0$. The second derivatives of the new $A$ satisfy $|D^2A(x)-D^2A(0)|\le2\epsilon+C|x|$. By \eqref{eq:slopes} the slice $\beta=\mathsf s(\alpha)$ through $0$ satisfies $|\mathsf s'|\le C|A(\alpha,\mathsf s)|\le C(|\mathsf s|+\alpha^2)$, hence $|\mathsf s|\le C|\alpha|^3$, and by Taylor's formula
\[
A(\alpha,\mathsf s(\alpha))\ge\big(\tfrac12A_{\alpha\alpha}(0)-2\epsilon-C|\alpha|\big)\,\alpha^2>0\qquad\text{for }0<|\alpha|\le\varrho_0,\ \epsilon\le\epsilon_0,
\]
where $\varrho_0,\epsilon_0>0$ depend only on $\mathbf d_0$. In a fixed neighbourhood of $p_*$ we have $A_\beta<0$, so $A$ is larger below the slice than on it. This proves the claim in a fixed ball around $p_*$. Outside this ball $A$ has for $\mathbf d_0$ a positive minimum on the compact set $\mathcal K_*$, and $A$ and the slices depend continuously on the data.

The light rays \eqref{eq:slopes} from $p_*'$ depend continuously on the data, and by \eqref{eq:slopeS} they cross $\{\alpha+\beta=0\}$ transversally. So their end points depend continuously on the data, and (D) is preserved.
\end{proof}

Condition (C2) contains three derivatives of the data. We do not claim openness in a weaker topology.

\subsection{Data on a shell}\label{sec:shell}
To find Cauchy surfaces we use a simple fact.

\begin{lemma}\label{lem:trap}
Let $g$ be a continuous Lorentzian metric, let $\mathsf C\subset M$ be compact, and let $F:\mathsf C\to\RR$ be continuous and strictly increasing along the future directed causal curves in $\mathsf C$. Then every past directed causal curve $\gamma:[0,\sigma_0)\to\mathsf C$ has a past endpoint in $\mathsf C$. This is true also if $M$ has a spacelike boundary up to which $g$ is of class $C^{1,1}$.
\end{lemma}

\begin{proof}
In the second case extend $M$ and $g$ across the boundary, as at the beginning of the proof of Lemma~\ref{lem:collar}. Suppose that there is no endpoint. Then we can parametrise $\gamma$ by $[0,\infty)$ as in Lemma~\ref{lem:limit}. $F(\gamma(\sigma))$ decreases, and it is bounded, so it has a limit $F_\infty$. By compactness and Lemma~\ref{lem:limit} a subsequence of the curves $\gamma(k+\cdot\,)$ converges locally uniformly to a past directed causal curve in $\mathsf C$, and $F=F_\infty$ on it. This is a contradiction.
\end{proof}

\begin{theorem}[data on a shell]\label{thm:shell}
Let $I=[r_1,r_2]$, $r_1>0$, and let $\Oc_I$ be the set of all $C^\infty$ data on $I$, in the sense of Section~\textup{\ref{sec:data}}, that satisfy \textup{(C)} and \textup{(D)}.
\begin{enumerate}
\item $\Oc_I$ is open in $C^3$. Let $\mathbf d$ be polar $C^\infty$ data on $I$, and let \eqref{eq:G} hold at an interior point $r_*$ of $I$. Then every $C^0$ neighbourhood of $\mathbf d$ contains elements of $\Oc_I$ that are equal to $\mathbf d$ outside a given neighbourhood of $r_*$.
\item Every $\mathbf d\in\Oc_I$ has on the open shell $S'=\{r_1'<r<r_2'\}$ of Definition~\textup{\ref{def:CD}} a development $M_I$. There is one sphere $X$ in it such that $M_I$ is $C^\infty$ outside $J^+(X)$. On $X$ a shock $\Sigma$ starts with strength $0$. All points of $\Sigma\setminus X$ are shock points, and near each of them metric and fluid are $C^\infty$ on both sides up to $\Sigma$. The metric is $C^{1,1}$, also at $X$. The strength of the shock is as in Proposition~\textup{\ref{prop:slices}(b)}, where $t$ is any polar time.
\end{enumerate}
\end{theorem}

\begin{proof}
(i) is Proposition~\ref{prop:open} together with Proposition~\ref{prop:pulse}. (ii) Let $M_I=\Pc\times S^2$, where $\Pc$ is the set of Proposition~\ref{prop:metric} for the base curve $\mathcal S=S$, and $X=\{p_*\}\times S^2$. By (D) $p_*\in\Pc$. As $\Pc$ is open, it contains a first piece of $\Sigma$. By Proposition~\ref{prop:metric} $M_I$ is a solution with the stated properties, since $\Sigma$ and $\Cc$ are timelike curves that start at $p_*$ and so lie in $J^+(X)$. We have to show that $S'$ is a Cauchy surface.

Let $F=x^++x^-$. Then $F=0$ on $S'$ and $F>0$ elsewhere. Along a future directed causal curve $x^+$ and $x^-$ do not decrease, and if both were constant on an interval, then the curve would be constant there, because the spheres are spacelike. So $F$ is strictly increasing along such curves, and each of them meets $S'$ at most once. Let $\gamma$ be a causal curve in $M_I$, followed from a point over $x\in\Pc$ to the past. Then $\gamma$ stays over the triangle $\{x'^+\le x^+(x),\ x'^-\le x^-(x),\ x'^++x'^-\ge0\}$. By Proposition~\ref{prop:metric}(a) this is a compact subset of $\Pc$. By Lemma~\ref{lem:trap} $\gamma$ has a past endpoint. If $\gamma$ cannot be continued to the past, this point lies on the boundary $S'$ of $M_I$.
\end{proof}

\subsection{Backgrounds}\label{sec:backgrounds}

\begin{definition}[background]\label{def:background}
Let a law $p(\eps)$ be given with $0<p'<1$ at the densities that occur. A \emph{background} is a spherically symmetric solution $M_{\mathrm b}$ in the sense of Definition~\ref{def:solution}, with the boundary $S_{\mathrm b}=\{t=0\}$, that is covered by polar slices: outside the centre
\[
M_{\mathrm b}=\{0\le t<T,\ r>0\}\times S^2,\qquad g_{\mathrm b}=-e^{2\mu_{\mathrm b}}f_{\mathrm b}\,dt^2+f_{\mathrm b}^{-1}dr^2+r^2d\Omega^2,\qquad f_{\mathrm b}=1-\frac{2m_{\mathrm b}}r>0,
\]
and $e^{\mu_{\mathrm b}}f_{\mathrm b}$ is bounded on $\{t\le T'\}$ for every $T'<T$. Let $r_*>\delta_0>0$. We say that the shell $|r-r_*|\le\delta_0$ is \emph{admissible} if there are $0<r_1<r_*-\delta_0$ and $r_2>r_*+\delta_0$ such that metric and fluid are $C^\infty$ with $\eps>0$ near $\{t=0,\ r_1\le r\le r_2\}$, and if \eqref{eq:G} holds at $t=0$, $r=r_*$.
\end{definition}

As $\eps\ge0$, we have $m_{\mathrm b}\ge0$ and $f_{\mathrm b}\le1$, so the slices are complete. $e^{\mu_{\mathrm b}}f_{\mathrm b}$ is the speed of radial light rays. The backgrounds of the introduction are those that are $C^\infty$ with $\eps>0$ everywhere, and then every shell is admissible for which \eqref{eq:G} holds at $r_*$. In general the metric is only $C^{1,1}$ in suitable coordinates, and there may be a vacuum region.

\begin{proposition}[examples]\label{prop:examples}
The following are backgrounds.
\begin{enumerate}
\item A static star with a regular centre and a surface, $2m<r$, vacuum outside. Every shell inside the star is admissible for which \eqref{eq:G} holds at $r_*$. An example is the law $p=k(\eps-\eps_s)$ with constants $0<k<1$, $\eps_s>0$, defined where $\eps+p>0$, for which \eqref{eq:G} holds everywhere.
\item Buchdahl's static solution \cite{Buchdahl1964}: for constants $K>0$ and $0<q<\frac1{19}(18-\sqrt{39})$ let $\mathsf F=q\,(1+K\bar r^2)^{-1/2}$ and
\[
g=-\Big(\frac{1-\mathsf F}{1+\mathsf F}\Big)^2dt^2+(1+\mathsf F)^4\big(d\bar r^2+\bar r^2d\Omega^2\big),\quad\eps=\frac{3K}{2\pi q^4}\,\frac{\mathsf F^5}{(1+\mathsf F)^5},\quad p=\frac K{2\pi q^4}\,\frac{\mathsf F^6}{(1-\mathsf F)(1+\mathsf F)^5}.
\]
It is $C^\infty$ on $\RR^3$ and asymptotically flat, and $\eps>0$. For the law $p(\eps)$ that is given by these formulas, $0<p'<1$ and \eqref{eq:G} hold at all densities that occur.
\item For $p=k\eps$ with a constant $0<k<1$, radiation included, there are backgrounds that are $C^\infty$ on $[0,T)\times\RR^3$, with $\eps>0$, asymptotically flat, and with $u$ orthogonal to $S_{\mathrm b}$. For large $r$ the density on $S_{\mathrm b}$ is a constant multiple of $r^{-6}$.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) Let $l$ be the proper length along the slices. The metric is $-\nu^2dt^2+dl^2+r^2d\Omega^2$, and by \eqref{eq:frame} with $\psi=0$ we have $\nu_l/\nu=\mathfrak a=f^{-1/2}(m/r^2+4\pi rp)$ and $r_l=\sqrt f$. As $m$ and $p$ are Lipschitz, also at the surface where $p=0$, the metric is $C^{1,1}$ and solves Einstein's equations almost everywhere. The current $nu$ has no divergence, and the speed of light $\nu\sqrt f$ is bounded. For the law in the example $\eps\ge\eps_s$ inside, so the pressure falls to $0$ at a finite radius; for the existence of static stars and the bound $2m<r$ see \cite{RendallSchmidt1991}. Here $p''=0$, and \eqref{eq:G} is $2k(1-k)>0$.

(ii) One checks Einstein's equations by computation. $\mathsf F$ decreases from $q$ to $0$, $\eps$ is an increasing function of $\mathsf F$, and
\[
p'=\frac{2\mathsf F\,(3-2\mathsf F)}{15\,(1-\mathsf F)^2},\qquad(\eps+p)\,p''+2p'(1-p')=\frac{2\mathsf F\,(3-2\mathsf F)(33-37\mathsf F)}{225\,(1-\mathsf F)^3}.
\]
$p'<1$ is equivalent to $19\mathsf F^2-36\mathsf F+15>0$, and this holds for $\mathsf F<\frac1{19}(18-\sqrt{39})=0.618\ldots$, where also $37\mathsf F<33$. The area radius is $\mathsf r=(1+\mathsf F)^2\bar r$, and its derivative with respect to $\bar r$ is $(1+\mathsf F)\big(1+\mathsf F-2\mathsf F\,\frac{K\bar r^2}{1+K\bar r^2}\big)>0$, since $\mathsf F<1$. So $f>0$, and the speed of light $f^{1/2}\,\frac{1-\mathsf F}{1+\mathsf F}$ is bounded.

(iii) Let $\eps_0$ be a smooth positive function of $r$ that is the density of a static solution with a regular centre for $r\le R$, at most twice the central density $\eps_c$ for all $r$, and equal to a constant multiple of $r^{-6}$ for $r\ge2R$. With $\psi=0$ the mass is $O(\eps_cR^3)$, so $2m<r$ if $R$ is small. These are polar data, and $m$ converges for $r\to\infty$. We solve the label problem of Section~\ref{sec:data} for $r\ge\frac12R$. For this law $c$ and $N$ are constants and $\eps=\exp(\ell/\kappa)$ with $\kappa=\sqrt k/(1+k)$. The initial values \eqref{eq:initial} of $A,B,P,Q,m$ are bounded, together with their derivatives, and so are the derivatives of $R_\pm$ and $r$. Consider functions $(V,W)$ on $\{\alpha\le-\frac12R,\ 0\le\alpha+\beta\le1\}$ such that $V(\alpha,\beta)$ and $W(\alpha,\beta)$ differ by at most a small constant from the initial values at $(\alpha,-\alpha)$ and $(-\beta,\beta)$. For them $\eps\le Cr^{-6}$. So $\Phi,\Psi$ and all their derivatives are bounded at $(V,W)$, uniformly for $r\in[\frac12R,\infty)$. Hence the iteration in the proof of Lemma~\ref{lem:picard}, applied to the differences to the initial values, converges on $\{0\le\alpha+\beta\le\omega\}$ for some $\omega>0$. It gives a $C^\infty$ solution, on which $A$ and $B$ lie between positive constants. We may assume $\omega\le\frac12R$. Where $\beta\le R$ this is the static solution, and it fits to the static solution to the left of the sound ray $\{\alpha=-\frac12R\}$.

Let $t$ be the polar time that vanishes on $S$ and is the static time in the static region. By \eqref{eq:polar} $\partial_r\mu=O(r^{-5})$, so $\mu$ is bounded. By \eqref{eq:Lpm} and $e_1t=0$ we have $t_\beta=B\,L_+t=B\,\frac{\cosh(\psi+\theta)}{\cosh\theta}\,e^{-\mu}f^{-1/2}\ge c'$ with a constant $c'>0$. So $t\ge c'(\alpha+\beta)$, and the slices with $t<T:=c'\omega$ do not reach $\{\alpha+\beta=\omega\}$. By \eqref{eq:drda} $\frac{dr}{d\alpha}$ lies on them between two negative constants. So they go through all $r>0$.
\end{proof}

\subsection{Data on complete surfaces}\label{sec:global}

\begin{theorem}[formation and development of a shock]\label{thm:global}
Let a background and an admissible shell $|r-r_*|\le\delta_0$ in it be given. Let $\Dc$ be the set of all spherically symmetric data on $S_0=S_{\mathrm b}$ that are equal to those of the background for $|r-r_*|\ge\delta_0$ and that are $C^\infty$ data in the sense of Section~\textup{\ref{sec:data}} for $r_1\le r\le r_2$. There is a set $\Oc\subset\Dc$ that is open in $C^3$ and has elements in every $C^0$ neighbourhood of the background data, such that every element of $\Oc$ has a development $M$ with the following properties.
\begin{enumerate}
\item From a polar slice $\{t=t_0\}$ on, which is $S_0$ itself if the data are polar, $M$ is covered by complete polar slices $\{t\}\times\{r\ge0\}$, $t_0\le t<t_*+\tau$ with $\tau>0$. There is one sphere $X=\{t=t_*,\,r=r_\sharp\}$, $t_*>t_0$, such that outside $J^+(X)$ the solution $M$ is as smooth as the background, and $C^\infty$ in the shell. If the background is $C^\infty$, then $M$ is $C^\infty$ outside $J^+(X)$.
\item For $t>t_*$ the solution has exactly one shock in the shell, $\Sigma=\{r=r_\Sigma(t)\}$. It starts at $X$. All its points are shock points, and near each of them metric and fluid are $C^\infty$ on both sides up to $\Sigma$. The fluid ahead enters $\Sigma$ faster than sound and leaves it slower than sound. Apart from $\Sigma$ and the ingoing sound ray $\Cc$ from $X$, across which the fluid is $C^{1,1/2}$, $M$ is as smooth as the background.
\item The strength is $[R_+]=c_1\sqrt{t-t_*}\,\big(1+O(\sqrt{t-t_*})\big)$ with $c_1>0$, and $[R_-]=O\big((t-t_*)^{3/2}\big)$. The metric is $C^{1,1}$, also at $X$.
\item $M$ is equal to the background to the right of the outgoing sound ray that starts at $r=r_*+\delta_0$, and to the left of the ingoing sound ray that starts at $r=r_*-\delta_0$.
\item Near $X$ this is the only spherically symmetric continuation of the smooth solution by a single shock that starts at $X$, among those for which $V$ and $W$ behind the shock are continuous in the labels of Section~\textup{\ref{sec:shockcusp}} up to the cusp and whose strength is not $o(\sqrt{t-t_*})$. The precise class is that of Theorem~\textup{\ref{thm:cusp}(iv)}.
\end{enumerate}
\end{theorem}

\begin{proof}
Let $\rho_1=r_*-\delta_0$, $\rho_2=r_*+\delta_0$, and choose $r_1'\in(r_1,\rho_1)$, $r_2'\in(\rho_2,r_2)$.

\step{The set $\Oc$.} By Lemma~\ref{lem:picard}(a) the label solution of the background data exists on $\Delta_\omega$ for some $\omega>0$, and for small $\omega$ it is a part of $M_{\mathrm b}$ on which $M_{\mathrm b}$ is $C^\infty$ with $\eps>0$. Let also $\omega<\rho_1-r_1'$. For $0<\nu\le\omega$ let $\mathbf d_0\in\Dc$ be polar data as in Proposition~\ref{prop:pulse} with $\delta_1=\delta_0$. They satisfy (C) with a past set $G\subset\Delta_\omega$. By Proposition~\ref{prop:open} all data in $\Dc$ that are close to $\mathbf d_0$ in $C^3$ satisfy (C) with the same $r_1',r_2',G$. We shall find for each $\mathbf d_0$ a $C^3$ neighbourhood in $\Dc$ whose elements have the stated properties. $\Oc$ is the union of all these neighbourhoods. It has elements in every $C^0$ neighbourhood of the background data, since $\nu$ is as small as we like.

\step{The solution.} Let $\mathbf d\in\Dc$ be close to $\mathbf d_0$. The label solution at $(\alpha,\beta)$ depends only on the data on $[-\alpha,\beta]$. So the parts of $\mathcal K$ with $\alpha\le-\rho_2$ and with $\beta\le\rho_1$ are parts of $M_{\mathrm b}$. The first one contains a neighbourhood of the line $\{\alpha=-r_2'\}$ in $\mathcal K$, and the second one a neighbourhood of $\{\alpha=-r_1'\}$, because there $\beta\le r_1'+\omega<\rho_1$. So we can join the surface $\mathcal K_*\cup\mathcal N$ of Section~\ref{sec:spacetime} along these two lines, which are outgoing sound rays, to the part of $M_{\mathrm b}$ to the right of the first and to the part to the left of the second. Let $t$ be the time of the background on the right. The slices that start on $\{\alpha=-r_2'\}$ between two slices that run in $\mathcal K_*$ from this line to $\{\alpha=-r_1'\}$ do the same, because $B>0$ on $\mathcal K_*$ and different solutions of \eqref{eq:slopes} do not cross. So all slices with $t_0\le t\le t_*$ run from line to line, where $t_0$ is chosen in the next step such that the slice $\{t=t_0\}$ does; for $t_*\le t<t_*+\tau$ this is Proposition~\ref{prop:slices}. All these slices go on as slices of $M_{\mathrm b}$ on both sides, on the left with the background time $t_{\mathrm b}=\Xi(t)$, where $\Xi$ is continuous and increasing. By \eqref{eq:polar}, applied to $e_0t$ and $e_0t_{\mathrm b}$ in the left part,
\[
\ln\Xi'(t)=\mu(t,r)-\mu_{\mathrm b}(\Xi(t),r).
\]
By Step 1 of the proof of Proposition~\ref{prop:metric} $\mu$ is continuous. So $\Xi'$ lies between two positive constants if $\tau$ is small, and $t_{\mathrm b}<T$ on all these slices. So the slices up to the time $t_*+\tau$ are complete, and the speed of radial light rays is bounded on them:
\begin{equation}\label{eq:speed}
|dr|\le C\,dt\quad\text{along future directed causal curves.}
\end{equation}
The sets $\Sigma$ and $\Cc$ start at $p_*$, so for small $\tau$ they lie in the set $\Pc$ of Proposition~\ref{prop:metric}, taken for a slice $\mathcal S=\{t=t_1\}$ with $t_1<t_*$ close to $t_*$. Hence the charts of $\Pc\times S^2$, the labels, and the charts of $M_{\mathrm b}$ make $M$ a smooth manifold with a $C^{1,1}$ metric, and $M$ is a solution by Lemma~\ref{lem:labels}(b) and Proposition~\ref{prop:metric}(d). Now (i) to (iv) follow from Propositions~\ref{prop:slices} and~\ref{prop:metric}, Lemma~\ref{lem:weak} and \eqref{eq:strength}, because $\Sigma$ and $\Cc$ are timelike and start at $X$, and so lie in $J^+(X)$. (v) is Theorem~\ref{thm:cusp}(iv) with Remark~\ref{rem:regularity}(1).

\step{A time function near $S$.} For non-polar data the surface $S$ is not a slice. By \eqref{eq:rays}
\[
2\sinh\theta\;l_+(\alpha+\beta)=e^{-\psi}\Big(\frac{e^\theta}B-\frac{e^{-\theta}}A\Big),\qquad2\sinh\theta\;l_-(\alpha+\beta)=e^\psi\Big(\frac{e^\theta}A-\frac{e^{-\theta}}B\Big),
\]
and by \eqref{eq:slopeS} both are positive on $S$. So there are $s_0,C_1>0$ such that for all data close to $\mathbf d_0$ we have $A,B>0$ and $|dr|\le C_1\,d(\alpha+\beta)$ along future directed causal curves in $\mathcal L=\{\alpha\in J,\ 0\le\alpha+\beta\le s_0\}$. We may assume that also $|dr|\le C_1\,dt_{\mathrm b}$ in the two parts of $M_{\mathrm b}$ for $t_{\mathrm b}\le s_0$. Let $\varkappa_1+\varkappa_2=1$ be a smooth partition of unity on $\{r\ge0\}$ with $\varkappa_1=0$ near $[\rho_1,\rho_2]$ and $\supp\varkappa_2\subset(r_1',r_2')$, and let
\[
F=\varkappa_1(r)\,t_{\mathrm b}+\varkappa_2(r)\,(\alpha+\beta).
\]
For small $s_1\in(0,s_0)$ this function is defined at all points of $\mathcal L$ with $\alpha+\beta\le s_1$ and at all points of the two parts of $M_{\mathrm b}$ with $t_{\mathrm b}\le s_1$, because near $S$ and near $\supp\varkappa_1$ the solution is the background. We have $F=0$ exactly on $S$. Along future directed causal curves the terms in $dF$ with derivatives of $\varkappa_1,\varkappa_2$ are at most $Cs_1|dr|$, and $|dr|\le C_1\big(\varkappa_1\,dt_{\mathrm b}+\varkappa_2\,d(\alpha+\beta)\big)$. So for small $s_1$
\begin{equation}\label{eq:F}
|dr|\le2C_1\,dF,
\end{equation}
and $F$ is strictly increasing along these curves. For $\mathbf d_0$ the surface $S$ is a slice. So for $\mathbf d_0$ the slice that starts on $\{\alpha=-r_2'\}$ at the time $t_0=s_2$, with a small $s_2>0$, stays in the set where $F$ is defined, and it does not meet $S$ or $\varphi_*$. We fix $s_2$. For all data in a $C^3$ neighbourhood of $\mathbf d_0$ the same is true. This defines the neighbourhood of $\mathbf d_0$ and the time $t_0$ in (i). If $\mathbf d$ is polar, we take $t_0=0$ instead, and the part below this slice is empty.

\step{$S$ is a Cauchy surface.} Let $\gamma$ be a causal curve in $M$, followed from a point $x$ to the past as long as it stays in $M$. On $\{t\ge t_0\}$ the function $t$ is strictly increasing along future directed causal curves, and by \eqref{eq:speed} $r$ is bounded along $\gamma$. The set $\{t_0\le t\le t(x),\ r\le C\}$ is compact. So by Lemma~\ref{lem:trap} $\gamma$ reaches the slice $\{t=t_0\}$, if it does not start below it. Below this slice we have \eqref{eq:F}, and $\gamma$ stays in a compact set $\{0\le F\le C,\ r\le C\}$. By Lemma~\ref{lem:trap} it has a past endpoint there. If $\gamma$ cannot be continued to the past in $M$, this point lies on the boundary $S$. A future directed causal curve that starts on $S$ does not come back to $S$, since first $F$ increases, and then, above the slice, $t$ does. So $S$ is a Cauchy surface.
\end{proof}

If the background is a star with a surface, or complete and asymptotically flat, then so are these solutions, by (iv).

\subsection{Proof of Theorems \ref{thm:A} and \ref{thm:C}}\label{sec:proofAC}

\begin{proof}[Proof of Theorem~\textup{\ref{thm:C}}]
For a background as in the introduction every shell $|r-r_*|\le\delta_0<r_*$ is admissible if \eqref{eq:G} holds at $r_*$. Let $\Dc_*\supset\Dc$ be the set of the data considered there, for which it is not required that $2m<r$ and that the area radius increases. Let $\Uc_0$ be a $C^0$ neighbourhood of the background data. By Theorem~\ref{thm:global} $\Oc\cap\Uc_0$ is not empty. It is open in $\Dc_*$ in the topology of $C^4\times C^3\times C^3\times C^3$. For let $\mathbf d\in\Oc\cap\Uc_0$, and let $\mathbf d'\in\Dc_*$ be sufficiently close to $\mathbf d$ in this topology. By \eqref{eq:data} the conditions $\frac{dr}{dl}>0$ and $2m<r$ are strict inequalities between $\bar g$, its first derivatives and $k$, on a compact shell. So they hold for $\mathbf d'$, and $\mathbf d'\in\Dc$. By the remark on closeness in Section~\ref{sec:data} $\mathbf d'$ is close to $\mathbf d$ in $C^3$, so $\mathbf d'\in\Oc$. The statements on the solution are Theorem~\ref{thm:global}(i)--(iii) and (v). The strength may be measured by the jump of $R_+$, $\eps$, $p$ or the velocity, see the remark after Proposition~\ref{prop:slices}.
\end{proof}

\begin{proof}[Proof of Theorem~\textup{\ref{thm:A}}]
For $p=\eps/3$ the left side of \eqref{eq:G} is $\frac49$, so \eqref{eq:G} holds at every sphere, and (i) is Theorem~\ref{thm:C}. (ii) By Theorem~\ref{thm:global} $S_0$ is a Cauchy surface of $M$, and every point $q$ of $\Sigma$ after its start is a shock point. $S_0$ is the boundary of $M$, and by Remark~\ref{rem:boundary} the results of Sections~\ref{sec:setting} and~\ref{sec:bursts} apply. So (ii) is Corollary~\ref{cor:oneshock}.

(iii) The area radius $\mathsf R$ of data on $I$ is not prescribed, so we apply Theorem~\ref{thm:shell} to a slightly smaller interval. Let $I^-=[r_*-\delta^-,r_*+\delta^-]$ with $0<\delta^-<\delta_0$. Let $\Oc$ be the set of all $C^\infty$ spherically symmetric data on $I$ with $\eps>0$ such that $\mathsf R$ increases on $I$ with positive derivative, the values of $\mathsf R$ on the interior of $I$ contain $I^-$, $2m<r$ on $\mathsf R^{-1}(I^-)$, and the data on $\mathsf R^{-1}(I^-)$, as functions of the area radius on $I^-$, lie in the set $\Oc_{I^-}$ of Theorem~\ref{thm:shell}.

\emph{$\Oc$ is open in $C^4\times C^3\times C^3\times C^3$.} The conditions on $\mathsf R$ and $m$ are strict inequalities for $\bar g$, its first derivatives and $k$. If data are close in this topology to an element of $\Oc$, they satisfy them, too, and by Section~\ref{sec:data} the two data are close in $C^3$ as functions of the area radius on $I^-$. As $\Oc_{I^-}$ is open in $C^3$, the claim follows. \emph{$\Oc$ has elements in every $C^0$ neighbourhood of the background data:} by Theorem~\ref{thm:shell}(i) this is true for $\Oc_{I^-}$, with data that are equal to those of the background near the ends of $I^-$, and we continue them by the background. \emph{The development} as in (i) is that of Theorem~\ref{thm:shell}(ii) for $I^-$, with the Cauchy surface $S'=\mathsf R^{-1}\big((r_1',r_2')\big)$. By Corollary~\ref{cor:oneshock} it has the property (ii), as before.
\end{proof}

Theorem~\ref{thm:A} holds with the same proof for the backgrounds of Definition~\ref{def:background} and admissible shells, with ``as smooth as the background'' in place of $C^\infty$ outside the shell. If $\Uc$ is small, then by Proposition~\ref{prop:symmetry} there are rotations of the data that do not extend to isometries of any of the developments in (ii) other than $M$.

Part (iii) needs no background, only a solution near one sphere. \emph{Let a $C^\infty$ spherically symmetric solution of the Einstein--Euler equations with $\eps>0$ and $2m<r$ be given near a sphere $r=r_*>0$ at which \eqref{eq:G} holds, and consider the polar slice through this sphere. Then the statement of \textup{(iii)}, with the data of this slice in place of the background data, is true for every small shell $I$ in the slice; for laws other than $p=\eps/3$ this is the statement with \textup{(i)} only.} The proof is the same, because Theorem~\ref{thm:shell} holds for all polar $C^\infty$ data on a shell. A consequence is the following. \emph{Let $\Oc$ be the set of data on $I$ in the proof of \textup{(iii)}, and consider any spherically symmetric $C^\infty$ data for radiation whose restriction to the shell $I$ lies in $\Oc$. Whatever the data are outside $I$, they do not determine the solution in the domain of dependence of $S'$.}

\begin{remark}[size of the effect]\label{rem:size}
For radiation $N=\frac1{\sqrt3}$, and the second formula in \eqref{eq:E123} gives $v_a-\frac1{\sqrt3}=\frac16\delta\,(1+O(\delta))$ for the speed $v_a$ of the shock relative to the fluid ahead, $\delta=[R_+]$. With \eqref{eq:weak} and Theorem~\ref{thm:global}(iii)
\[
\ln\Lambda=\frac{\sqrt3}{72}\,\delta^3(1+o(1)),\qquad1-y_{\min}^4=\frac{c_1^3}{9\sqrt3}\,(t-t_*)^{3/2}(1+o(1)).
\]
So in the bursts of Theorem~\ref{thm:bursts} the pressure can fall at most by this fraction, which is small soon after $t_*$. We have no lower bound for $\tau$, and so none for the size of the effect.
\end{remark}

\begin{remark}[an explicit example; computed, not used]\label{rem:example}
The numbers in this remark were computed by the programs \texttt{10\_singular\_sphere.py} and \texttt{11\_shock\_with\_gravity.py} in \cite{Package}, and they are not used: no theorem and no proof depends on them. Consider for $p=\eps/3$ the polar data
\[
m=\tfrac3{14}\,r,\qquad\psi=-\tfrac45\,\exp\Big(1-\frac1{1-z^2}\Big),\quad z=10\,r-9,\qquad\eps=\frac3{56\pi r^2\,(1+\frac43\sinh^2\psi)}
\]
for $|z|<1$, and with $\psi=0$ otherwise. Outside $0.8<r<1$ they are those of the static self-similar solution. According to a computation with interval bounds for all errors, together with elementary estimates in the static regions, they satisfy (C) and (D) on the shell $0.6\le r\le1.4$, with a first singular sphere at $r_\sharp\in[0.8531,0.8533]$, where $2m/r\in[0.464,0.465]$. If this is correct, all spherically symmetric $C^\infty$ data on this shell that are close enough to them in $C^3$ belong to $\Oc_I$, and gravity is strong there. The status of this statement is lower than that of the theorems. The bounds were computed by one program of our own in double precision, on the assumption that the arithmetic follows the IEEE standard and that $\exp$, $\ln$ and $\sqrt{\ }$ of the library have the stated accuracy. There is no second program for the error bounds, and no formal proof. In ordinary floating point arithmetic, without proved bounds, we find $t_*=0.1372$ in units of the proper time of the static observers at $r=1$. The shock is strongest at $t\approx0.32$, $r\approx0.90$, with $\Lambda=1.021$. By \eqref{eq:ymin} a burst there could lower the pressure by up to $5.5$ percent. (The data in Figure~\ref{fig:futures} are different ones.)
\end{remark}

\begin{remark}[what is open]\label{rem:open45}
(1) The sets of data are open among spherically symmetric data. For data without symmetry Theorem~\ref{thm:dense} gives a dense set. For the Einstein--Euler equations without symmetry we know of no published proof that shocks form; upcoming work of Anderson and Luk on stable shock formation is mentioned in \cite[Section 1.5]{Smith2026}. To our knowledge the development of shocks without symmetry is open also in Minkowski space, where a restricted problem has been solved \cite{Christodoulou2019}.
(2) The set $\Oc$ is not dense in $C^3$. By Lemma~\ref{lem:picard} the solution of data that are close to the background in $C^3$ stays smooth on the set $\Delta_\omega$ of the proof of Theorem~\ref{thm:global}, whereas all elements of $\Oc$ have a cusp there.
(3) Cusps with $A_{\alpha\alpha}=0$ and the simultaneous formation of two shocks are excluded by (C). We do not treat them.
(4) Uniqueness is shown in the class of Theorem~\ref{thm:cusp}(iv). A continuation by one shock with less regularity at $X$, or with a strength $o(\sqrt{t-t_*})$, is not excluded. Among all entropy solutions there is no uniqueness, by Theorem~\ref{thm:A}.
(5) For a gas with conserved particle number the entropy behind the shock is not constant, and a third family of characteristics enters. Sections~\ref{sec:cusp} and~\ref{sec:open} do not cover this case; see Theorem~\ref{thm:gas}.
\end{remark}

\section{Further results, and questions}\label{sec:further}

Sections~\ref{sec:until} to~\ref{sec:gases} state results without proofs. The proofs are in the companion paper \cite{Companion}, a preprint. It has not been refereed, and no human expert has checked it; Section~\ref{sec:ai} says how it was examined. It uses Sections~\ref{sec:intro} to~\ref{sec:open} of the present paper, and no proof in the present paper uses it. Section~\ref{sec:questions} contains questions and no results.

\subsection{The future is unique up to the shock}\label{sec:until}
The following theorem compares \emph{all} solutions of a class that contains those of Theorem~\ref{thm:A} and much rougher ones: the metric is $C^{1,1}$, the fluid is only measurable with locally bounded density, and entropy does not decrease (Definition~\ref{def:wide}). It assumes neither symmetry nor common coordinates. A development is \emph{maximal} if it is not a proper part of another one. ``Contained'' means: embedded by an isometry of class $C^2$ that is the identity on $S_0$ and carries fluid to fluid.

\begin{theorem}[{unique until the shock; proof in \cite[Theorem~2.7 and Corollary~2.9]{Companion}}]\label{thm:D}
Let $p(\eps)$ be a law that is smooth for $\eps>0$, with $p\to0$ for $\eps\to0$ and $0<p'\le1$, for instance $p=\eps/3$. Let $C^\infty$ data with $\eps>0$ on a $3$-manifold $S_0$ be given, and consider their future developments in the wide sense.
\begin{enumerate}
\item Every development is contained in a maximal one. Every development in which $\eps>0$ and the fluid variables are locally Lipschitz, for instance every $C^\infty$ development with $\eps>0$, is contained in \emph{every} maximal one.
\item For the data of Theorem~\textup{\ref{thm:A}} every maximal development contains $M\setminus J^+(X)$. This is sharp: let $N$ be a maximal development that contains $M$, and let $D'\subset N$ be a relatively open set that contains with each point its causal past in $N$ and that meets $J^+(X)$. Then $D'$ is not contained in every maximal development. There is a continuum of maximal developments no two of which are isometric relative to $S_0$.
\end{enumerate}
\end{theorem}

So the future of these data is unique outside the causal future of the first singular sphere, and no region that contains its own past and reaches into this causal future is common to all maximal futures. This is not a statement about a moment of time. Part (i) and the first sentence of (ii) do not use convex integration; the rest of (ii) uses Theorem~\ref{thm:bursts}, and so \cite{Paper1}.

The companion paper proves more. Part (i) holds also for gases with conserved particle number that satisfy the conditions (G) there, among them every ideal gas with $1<\Gamma\le2$ and the monatomic gas of kinetic theory, and for barotropic laws it is allowed that there are vacuum regions and regular surfaces of stars \cite[Theorem~2.7]{Companion}. At the shock the answer is the same for more fluids. \emph{Let the fluid be an ideal gas with $1<\Gamma<2$, the monatomic gas of kinetic theory, or a fluid with a $C^\infty$ law $p(\eps)$ for $\eps>0$ with $p\to0$ for $\eps\to0$ and $0<p'<1$. Let $M$ be a development with a shock as in Theorem~\textup{\ref{thm:dense}} or~\textup{\ref{thm:gas}} below or, for a law $p(\eps)$, as in Theorem~\textup{\ref{thm:shell}} or~\textup{\ref{thm:global}}; if it is built on a background, let the background be $C^\infty$ with positive density. Let $X$ be the sphere, or the piece of a sphere, on which the shock starts. Then every maximal development contains $M\setminus J^+(X)$. If a relatively open set $W\subset M$ contains with each point its causal past in $M$ and meets $J^+(X)$, there is a maximal development that does not contain $W$. There is a continuum of maximal developments no two of which are isometric relative to $S_0$} \cite[Theorem~II]{Companion}. For a gas the class of developments in which this holds is defined in \cite[Section~2.1]{Companion}. The first of these statements does not use \cite{Paper1}; the other two do.

\subsection{Data without symmetry}\label{sec:nosym}
\begin{theorem}[{data with many futures are dense; proof in \cite[Theorems~4.1 and~4.3]{Companion}}]\label{thm:dense}
Let the fluid be radiation, an ideal gas $p=(\Gamma-1)(\eps-n)$ with $1<\Gamma<2$, or the monatomic gas of kinetic theory. Let any $C^\infty$ data with $\eps>0$ on a connected $3$-manifold $S_0$ be given, a point $x_0\in S_0$, a neighbourhood $U$ of $x_0$, $\nu>0$ and $1\le\mathsf q<\infty$. There are $C^\infty$ data on $S_0$ that satisfy the constraint equations, are equal to the given data outside a compact subset of $U$, and differ from them by less than $\nu$ in $W^{2,\mathsf q}$ for $\bar g$ and in $W^{1,\mathsf q}$ for $k$, the density, the velocity and, for a gas, the entropy per particle, with the following properties.
\begin{enumerate}
\item They have a development $M$ with a surface $X$, a piece of a sphere, such that $M$ is $C^\infty$ outside $J^+(X)$. On $X$ a shock $\Sigma$ starts with strength $0$, and near each point of $\Sigma\setminus X$ metric and fluid are $C^\infty$ on both sides up to $\Sigma$.
\item Let $z\in\Sigma\setminus X$ be close to $X$, and let $\mathcal A$ be the piece in $M$ of the sphere through $z$. There is a continuum of developments of the new data that contain $M\setminus J^+(\mathcal A)$ with the same metric and the same fluid, and no two of which are isometric relative to $S_0$. For radiation, and for the ideal gas if $\frac43<\Gamma<\frac53$ and $c_s^2<\frac53-\Gamma$ at $x_0$, there is also such a continuum on the manifold $M$ itself whose elements are equal to $M$, metric included, outside a given neighbourhood of $z$.
\item There is a continuum of developments of the new data, no two of them isometric relative to $S_0$, each of which contains the maximal globally hyperbolic $C^\infty$ development of these data as a proper open subset.
\end{enumerate}
\end{theorem}

No symmetry and no condition at infinity are assumed. For large $\mathsf q$ the new data are close to the given ones in $C^{1,a}$ for $\bar g$ and in $C^{0,a}$ for the other quantities, $a<1$. In the small set in which they are changed they contain a tiny piece that is exactly spherically symmetric. So smooth data with many futures are dense in this sense. It is not shown that they contain an open set, or that they are dense in $C^2\times C^1$ for $(\bar g,k)$, see Section~\ref{sec:questions}. The theorem without the last statement of (ii) holds also for every $C^\infty$ law $p(\eps)$ with $0<p'<1$, if \eqref{eq:G} holds at $x_0$ \cite[Theorem~IV]{Companion}. The existence of the continua in (ii) and (iii) rests on \cite{Paper1}, like Theorem~\ref{thm:A}(ii).

\subsection{Ordinary gases}\label{sec:gases}
\begin{theorem}[{smooth data for a gas; proof in \cite[Theorems~III and~3.1]{Companion}}]\label{thm:gas}
Let the fluid be an ideal gas with any $1<\Gamma<2$, or the monatomic gas of kinetic theory.
\begin{enumerate}
\item Let $0<r_1<r_2$. Consider the spherically symmetric $C^\infty$ data on the shell $r_1\le r\le r_2$ in which $r$ increases outwards and $2m<r$. They are given by pressure, velocity, entropy per particle and slope of the surface as functions of $r$, and by the mass at $r_1$. Among them there is a set, open in $C^3$ and with elements in every $C^0$ neighbourhood of any data on a polar slice, such that for each element the data on a smaller open shell $S'$ have a development $M$ that is $C^\infty$ outside $J^+(X)$ for a sphere $X$. On $X$ a shock $\Sigma$ starts with strength $0$. If $t$ is a polar time and $t=t_*$ on $X$, its strength grows like $\sqrt{t-t_*}$, and the jump of the entropy per particle like $(t-t_*)^{3/2}$.
\item For every sphere $\mathcal A\subset\Sigma\setminus X$ there is a continuum of developments of the same data that are equal to $M$ outside $J^+(\mathcal A)$, metric included, and no two of which are isometric relative to $S'$.
\item The same is true with a complete initial surface in place of $S'$, for a set of spherically symmetric data that are equal to those of a given background outside a shell. This set is open in $C^3$ among such data and has elements in every $C^0$ neighbourhood of the background data. The background can be a static star of the gas with vacuum outside, or a static $C^\infty$ solution on $\RR^3$ that is asymptotically flat and has positive density. Outside the shell $M$ is then as smooth as the background.
\end{enumerate}
\end{theorem}

For $\frac43<\Gamma<\frac53$ and $c_s^2<\frac53-\Gamma$ on $X$ Theorem~\ref{thm:bursts} applies near $X$, and there is a continuum of developments that are equal to $M$ outside arbitrarily small sets behind the shock \cite[Corollary~3.16]{Companion}. For the other gases, for example the monatomic ones, the metric is first changed in a wedge that starts at the sphere $\mathcal A$ \cite[Theorem~3.19]{Companion}. Part (i) does not use convex integration. Part (ii) and the corresponding part of (iii) rest on \cite{Paper1}.

\subsection{Questions}\label{sec:questions}
The following is answered neither in this paper nor in \cite{Companion}.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item \emph{Selection.} Is there a general principle, or a limit of more complete models, for instance of viscous fluids, that selects one of the futures? A rule that asks for the largest total entropy at every time excludes the new solutions of Theorem~\ref{thm:B} (Remark~\ref{rem:freedom}(4)). We do not show that it selects a solution.
\item \emph{Uniqueness within spherical symmetry.} Is the future of the data of Theorem~\ref{thm:A} unique among the spherically symmetric solutions?
\item \emph{Density in a finer topology.} The new data of Theorem~\ref{thm:dense} contain a piece that is exactly spherically symmetric. If the Weyl tensor of the given solution at $x_0$, seen by the fluid, is not like that of a spherically symmetric solution, then data with such a piece near $x_0$ cannot be arbitrarily close to the given ones in $C^2\times C^1$ for $(\bar g,k)$ and in $C^0$ for the density and the velocity \cite[Proposition~4.5]{Companion}. Are data with many futures dense in this topology, too?
\item \emph{Shocks and gravitational waves.} In spherical symmetry there are no gravitational waves. Is there a theorem like Theorem~\ref{thm:C} for a class of solutions in which gravitational waves cross the shock, for instance for data with two commuting Killing fields?
\item \emph{An open set without symmetry.} Do the smooth data with many futures contain a set that is open among all smooth data? By Corollary~\ref{cor:oneshock} it is enough, for the radiation fluid, to find an open set of data each of which has a development with one shock point in the future of $S_0$.
\item \emph{Long times.} How long does the solution with one shock in Theorem~\ref{thm:C} exist, and how strong does the shock become?
\end{enumerate}

\section{Verification and use of AI}\label{sec:ai}

The results and proofs in this paper were developed with an AI system (Claude, by Anthropic) that was directed by the author. The author chose the questions and organised the work and the checks; the mathematical arguments, the computations and the drafts of the text were produced by the AI system.
\responsibility{The author takes responsibility for the content. At the date of this text no human expert has checked the proofs.}

The following was done to find errors. Sections~\ref{sec:setting} and~\ref{sec:bursts}, and Sections~\ref{sec:cusp} and~\ref{sec:open}, were each read by a session of the AI system that had not written them. After their corrections the whole text up to Section~\ref{sec:open} was read once more by another session. None of these readers found an error in a theorem of these sections. They found steps that were missing in some proofs, and sentences of the introduction and of remarks that were not correct or stronger than the proofs. The missing steps have been supplied, among them Lemmas~\ref{lem:sides} and~\ref{lem:collar} and the last two steps of the proof of Theorem~\ref{thm:cusp}, and the sentences have been corrected. After these corrections a further session read the whole text once from the first to the last page. It compared the abstract and the introduction with the theorems, checked definitions, references and numbers, and corrected sentences that said more than is proved. It checked in detail those passages of the proofs that had been changed after the reading before, and it did not derive the other proofs again. After this reading the following was changed: Lemma~\ref{lem:P1boundary} with the paragraph after it, its use in Section~\ref{sec:solutions}, sentences on the literature in the introduction, and parts of the present section. These changes were read by one further session, which had written none of them. After that the following was changed again: Section~\ref{sec:further} and the sentences that refer to it, Remark~\ref{rem:example}, and parts of Section~\ref{sec:organised} and of the present section. These last changes were read by one further session, which had made none of them. It corrected one sentence at the beginning of Section~\ref{sec:further}, one sentence of question~(3) in Section~\ref{sec:questions}, and the present section. Later one sentence in Section~\ref{sec:intro} and one in Section~\ref{sec:further} on the common part of all maximal developments were changed: they now say that this is a statement about regions that contain their own past. These corrections have been read by no other session, and the whole text has not been read again. All readers were sessions of the same AI system, so they are not independent like human referees, and their errors may be correlated.

Theorems~\ref{thm:A} and~\ref{thm:B} depend on Theorem~B of \cite{Paper1} and on the bounds at the boundary there, in the form of Lemma~\ref{lem:P1boundary}. \cite{Paper1} is a preprint that has not been refereed by human experts. The proof of these bounds there, and their use in Section~\ref{sec:solutions}, were read once more by a session that had written neither. It found the proof correct, given the lemmas that it uses. In Section~\ref{sec:solutions} it found one step missing, from the angle between $J_0$ and $u'$ to a bound for the components of $u'$; the bound for $|u|_{J_0}$ in Lemma~\ref{lem:P1boundary} was added for this purpose. Theorem~\ref{thm:C} does not depend on \cite{Paper1}.

The theorems of Section~\ref{sec:further} are proved in \cite{Companion} and not here. The session that gave Section~\ref{sec:further} its present form compared the statements there with the theorems of \cite{Companion}, hypotheses and numbers included, and the further session did the same again. Neither of them checked the proofs in \cite{Companion} as a whole. \cite{Companion} was produced with the same AI system. According to its Section~5, its three main sections were read as a whole by two sessions, the second of which had written no part of that paper. This second reader found no error in the main theorems there and in the results on which they rest. Some passages were written or changed after this reading, two of them in the proof of Theorem~\ref{thm:dense}. Section~5 of \cite{Companion} names them and says who has read them.

\subsection*{Formal proofs}
Parts of the argument have been proved formally in Lean~4 with the library Mathlib. The formal proofs contain no gaps and use only the three standard axioms \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}. They are local: spacetime is an open subset $M$ of $\RR^4$. The files are in \cite{Package}; the second part of \texttt{lean/THEOREMS.md} there lists the theorems with all restrictions. The main ones are \texttt{Shock.\allowbreak bursts\_at} and \texttt{Isom.\allowbreak not\_isometric} for item~(ii) and \texttt{AuditSecond.\allowbreak radShock\_\allowbreak burstsO} for item~(iii).
\begin{enumerate}
\item \emph{Theorem~B of \cite{Paper1} in a restricted form}, for every law, radiation included: in null coordinates, on a domain that is invariant along the null lines up to some value of the parameter $x^0$, and only up to every smaller value. The bounds at the boundary (Lemma~\ref{lem:P1boundary}) are not part of it. For laws with $c_s^2\ne\frac13$ there is a formal proof of a version with such bounds, in which density and pressure are only close to the given functions, and this version is used in item (ii).
\item \emph{Lemma~\ref{lem:W} and most of Theorem~\ref{thm:bursts} for gases with~(W).} At a shock point of a solution on $M$ there are sets $O_j$ behind the shock and solutions $g_A$ for all $A\subset\NN$. They are equal to the given solution outside $\bigcup_{j\in A}O_j$ and close to it in $C^1$. They satisfy Einstein's equations, the conservation of particles and the second law. In $O_j$, $j\in A$, the entropy per particle is $\sst$, and density and pressure are lower by an amount that does not depend on the closeness. The sets $O_j$ have another shape than here. If $M$ is connected, there is no $C^2$ isometry between $g_A$ and $g_{A'}$, $A\ne A'$, that is the identity on a non-empty open set outside $\overline{\bigcup_jO_j}$.
\item \emph{Radiation.} At every shock point $q$ of every solution for $p=\eps/3$ on $M$, however weak the shock is, and in every neighbourhood of $q$, there are disjoint open sets $O_j$ behind the shock, a compact set $Z$ of measure zero that does not contain $q$, and numbers $y_j<1$. For every choice of $Y_j\in(y_j,1]$ there is a solution on $M\setminus Z$ that is equal to the given one outside the $O_j$ with $Y_j\ne1$, is close to it in $C^1$, and has exactly the pressure $Y_j^4p$ in $O_j$. Near a point $q_j$ of the shock at each $O_j$, with $q_0=q$, all these solutions agree up to a spacelike hypersurface and, for different $Y_j$, differ in its domain of dependence, on the side to which the fluid flows. For different values $Y_j$ the metrics are different near every point of $O_j$. Compared with Theorem~\ref{thm:bursts}, the set $Z$ has to be removed, the numbers $y_j$ are not explicit, nothing is proved on the end of a burst and on the amounts of entropy, and it is not proved that the solutions are not isometric.
\end{enumerate}

The compiled proofs were checked a second time by Lean's own checker, and the main theorems, with everything they use, also by an independent program (\texttt{nanoda}). Both rejected a false theorem that was planted as a test. Such checks say nothing on whether a formal statement means what the text says. The statements were therefore compared with the texts by sessions that had not written the formal proofs, and were found to say the same, with the restrictions named here.

Not covered by these formal proofs are: manifolds that are not open subsets of $\RR^4$; the smoothness of density and pressure in the bursts of a gas, and that the particle density is positive there; the amounts of entropy in Theorem~\ref{thm:bursts}(iii); global hyperbolicity and developments of data (item~(iii) speaks only of the domain of dependence of a hypersurface); the formation of a shock from smooth data, and so Theorems~\ref{thm:A} and~\ref{thm:C}; and the results of Section~\ref{sec:further}. No theorem of the introduction has a complete formal proof at this date.

\bibliographystyle{amsplain}
\bibliography{refs}

\end{document}